\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage{booktabs,longtable,enumitem,xcolor,fancyhdr}
\usepackage[a4paper,textwidth=159mm,top=26mm,bottom=27mm,headheight=15pt,headsep=7mm]{geometry}
\definecolor{ink}{RGB}{12,71,87}
\usepackage[unicode,colorlinks,allcolors=ink,bookmarksnumbered,bookmarksdepth=2,breaklinks]{hyperref}
\hypersetup{pdftitle={Root conductors of Artin representations in large dimensions},
pdfauthor={Wenxuan Chen},pdflang={en},pdfsubject={Number theory and finite groups},
pdfkeywords={Artin conductor, root discriminant, finite classical groups, explicit formula}}
\setlist{topsep=.4em,itemsep=.3em,parsep=0pt}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}
\renewcommand{\Re}{\operatorname{Re}}
\renewcommand{\Im}{\operatorname{Im}}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Sp}{Sp}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\SU}{SU}
\DeclareMathOperator{\GU}{GU}
\DeclareMathOperator{\PSU}{PSU}
\DeclareMathOperator{\PGL}{PGL}
\DeclareMathOperator{\Irr}{Irr}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\rd}{rd}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Aut}{Aut}

\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\PSL}{PSL}
\DeclareMathOperator{\Hom}{Hom}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries Root conductors of Artin representations\\[3pt] in large dimensions\par}
\vspace{7pt}
{\large\href{https://orcid.org/0009-0007-1108-7147}{Wenxuan Chen}\par}
\end{center}
\begin{abstract}
Let $\delta_1(n)$ be the least root conductor of an irreducible complex
Artin representation of $\Q$ of dimension $n$. We prove
$\liminf\delta_1(n)\ge(4\pi e^\gamma)^{2/3}=7.94195\ldots$
unconditionally. For each $B<4\pi e^\gamma$, the dimensions with
$\delta_1(n)\le B$ lie in finitely many sequences of the form
$a q^j+c$. Both assertions hold with $8\pi e^\gamma$ in place of
$4\pi e^\gamma$ under GRH for Dedekind zeta functions.
With Artin holomorphy and GRH we obtain
$\liminf\delta_1(n)\ge29167^{1/4}=13.06841569\ldots$.
In sufficiently large dimensions a root conductor at most $13.145707$
forces the dimension to be a power of two and the image to be a perfect
extension of a binary symplectic or orthogonal group. Our sieve leaves $529$
possible values up to this bound and $26$ local profiles at the
smallest candidate. Global realizability remains open.
The proof compares the original character with permutation characters,
then applies the explicit formula to both representations with different tests.
\end{abstract}

\begin{center}
\end{center}
\begingroup
\small
\tableofcontents
\endgroup
\clearpage

\section{Introduction}

For a continuous representation $V$ of $G_\Q=\Gal(\overline\Q/\Q)$
with finite image on a complex vector space of dimension $n$, let
$q_V$ be its Artin conductor and put $\delta_V=q_V^{1/n}$.
Write $\delta_1(n)$ for the minimum over irreducible $V$ of dimension $n$,
with value $+\infty$ for an empty collection. A nonempty collection has a minimum by integrality of $q_V$. Put
$\Omega=8\pi e^\gamma$, where $\gamma$ is Euler's constant.

Jones and Roberts \cite[\S10, after (10.2)]{JR} ask whether the
asymptotic lower bound $\sqrt{\Omega}=6.6905\ldots$ for $\delta_1(n)$
can be increased towards the number field bound $\Omega$.
Their question assumes Artin holomorphy and the Riemann hypothesis for
the relevant $L$-functions. Their Corollary~10.1 reaches $\Omega$ for
certain sequences with restrictions on character values. Our first theorem improves
$\sqrt\Omega$ in the unrestricted lower limit without any analytic
hypothesis. We also show that for each fixed bound below
the number field constant there are only boundedly many exceptional
dimensions in each interval $[X,2X]$.

Let $D_*$ denote a lower bound for the lower limit of the root
discriminants $\rd(K)=|\operatorname{disc}(K)|^{1/[K:\Q]}$ as the
degree of the number field $K$ tends to infinity. We use the classical
discriminant estimates of Odlyzko, Serre and Poitou \cite{Od,HM},
in the following two forms.
\[
 D_*=
 \begin{cases}
  4\pi e^\gamma & \text{unconditionally},\\
  8\pi e^\gamma & \text{under GRH for Dedekind zeta functions}.
 \end{cases}
\]

\begin{theorem}\label{thm:sparse}
For either choice of $D_*$ with its stated hypotheses,
\[
       \liminf_{n\to\infty}\delta_1(n)\ge D_*^{2/3}.
\]
For each $1<B<D_*$, the integers $n$ with $\delta_1(n)\le B$
lie in a finite union of sequences $a q^j+c$, $j\ge0$, where
$a>0,c$ are rational and $q$ is a prime power. In particular
\[
 \#\{X\le n\le 2X:\delta_1(n)\le B\}=O_B(1).
\]
\end{theorem}

The two lower bounds are $7.941958\ldots$ and $12.607073\ldots$.
Theorem~\ref{sp:families} gives the precise families, the accompanying
simple composition factors, and bounds on $q$. Its restriction
$p\le\log B/\log(D_*/B)$ on the prime below $q$ proves the first
assertion of Theorem~\ref{thm:sparse}, since $p\ge2$.
The count concerns distinct dimensions. The corresponding sum
$\sum_{\delta_1(n)\le B}n^{-\sigma}$ converges for every $\sigma>0$.
Corollary~\ref{sp:smooth} gives sequences of dimensions on which the
full bound $D_*$ holds, including $6^j$ and $j!$.

\paragraph{Analytic inputs.}
For the more precise results below we use the following hypothesis
$\mathcal A$. The Riemann zeta function satisfies RH, and for every
nontrivial irreducible finite image complex representation of $G_\Q$
the completed Artin $L$-function is entire with all zeros on the
critical line. This includes the constituents of tensor products,
Galois conjugates, and their quadratic twists. By Artin formalism it
implies Dedekind GRH and covers $L(s,\chi_{-3})$. The explicit formula
will indicate exactly which representations enter each step.

For clarity about recent inputs, one can take the number field
assertion in \cite[\S1]{ERH}
for the second choice of $D_*$. Locating both zeros and poles on the
critical line alone would leave the sign of a pole in the explicit
formula unresolved. The separate deduction in
\cite[Theorem~1.1]{Chen} from the independent orders theorem
\cite[Theorem~10.2]{ASH} gives the nontrivial Artin assertion in
$\mathcal A$. Together with RH this supplies the analytic inputs.
We state the results in terms of $\mathcal A$ so the dependence on
these preprints is explicit and the argument can be read independently
of the route to that hypothesis.

\begin{theorem}\label{thm:low}
Assume $\mathcal A$. Then
\[
     \liminf_{n\to\infty}\delta_1(n)\ \ge\
                 29167^{1/4}=13.0684156906366\ldots .
\]
For each $B<13.14660$ the set of values $\delta_V\le B$ for
irreducible $V$ is finite. For all sufficiently large $n$, if
$\delta_V\le B_0=13.145707$, then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $n=2^r$, and $V$ is primitive and projectively tensor
indecomposable. Its image $G$ is perfect. With $Z=Z(G)$ there is
a nonsplit extension
\[
 1\longrightarrow E\longrightarrow G/Z\longrightarrow H\longrightarrow1,
 \qquad E=\F_2^{2r},\qquad H=\Sp_{2r}(2)\ \text{or}\ \Omega^\pm_{2r}(2).
\]
The actions on $E$ are natural. The respective centers have orders
$4$ and $2$. The kernels in the actual linear group are specified in
Proposition~\ref{he-image}.
\item Let $F_0$ be the Galois field of the quotient $H$ and $L_V$
the field cut out by $V$. Then $F_0$ is totally imaginary,
$L_V/F_0$ is everywhere unramified and $\rd(F_0)=\delta_V^2$. Every finite inertia group
is elementary abelian of exponent dividing two. At odd ramified primes
it has order two. If the inertia order at $2$ is $2^m$, then
\[
 \delta_V^4=A\,2^{4+\eta-4/2^m},\qquad
 m\le10,\qquad 0\le\eta\le\min(1,m),
\]
where $A$ is the product of the odd ramified primes and $\eta$ is
an integer defined in Lemma~\ref{lem:two-kummer}.
\item The triple $(m,\eta,A)$ passes the finite tests of
Section~\ref{fi:catalogue}. The first sieve leaves $568$ triples giving
$539$ distinct values. Further local tests reduce this to $558$ triples
and $529$ distinct values. Up to $13.07$ their fourth powers are
\[
                  29167,\quad29171,\quad29173,\quad29177,\quad29179 .
\]
The same conclusions on the image, dimension, ramification and
inertia order hold up to $13.14604$, with just two additional
candidate fourth powers $29864$ and $29865$.
\end{enumerate}
\end{theorem}

\begin{theorem}\label{thm:endpoint}
Assume $\mathcal A$. If $\dim V\to\infty$ and
$\delta_V\to29167^{1/4}$, then eventually $\delta_V^4=29167$.
The only finite ramified prime is $29167$. The Frobenius orders at
$2,3,5,7$ in the actual image are $33,17,17,17$, respectively.
The ranks and orders in the natural quotient satisfy one of the
$26$ sets of conditions of Theorem~\ref{thm:edge}.
\end{theorem}

In particular, existence of such a sequence would imply the existence
of an infinite everywhere unramified extension of
$\Q(\sqrt{-29167})$ with specified residue degrees
(Corollary~\ref{cor:edge-tower}). The local tests do not establish
existence of even one global family at the endpoint. A sequence can
have constant root conductor while its dimensions grow. The assertion
about the lower limit therefore contains information beyond a statement
about accumulation points of a set of real numbers.

\paragraph{Background and strategy.}
Earlier general estimates include the explicit formula bounds of
Odlyzko \cite{OdC} and Pizarro-Madariaga \cite{PM}, and the auxiliary
characters of Jones and Roberts \cite[\S\S3--5]{JR}. In the opposite
direction Pizarro-Madariaga \cite{PM2} constructs irreducible characters
of unbounded degree with bounded root conductor. The quadratic method
compares $V$ with $\End V$, whose normalized character is
$|\tr(V)/n|^2$. The scale $\sqrt{\Omega}$ reflects the possible factor
of two in the conductor comparison. Our first step replaces this
auxiliary character by a permutation character tailored to the finite
image. The normalized codimension of invariants then increases by a
factor of at most $3/2+o(1)$. Except for a few classical actions one can
take a factor $1+o(1)$. The degrees of the exceptions give the
sparsity theorem.

For the remaining actions we retain the cost of each prime power
in two applications of the explicit formula. One tests the original
character on a fixed interval. The other tests a permutation action
on intervals growing after passage to a limit. A small root conductor
then forces nearly sharp comparison on every ramification group.
In characteristic two this gives particularly rigid inertia. The
action of Frobenius on local square classes bounds the inertia order
at two, and the limiting problem becomes a finite question about
actual conductors. Short tests for a quadratic twist and simultaneous
constraints on powers of the same Frobenius element resolve the last
comparisons. We include the numerical witnesses and verification
programs with the paper.

\paragraph{Notation.}
Write $G$ for the actual image and, for an ordinary module $U$, put
\[
 t_U(g)=\tr U(g)/\dim U,\qquad
 a_J(U)=1-\dim U^J/\dim U=1-|J|^{-1}\sum_{g\in J}t_U(g).
\]
In a common finite Galois extension write $I_{p,i}$ for the lower
ramification groups at a place over $p$, starting with inertia
$I_{p,0}=I_p$. We use the conductor formula
\[
 \log\delta_U=\sum_p\log p\sum_{i\ge0}
              \frac{|I_{p,i}|}{|I_p|}a_{I_{p,i}}(U)
\]
and the induction and conductor--discriminant formulas
\cite[Chapter VI]{Serre}. In particular a transitive permutation
representation has root conductor equal to the root discriminant of
the field of a point stabilizer. All logarithms are natural.
\section{From an arbitrary image to classical groups of growing rank}
\label{red:section}

The comparison we need is between two actions of the same finite group.
In one of them an element can have an unusually large character ratio.
In the other it must then fix many points. The choice of points matters.
For example, when a minimal normal subgroup is elementary abelian,
we will use both its vectors and the projective points of a smaller
space in defining characteristic.

For a finite $H$-set $X$ put
\[
 F_X(g)=|X^g|/|X|,\qquad u_H(X)=|H\backslash X|/|X|.
\]
For a projective complex representation $U$, write $|t_U(g)|$ for
the absolute normalized trace of any unitary representative. We take
finite linear lifts by taking the inverse image in the special unitary
group. A projective tensor factorization is a tensor decomposition
in which the group preserves each factor algebra, acting on its
underlying space projectively. We allow a further tensor factor in
all estimates on $|t_U|$, since this can only decrease the bound for
the absolute normalized trace of the product.

\begin{lemma}[Permutation comparison]\label{red:comparison}
Suppose $\dim V\to\infty$, $\delta_V\le B$ and $V=\operatorname{Ind}_H^G W$.
Suppose $X$ is an $H$-set with $u_H(X)=o(1)$ and
\begin{equation}\label{red:comp}
 a_J(\C[X])\le(c+o(1))a_J(W) \qquad(J\le H),
\end{equation}
uniformly, with $c\ge1$. Then $D_*\le B^c$.
In particular, \eqref{red:comp} follows from the pointwise inequality
$1-F_X(g)\le(c+o(1))(1-|t_W(g)|)$.
\end{lemma}
\begin{proof}
Write $b_0=[G:H]$. For $I\le G$ choose representatives $xH$ of the
$I$-orbits on $G/H$, and put $I_x=x^{-1}Ix\cap H$. For any $H$-module $Y$,
\begin{equation}\label{red:ind}
 a_I(\operatorname{Ind}_H^G Y)
 =1-\frac{|I\backslash G/H|}{b_0}
     +\frac{1}{b_0}\sum_x a_{I_x}(Y).
\end{equation}
Indeed an invariant vector on each orbit is determined by its value
at the representative. Thus \eqref{red:comp} passes to induction,
and the normalized multiplicity of the trivial representation becomes
$u_H(X)/b_0$. Summing over the lower ramification groups with the
nonnegative weights in the Artin conductor formula gives
$\log\delta_{\operatorname{Ind}\C[X]}\le(c+o(1))\log B$.
By the conductor--discriminant formula the left side is the average
of the log root discriminants of the orbit fields, weighted by orbit
size. Orbits of size at most $M$ have total weight at most
$M u_H(X)/b_0$. Taking the lower limit and then $M\to\infty$ proves
the assertion. The pointwise criterion follows by averaging over $J$.
\end{proof}

We describe the reduction along subsequences. In a classical group
with natural dimension $h$ and parameter $q=p^a$, the natural field
$K_0$ is $\F_{q^2}$ in the unitary case and $\F_q$ otherwise.
We count odd dimensional orthogonal groups in even characteristic as
symplectic groups. The support of a linear transformation is the
codimension of its largest eigenspace over an algebraic closure.

\begin{proposition}\label{red:reduction}
Let $1<B<D_*$. From every sequence of irreducible $V$ with
$\dim V\to\infty$ and $\delta_V\le B$ one can extract a subsequence
with the following properties. Write $G$ for the image. Then
$V=\operatorname{Ind}_H^G W$ with $[G:H]$ bounded and $W$ primitive.
The number of individually preserved, projectively tensor
indecomposable factors of $W$ in a complete such decomposition is
bounded. On every factor the absolute normalized trace of any
nonscalar is bounded away from one, uniformly along the subsequence.

Each factor $U$ of growing dimension $D$ has one of the following
descriptions. In each, $q$ is fixed, $h\to\infty$, and $S$ is a
composition factor of $G$.
\begin{enumerate}
\item \emph{Complex projective action.}
A minimal normal subgroup of the projective image on $U$ is $S^t$,
where $t$ is bounded and $S$ is $\PSU_h(q)$ or
$\operatorname{PSp}_h(q)$ with $q$ odd in the symplectic case.
Its lift acts irreducibly by a tensor product of $t$ projective
representations of dimension $D^{1/t}$, with $\log D=O(h)$.
The stabilizer of a simple factor acts through automorphisms of $S$.
For the induced action of an automorphism on the corresponding tensor
space let $x$ be its absolute normalized trace, and let $F$ be its
fixed fraction on the natural projective points. Then
$F\ge x^2-o(1)$. Along any subsequence where $x$ is bounded away
from zero, all sufficiently late automorphisms are induced by
linear similitudes of bounded support.
\item \emph{Heisenberg action.}
A minimal normal subgroup of the projective image on $U$ is a
symplectic $\F_p$-space $E$ with $p^m=D^2$, $m=\dim_{\F_p}E$.
The conjugation action of $H$ is irreducible on $E$. For
$s(g)=\rank(g-1\mid E)$ we have
\begin{equation}\label{red:heistrace}
 |t_U(g)|^2\in\{0,p^{-s(g)}\}.
\end{equation}
Over $k=\overline{\F}_p$, $E$ splits into $e$ simple field conjugates,
each with $b_1$ primitive blocks. The stabilizer $H_1$ of one block
$B_1$ has image $L$ on it, with scalar subgroup $Z$. There is
$Z\le A\triangleleft L$, $A/Z=S$, where $S$ is a projective simple
unitary, symplectic or orthogonal group in characteristic $p$. We have
\[
 B_1=T\otimes k^w,\qquad m=e b_1 w h,\qquad e,b_1,w=O(1).
\]
On $T$ the group $A'$ acts by the natural module, its dual or a
field twist of these, with full image $\SU_h(q),\Sp_h(q)$ or
$\Omega_h(q)$ of the appropriate type. It acts trivially on $k^w$.
The action on $B_1$ of each $g\in H_1$ has the form $C_g\otimes D_g$
with $[C_g]\in\PGL_h(K_0)$. The image on this projective space
identifies with a group between $S$ and $\Aut S$.
\end{enumerate}
\end{proposition}

We prove the proposition in stages. We call a choice of $X$ satisfying
Lemma~\ref{red:comparison} with $c=1$ an exclusion. In particular, if
$F_X(g)\ge |t_U(g)|-o(1)$, if the error is uniform, and if
$|t_U(g)|$ is bounded away from one whenever $F_X(g)<1$, then this is
an exclusion provided $u_H(X)=o(1)$. Throughout the proof we can pass
to further subsequences. Uniform assertions about elements are proved
by allowing any sequence of elements, including one maximizing a
putative violation.

\subsection{Primitive actions and minimal normal subgroups}

An irreducible module with a nontrivial direct sum system of blocks
is induced from the stabilizer of a block, acting irreducibly there.
Iteration gives $H,W$ as in the proposition. If $[G:H]\to\infty$,
the action on $G/H$ is an exclusion by \eqref{red:ind}.
Factor $W$ projectively as above until no factor admits another
decomposition. Each subproduct is irreducible and primitive, since
a subspace or block system could be tensored with the complementary
factors.

Fix for now \emph{any} sequence of factors $U$ with $D\to\infty$.
Let $P$ be its projective image and let $N$ be a minimal nontrivial
normal subgroup of $P$. Restriction to the inverse image of $N$ in
a finite lift is homogeneous by primitivity. If the multiplicity were
larger than one, the algebra of the restriction and its commutant
would give a proper invariant tensor decomposition, by the innerness
of automorphisms of a full matrix algebra. The irreducible type has
degree greater than one since $N$ acts projectively faithfully.
Thus the restriction is irreducible.

If $N=E$ is elementary abelian, the commutator of lifts $D_x,D_y$
defines an alternating pairing into the $p$th roots of unity. Its
radical is zero by Schur's lemma. Each $D_x$ with $x\ne0$ has trace zero
by conjugation, so the $D_x$ are orthogonal and span $\End U$ by
irreducibility. This gives $|E|=D^2$. Conjugation by a lift of $g$
permutes this basis up to phases. On fixed indices the phases form a
character of $E^g$ by multiplication of the $D_x$. Taking the trace on
$\End U$ proves \eqref{red:heistrace}. When $s(g)=0$ and the trace is
nonzero, $g$ acts by a scalar. Hence every nonscalar has absolute
normalized trace at most $p^{-1/2}$. If $p\to\infty$, the regular
action of $P$ is an exclusion, since $|P|\ge D^2$. We can take $p$
fixed. Minimal normality gives irreducibility on $E$.

In the nonabelian case $N=S^t$ for a nonabelian simple group $S$,
with $H$ permuting the factors transitively. Lifts of distinct factors
commute since their scalar commutators give characters of perfect
groups. The restriction to $N$ is therefore a tensor product of
irreducible projective modules of the same dimension $d$, $D=d^t$.
An element permutes these matrix algebras and acts by isomorphisms
of their underlying spaces up to an overall scalar. Each cycle of
length $l$ contributes at most $d^{1-l}$ to the absolute normalized
trace, by taking the trace of the composite. If $j$ factors move,
\[
 1-|t_U(g)|\ \ge\ 1-2^{-j/2}\ \ge\ (j/t)(1-2^{-t/2}).
\]
Thus the action on the factors excludes $t\to\infty$. Now $d\to\infty$
and $d^2\le |S|$ by the spanning property of the projective matrices.
The classification of finite simple groups leaves alternating groups
and groups of Lie type. The projective centralizer of an irreducible
projective image of a perfect group is trivial, again by the character
argument and Schur's lemma. In particular an automorphism acting on
a fixed tensor space determines the implementing operator up to scalar.

\subsection{Alternating groups}

For $S=A_h$, $h\to\infty$, take the disjoint union of the $t$ natural
sets of letters, using $\Aut A_h=\mathfrak S_h$ for $h\ge7$. Its
normalized orbit count is at most $1/h$. Moving a tensor place gives
$|t_U|\le 1/d$. For elements preserving all places it suffices to
prove the following estimate on each place and average it.
If $T$ implements conjugation by $g\in\mathfrak S_h$ on any nontrivial
irreducible projective $A_h$-module of dimension $d$, and $g$ moves
$j$ letters, then
\begin{equation}\label{red:alternating}
 1-|\tr T|/d\ge (1-o(1))j/h .
\end{equation}

First let $g$ be a derangement. Every nonlinear ordinary irreducible
character of $\mathfrak S_h$ has normalized value at $g$ at most
$O(1/h)$, by \cite[Theorem~1.7, equation (2.3) and Table~1]{red-PP}.
Indeed in the eight possible maximizing characters the first row or
column has complement of size $1\le l\le4$. With no fixed letters,
the character polynomials have size $O(h^{\lfloor l/2\rfloor})$
against degrees of order $h^l$. For odd $g$ the projective action
extends to $\mathfrak S_h$ by adjoining $[T]$, by uniqueness of
implementers. Take its ordinary conjugation action on the endomorphism
space. For even $g$ induce the conjugation action from $A_h$ instead.
The character at $g$ in either case is at least $|\tr T|^2$, since
any additional summand is another absolute square. The dimension
is at most $2d^2$ and the total multiplicity of linear constituents
at most two, by restriction to $A_h$. Also $d^2\ge\lfloor h/3\rfloor$
since the endomorphism action is faithful on the group generated by
disjoint $3$-cycles and its weights span the dual. Thus $|\tr T|/d
=O(h^{-1/2})$.

Write $M(h,j)$ for the supremum of these ratios for fixed $h,j>0$,
taking zero for the empty set. It is strictly less than one for
$h\ge7$, since $d^2\le |A_h|$, $T^{|g|}$ is scalar, and $T$ is
nonscalar. For $h\ge8$, $j<h$, restrict to the $A_{h-1}$ fixing one
fixed letter. If there is an invariant line, each point stabilizer
has a linear lift obtained by making it fix a vector. The lifts
agree on intersections by perfectness of $A_{h-2}$. They yield a
linear lift of $A_h$ by the Carmichael presentation
\cite[(3.1)]{red-Carmichael}, since each relation on the generators
$(i,h-1,h)$ involves at most four letters. This lift agrees on each
point stabilizer with the one chosen there, as their quotient is
a linear character of the perfect stabilizer. Frobenius reciprocity
and double transitivity now give the deleted permutation module, with
ratio $1-j/(h-1)$. Otherwise $T$ permutes the isotypic components of
the restriction. On a stable component it is the tensor product of an
implementer on a nontrivial irreducible type and a unitary operator on
the multiplicity space. Moved components contribute zero. Consequently
\[
 M(h,j)\le\max\{1-j/(h-1),M(h-1,j)\}
 \le\max\{1-j/(h-1),M(\max\{j,7\},j)\}.
\]
The last term is $O(j^{-1/2})$ for growing $j$ and strictly less than
one for fixed $j$. This proves \eqref{red:alternating} and excludes
the alternating case.

\subsection{Characters and automorphisms in Lie type}

We use two consequences of the conjugate generation bounds of
Guralnick and Saxl \cite[Lemma~3.1 and Theorems~4.1, 4.2, 5.1]{red-GS}.
For a finite simple group $S$ of Lie type of untwisted rank $r$,
each $1\ne y\in S$ has $O(r+1)$ conjugates generating $S$. It suffices
to use the result for a power of prime order. Simultaneous conjugation
of such a tuple has trivial stabilizer, whence
$\log |y^S|\gg\log |S|/(r+1)$. In an irreducible projective module
of dimension $d>1$, a lift $\rho(y)$ therefore satisfies
\begin{equation}\label{red:LT}
 |\tr\rho(y)|/d\le d^{-c_0/(r+1)}
\end{equation}
for an absolute $c_0>0$, by \cite[Theorem~A]{red-LT}.
Indeed the last term of the derived series of the inverse image
in $\SU(d)$ is a perfect central extension of $S$ acting irreducibly.
Its order is at most $d|S|\le |S|^{3/2}$ and the lifted class has
at least $|y^S|$ elements. This verifies the class size hypothesis
in the character estimate.

For $T$ implementing a nonidentity automorphism $\alpha$ of $S$, put
$x=|\tr T|/d$. Schur averaging gives
\begin{equation}\label{red:schur}
 x^2=\frac1{|S|}\sum_{y\in S}
 \frac{\tr(T\rho(y)T^{-1}\rho(y)^{-1})}{d}
 \le [S:C_S(\alpha)]^{-1}+d^{-c_0/(r+1)} .
\end{equation}
The first term tends uniformly to zero since simple groups of growing
order have no proper subgroups of bounded index. When the rank grows,
$S$ is classical and contains $\SL_j(q)$ for $j=\lfloor h/3\rfloor$,
acting on a subspace and its dual with a nonzero fixed complement.
In the unitary case use matrices over $\F_q$ and in the orthogonal
case use perfectness to obtain the subgroup inside $\Omega$.
The first row unipotent subgroup of this $\SL_j(q)$ has order
$q^{j-1}$. The faithful conjugation module of dimension $d^2$ contains
a nontrivial weight and hence all nontrivial weights, by transitivity
of $\SL_{j-1}(q)$, as well as the identity matrix. Thus $d^2\ge q^{j-1}$.

It follows that the nonidentity automorphisms have $x$ bounded away
from one. If $r=o(\log d)$ or $q\to\infty$, then $x=o(1)$, including
the case of bounded rank by \eqref{red:schur}. In these cases every
nonscalar on $U$ has absolute normalized trace $o(1)$, since a moved
tensor place costs a factor $1/d$. This gives the regular action
exclusion on $P$. We are left with fixed $q$, growing rank, and
$\log D=O(h)$.

\begin{lemma}\label{red:classical}
In this range $x=o(1)$ for automorphisms not induced by a linear
similitude and for linear similitudes with support tending to infinity.
For bounded support $s$ one has, uniformly in the projective module,
\[
 x\le
 \begin{cases}
 q^{-s/2}+o(1)&\text{in the symplectic case for odd }q,\\
 q^{-s}+o(1)&\text{otherwise}.
 \end{cases}
\]
\end{lemma}

\begin{proof}
We specify the standard structure results used here. In sufficiently
large dimension the automorphisms are obtained by semilinear
similitudes and, for the linear groups, also inverse transpose
\cite[Theorem~2.1.4 and Table~2.1.B]{red-KL},
\cite[Sections 3.1 and 3.5]{red-Burness}.
The universal central covers are $\SL,\SU,\Sp,\operatorname{Spin}$,
respectively, with kernel of order prime to $p$
\cite[Lemma~6.3]{red-GKKL}. Indeed the simply connected finite group
is the quotient of the universal cover by the $p$-part of its center
\cite[p.~135]{red-Lub}, which is trivial in this range.
An implementer acts on the lifted representation
via the lifted automorphism, with no additional character by
perfectness. In particular the computations below on unipotent
subgroups hold on their unique $p$-group lifts. The central preimage
of any $p$-subgroup is the product of the central kernel and its
Sylow $p$-subgroup.
By \cite[Corollary~5.6]{red-LT}, for some absolute $\gamma_0>0$,
\[
 |\tr\rho(y)|/d\le q^{-\gamma_0\operatorname{supp}(y)}
 \qquad(y\in S).
\]

Suppose $x\ge\epsilon>0$. By the identity in \eqref{red:schur},
a fixed positive proportion of $y$ have
$\operatorname{supp}(\alpha(y)y^{-1})\le b$ for a fixed $b$.
On the conjugacy orbit of $\alpha$ under $S$, join $u,v$ if
$\operatorname{supp}(uv^{-1})\le b$, identifying $S$ with its inner
automorphisms. Every closed neighborhood contains a fixed proportion
of the vertices, since
$\alpha(y\alpha y^{-1})^{-1}=\alpha(y)y^{-1}$.
The number of components is bounded. The transitive simple group
cannot permute a bounded number of components nontrivially, so the
graph is connected. Along a shortest path the closed neighborhoods of
every third vertex are disjoint. Its diameter is therefore bounded.
Support is subadditive under multiplication by intersecting maximal
eigenspaces. Consequently
\[
 \operatorname{supp}(\alpha(y)y^{-1})\le b'
 \qquad\text{for every }y\in S
\]
for a constant $b'$.

Choose a fixed even $l>b'$. For a semilinear representative $g$
with nontrivial field part, or a linear one with unbounded support
tending to infinity, choose a totally singular $l$-space $X$ with
$X\cap gX=0$, omitting the form condition for $\PSL$. To see this,
choose $v_i$ successively with the $v_i,gv_i$ independent. Orthogonality
to earlier $v_i$ and singularity leave at least
$|K_0|^{h-O(l)-O(1)}$ choices, by using a hyperbolic pair in the
orthogonal quotient, fixing the first coordinate to one and solving
for the other (using the field trace in the unitary case).
Avoid the previous span of the $v_i,gv_i$ and all equations
$gv-\lambda v$ in this span, $\lambda\in K_0$. At most
$|K_0|^{2l+1}$ fibers occur, of size at most $|K_0|^{h-s}$ in
the linear case and $|K_0|^{h/2}$ otherwise. Indeed the kernel
of a semilinear eigenvector equation for $\lambda\ne0$ has dimension
at most $h$ over the fixed field, by expanding in a maximal
$K_0$-independent set of solutions. The case $\lambda=0$ is immediate.

Take $y=1+N$ with $N^2=0$ and image $X$, using a nonsingular alternating
matrix from a dual hyperbolic space to $X$ for orthogonal and unitary
groups, and the identity matrix for symplectic groups. These are
elements of the required groups, as also seen from the unipotent
matrices below. The rank of $\alpha(y)-y$ is between $l$ and $2l$
by the disjoint images of the increments. As $h>4l$, the largest
eigenspace of $\alpha(y)y^{-1}$ is its fixed space, a contradiction.
For $\alpha(y)=a(y^\sigma)^{-t}a^{-1}$ in the linear case take
$N=AB$ with $A,B$ respectively of full column and row rank $l$,
$BA=0$. Choose the rows of $B$ in the annihilator of $\operatorname{im} A$
so that $a(B^\sigma)^t$ has image disjoint from $\operatorname{im} A$,
possible since $h\ge3l$. This gives the same contradiction.

It remains to bound $x$ for bounded $s$. The largest eigenvalue in
the sense of eigenspace dimension is unique and lies in $K_0$.
Divide by it. For $\PSL$, split off a fixed space $X$ of dimension
$\lfloor h/2\rfloor$ disjoint from $\operatorname{im}(g-1)$ and take
a complement $Y$ containing this image. The abelian unipotent group
$\Hom(Y,X)$ has trivial weight of relative multiplicity $o(1)$.
Indeed, a random rectangular matrix here has rank tending to infinity
in probability, so the character estimate above applies on averaging.
The remaining weights correspond via the trace pairing to nonzero
$M:X\to Y$. Only those with $gM=M$ can contribute to the trace.
Multiplicities are constant on $\SL(Y)$-orbits. In such an orbit take
$v$ with $Mv\ne0$. Its values are uniform on $Y\setminus0$, whence
the proportion of fixed weights is at most
$(q^{\dim Y-s}-1)/(q^{\dim Y}-1)\le q^{-s}$.

In the cases with a form the normalized $g$ is an isometry, since
its fixed space has dimension greater than $h/2$ and hence contains
two vectors with nonzero pairing. Split off $l=\lfloor h/4\rfloor$
fixed hyperbolic pairs, possible since the radical of the fixed space
has dimension at most $s$. Write the space as $X\oplus Y\oplus X'$
with $X,X'$ the two dual singular spaces and $Y$ the orthogonal
complement. Let $*$ denote transpose or conjugate transpose, and
$\varepsilon=-1$ for symplectic groups, $1$ otherwise. Use the form
and unipotent subgroup $P_0$ given by
\[
 \begin{pmatrix}0&0&I\\0&J&0\\ \varepsilon I&0&0\end{pmatrix},
 \qquad
 u(A,B)=\begin{pmatrix}I&-\varepsilon A^*J&B\\0&I&A\\0&0&I\end{pmatrix},
 \qquad B^*+\varepsilon B=-A^*JA ,
\]
where $J^*=\varepsilon J$. In even orthogonal characteristic impose
also $B_{ii}=Q_Y(A_i)$ for the columns $A_i$ and the quadratic form
$Q_Y$. Every $A:X'\to Y$ occurs, by the surjectivity of the field
trace for the unitary diagonals. The subgroup $Z_1$ with $A=0$ is
central, with quotient the additive group of the $A$'s. Commutators
of elements with parameters $A,C$ have central parameter
$M^*-\varepsilon M$ for $M=A^*JC$. In particular in the orthogonal
case all central alternating matrices are generated by these
commutators using single columns, and commutators with $\SL(X)$
span the quotient. Hence $P_0$ lies in $\Omega$ in that case.

Let $Z_0$ be the subgroup of central matrices with parameters
$M^*-\varepsilon M$ for all $l$ by $l$ matrices $M$. A uniform member
has a uniform square block of size $\lfloor l/2\rfloor$ off the
diagonal. The fraction of $j$ by $j$ matrices of rank at most $b$
is at most $|K_0|^{2jb-j^2}$ by matrix factorization. Thus the
$Z_0$-fixed space again has relative dimension $o(1)$.
For any irreducible type $\pi$ of $P_0$ nontrivial on $Z_0$ the
central character evaluated at the parameter $M^*-\varepsilon M$
is
\[
 \exp\!\left(\frac{2\pi i}{p}
       \operatorname{Tr}_{K_0/\F_p}\tr(L_0M)\right)
\]
for some nonzero $L_0$. In orthogonal groups and symplectic groups
in even characteristic it vanishes as an additive functional on
symmetric $M$, so $L_0$ is alternating and has rank $j\ge2$.
In the other cases $j=\rank L_0\ge1$.

The commutator pairing on $P_0/Z_1$ has radical
$L_0A^*J=0$, equivalently $AL_0^*=0$, by varying $C$ arbitrarily.
Its nondegenerate quotient is $\Hom(\operatorname{im} L_0^*,Y)$.
Representatives of this quotient in $\pi$ form a basis of $\End\pi$.
Indeed the preimage of the radical acts by scalars, other elements
have trace zero by conjugation, and the matrices span by irreducibility.
On a stable isotypic space the implementer factors as
$T_\pi\otimes T'$ and conjugation by $T_\pi$ permutes that basis
up to phases via $A\mapsto g|_Y A$. Hence
\[
 |\tr T_\pi|^2/(\dim\pi)^2\le |K_0|^{-js}.
\]
Moved components contribute zero. Using $|K_0|=q^2$ in the unitary
case and the lower bounds on $j$ proves the lemma.
\end{proof}

For each simple factor take the points of the natural projective
space, adjoining the hyperplanes in the linear case to accommodate
duality. Each orbit under $S$ grows in size, by irreducibility of the
natural module and the minimum index observation above. For linear
automorphisms of bounded support $s$ the fixed fraction is
$|K_0|^{-s}+o(1)$, by counting eigenlines, also in the dual. Thus
Lemma~\ref{red:classical} gives $F\ge x^2-o(1)$ in the unitary and
odd symplectic cases and $F\ge x-o(1)$ in all other cases. For the
latter, taking the disjoint union over tensor places gives an
exclusion, by the trace gap in \eqref{red:schur} and the cycle bound
for elements moving a place.

\subsection{Bounding the number of tensor factors}

We have proved that for any growing factor all nonscalars have
absolute normalized trace bounded away from one, after extraction.
In bounded dimension the same assertion follows from Jordan's theorem
on finite linear groups. Indeed the abelian normal subgroup of bounded
index in a finite lift acts by scalars by primitivity, so the
projective image has bounded order and the eigenvalue ratios have
bounded order. Thus one rational $\alpha<1$, $\alpha>0$, works along
a subsequence for \emph{all} factors simultaneously. Otherwise one
could select a violating sequence with ratios tending to one and
apply the preceding arguments to that sequence alone.

Let $K_i$ be the projective kernels and $d_i$ the dimensions of the
factors. If there are $l$ factors, take the Cartesian product of
$H$-sets with fixed fractions
$\alpha+(1-\alpha)\mathbf 1_{K_i}$, using trivial and regular
$H/K_i$-sets in the required proportions. Its fixed fraction dominates
$|t_W|$. For every subset $I$,
\[
 [H:\bigcap_{i\in I}K_i]\ge\prod_{i\in I}d_i^2
\]
by irreducibility of the subproduct and the matrix spanning property.
Expanding the product of the fixed fractions and averaging therefore
bounds its normalized orbit count by
$\prod_i(\alpha+(1-\alpha)d_i^{-2})\le(\alpha+(1-\alpha)/4)^l$.
This excludes $l\to\infty$. We may now pass to subsequences for
each of the boundedly many factors.

\subsection{The defining characteristic action in the Heisenberg case}
\label{red:modular}

It remains to analyze the action of $H$ on $E$. The image algebra
of $\F_p[H]$ on the simple module $E$ is a full matrix algebra over
a finite extension of $\F_p$ by the density theorem and Wedderburn's
theorem. On extension to $k$ this gives $e$ distinct simple modules
permuted transitively by field Frobenius. If $e\to\infty$, each
nonzero rank on $E$ is at least $e$, so \eqref{red:heistrace} gives
the regular action exclusion on the projective image. Choose a
primitive system of $b_1$ blocks in one simple module, each of
dimension $d$. Then $m=e b_1 d$. If $g$ moves $j$ blocks,
$s(g)\ge jm/(2b_1)$ by considering the dimension of the fixed space
on each cycle and on each field conjugate. Thus
\[
 1-|t_U(g)|\ge 1-p^{-jm/(4b_1)}
 \ge (j/b_1)(1-p^{-m/4}).
\]
This excludes $b_1\to\infty$ by the transitive action on the blocks.
We may take $e,b_1$ bounded and $d\asymp m$.

Let $H_1$ stabilize $B_1$ and $L$ be its image on $B_1$. Put
$s_1(x)=\rank(x-1\mid B_1)$ for $x\in L$. An $L$-set with normalized
orbit count $o(1)$ and fixed fraction at least $p^{-s_1(x)/2}-o(1)$
uniformly gives an exclusion upon inflation and induction to $H$,
provided it fixes all points for $x=1$. Indeed an element moving a
block has $s(g)\ge d$. Otherwise $s(g)$ dominates the rank on each
block, and the induced fixed fraction is the mean of the fractions on
the blocks. For $s(g)=0$ the inequality is exact, and for $s(g)>0$
we have the uniform gap $|t_U(g)|\le p^{-1/2}$.
In particular, the regular action of $L$ suffices if its minimum
positive $s_1$ tends to infinity, since $|L|\ge d$ by irreducibility.

We can therefore fix $C$ such that the normal subgroup $L_0$
generated by elements with $s_1\le C$ contains a nonidentity element
of this kind. Let $Z$ be the scalars in $L$. For $d>C$ we can choose
a minimal nontrivial normal subgroup $A/Z$ of $L/Z$ in $L_0Z/Z$.
The restriction of $B_1$ to $A$ is homogeneous and semisimple even
in characteristic $p$. The conjugates of a simple submodule span,
and the isotypic spaces would otherwise give a block system.
For $g$ with $s_1(g)\le C$ and any $x\in L$ we have
$s_1([g,x])\le2C$ by subadditivity of rank distance to the identity.

If $A/Z$ is elementary abelian, each nonscalar $x\in A$ has
$s_1(x)\ge d/2$. Indeed some $y\in A$ conjugates $x$ to a distinct
scalar multiple, since a central element of $A$ acts by scalars by
homogeneity. The two corresponding eigenspaces have the same
dimension and zero intersection. Thus all $[g,x]$ with $x\in A$
and $s_1(g)\le C$ are trivial for large $d$, since even a nonidentity
scalar has rank distance $d$. This would make $A\subseteq L_0Z$
abelian and hence scalar, a contradiction.

If $A/Z=S^t$ with $S$ nonabelian simple and $t\ge2$, the preimages
$A_j$ of the factors commute pairwise. A simple $A$-type is a tensor
product of simple modules of the $A_j$. Indeed a simple submodule for
one factor and its translates under the others span the type and
are isomorphic for the first factor. Applying the same argument to
the multiplicity space proves the assertion by induction. The degrees
are equal by transitivity, so each is at most $\sqrt d$. Consequently
each nonscalar of a single $A_j$ has rank distance at least $\sqrt d$
on $B_1$. If $g$ as above fixes a place, its commutators with that
$A_j$ are trivial. If it moves the place, choose $x,y\in A_j$ with
noncommuting projective images. Then $[[g,x],y]\in A_j$ is
projectively nontrivial and has rank distance at most $4C$, again
impossible. Thus $L_0$ would centralize $A$, a contradiction.

We are left with $A/Z=S$ simple. Some $[g,x]$ as above with $x\in A$
has nontrivial projection to $S$, since scalar commutators here would
be trivial. Any set of conjugates of this commutator by $A$ generating
$S$ modulo $Z$ has no common nonzero fixed vector. Such a vector would
span an $A$-invariant line, contrary to homogeneity and the nonscalar
action. Each fixed space has codimension at most $2C$, so $|S|\to\infty$.
For groups of Lie type, the conjugate generation bound gives $d=O(r+1)$,
and hence $S$ is classical of growing rank. We first dispose of
the other possibility in the classification.

\paragraph{Alternating groups in characteristic $p$.}
Suppose $S=A_h$ and take the $h$ letters with $L$ acting by conjugation.
If $g\in L$ has bounded $s_1(g)=s$ and moves $j$ letters, choose a
set of at least $j/3$ moved letters disjoint from its image by taking
alternate letters in each cycle, omitting the last for odd lengths.
Choose $\ell\in\{3,5\}$ different from $p$. On this set disjoint
$\ell$-cycles generate an elementary abelian group $R$ of rank at
least $\lfloor j/(3\ell)\rfloor$. The map
$u\mapsto gug^{-1}u^{-1}$ embeds $R$ in $S$ by disjointness. Its
commutator lifts $[g,\tilde u]$ in $A$ have rank distance at most
$2s$ and form a group since a defect of multiplicativity would be scalar
of rank distance at most $6s<d$. These matrices are simultaneously
diagonalizable and their weights span the dual of $R$ by faithfulness.
Averaging rank distances gives
\[
 2s\ge(1-1/\ell)\lfloor j/(3\ell)\rfloor.
\]
Thus $j=O(1)$ for bounded $s$, and for growing $s$ the bound
$p^{-s/2}=o(1)$ suffices. This proves the uniform estimate required
for the action on the letters and excludes this case.

\paragraph{Characteristic and module.}
Write $q=\ell^a$ temporarily. The triangular unipotents in the copy
of $\SL_{\lfloor h/3\rfloor}(q)$ above give
\[
 h^2\log q\ll\log|S|\le\log|\GL_m(p)|\le m^2\log p ,
\]
since $L$ is a quotient of a subgroup of $\GL_m(p)$. As
$m\asymp d=O(h)$, this fixes $q$ on a subsequence and gives $h\asymp m$.
If $\ell\ne p$, the same unipotents imply
\[
 h^2\ll v_\ell(|S|)\le\sum_{j=1}^m v_\ell(p^j-1)=O_{p,\ell}(m),
\]
a contradiction. The last equality follows by lifting the exponent
at multiples of the order of $p$ modulo $\ell$, separating even and
odd $j$ for $\ell=2$, and using $\sum_{j\le m}v_\ell(j)=O_\ell(m)$.
Thus $q=p^a$.

Since $A=A'Z$, the group $A'$ is perfect and is a central extension
of $S$. Write $B_1=T\otimes k^w$ by homogeneity, with $T$ an irreducible
$A'$-type. Pull $T$ back to the universal cover. By Steinberg's
theorems as stated in \cite[Theorems~2.2 and 2.3]{red-Lub}, it is
a tensor product of field twists of modules with $p$-restricted
highest weights. By \cite[Theorem~5.1 and Table~2]{red-Lub} in
growing rank, each nontrivial such module has dimension at least
$r$ and the only ones of dimension $O(r)$ are natural modules
and their duals, with our convention for odd orthogonal groups in
even characteristic. The table applies since its degree cutoff grows
cubically in $r$. Since $\dim T\le d=O(r)$ there is exactly one
nontrivial factor. Thus $\dim T=h$, $w=O(1)$ and the image of $A'$
on $T$ is the full natural group $\mathcal C$ of the respective type.

By normality each $g\in H_1$ acts on $B_1$ as $C_g\otimes D_g$,
with $C_g$ normalizing $\mathcal C$, using the matrix algebra
argument again. Applying the $|K_0|$-power Frobenius to $C_g$ gives
the same conjugation on $\mathcal C$. Absolute irreducibility makes
the two matrices proportional, so normalizing one entry to one
gives a matrix over $K_0$. The projective centralizer of the perfect
group $\mathcal C$ is trivial. Therefore the projective image on $T$
is precisely the conjugation image on $S$, which contains $S$.

\paragraph{Excluding the linear group.}
Suppose $S=\PSL_h(q)$, and put $J_0=\bigcap_{x\in H}xH_1x^{-1}$.
Its image in $L$ is normal of bounded index and contains $A'$.
Indeed its intersection with $A$ maps onto $S$ by simplicity and growth,
and taking commutators removes scalars. The restriction of $E$ to
$J_0$ is semisimple by the normal subgroup argument above, over both
$\F_p$ and $k$. Every simple $k[J_0]$-type lies in a conjugate and
field twist of $B_1$, by projecting to the blocks. For a type
occurring in $B_1$, restriction to the inverse image of $A'$ in $J_0$
is a sum of copies of $T$. No field twist of $T$ is dual to $T$,
since in a single $\SL_3(q)$ block the trace and inverse trace can be
prescribed independently by companion matrices of $X^3-uX^2+vX-1$.
This statement survives conjugation and field twist. Thus no simple
$\F_p[J_0]$-type in $E$ is self-dual, since its absolute types form a
single field orbit.

The $\F_p[J_0]$-isotypic components $E_i$ of $E$ consequently occur
in dual pairs under the symplectic form. The group $H$ permutes them
transitively, so each has dimension tending to infinity. Take the
disjoint union of their vector sets. Each component is irreducible
for its stabilizer, as otherwise the direct sum of translates of a
proper submodule would contradict irreducibility of $E$. Hence each
nonzero orbit in a component has size at least its dimension, so the
normalized orbit count tends to zero. If $g$ preserves all components,
the two ranks in each dual pair are equal, and the fixed fraction
on each component is at least $p^{-s(g)/2}$. If $g$ moves a component
then $s(g)$ is at least its dimension, giving the same exclusion
with $o(1)$ error. This rules out $\PSL$.

Finally, a subgroup of bounded index contains a normal subgroup
of bounded index by the coset action. A composition factor of
unbounded order in a quotient of such a subgroup is therefore a
composition factor of the original group for all sufficiently large
indices of the sequence. This applies to $H_1$ and to the stabilizers
of simple tensor places in the complex case. It completes the proof
of Proposition~\ref{red:reduction}.
\section{The exceptional dimensions}\label{sp:section}

We now determine the possible degrees of the growing factors in
Proposition~\ref{red:reduction}. We use the number field bound $D_*$,
equal to $4\pi e^\gamma$ unconditionally and to $8\pi e^\gamma$ under
the Riemann hypothesis for the relevant Dedekind zeta functions.

\begin{theorem}\label{sp:families}
Fix $1<B<D_*$ and put $R_B=\log B/\log(D_*/B)$. For all sufficiently
large $n$, if $\dim V=n$ and $\delta_V\le B$, then $n=bD$ for a positive
integer $b=O_B(1)$. Some simple composition factor $S$ of the image
and the degree $D$ occur together in the following table, where $q=p^a$
is a prime power.
\[
\begin{array}{lll}
\toprule
\text{Source} & S & D\\
\midrule
\text{Weil} & \PSU_h(q) &
 (q^h+q(-1)^h)/(q+1),\quad(q^h-(-1)^h)/(q+1)\\
\text{Weil} & \operatorname{PSp}_{2r}(q),\ p>2 &(q^r\pm1)/2\\
\text{Heisenberg} & \PSU_h(q) & q^h\\
\text{Heisenberg} & \operatorname{PSp}_{2r}(q) & q^r\\
\text{Heisenberg} & \mathrm{P}\Omega^\pm_{2r}(q),\ p=2 & q^r\\
\bottomrule
\end{array}
\]
The parameters satisfy
\begin{equation}\label{sp:qbound}
 p\le R_B,\qquad q\le R_B^2,\qquad
 q\le R_B\quad\text{if $p=2$ or $S$ is unitary}.
\end{equation}
Consequently there are $O_B(1)$ such distinct dimensions in $[X,2X]$,
and $O_B(\log(2X))$ up to $X$.
\end{theorem}

\subsection{Uniqueness of the growing factor}
Take a sequence with $n\to\infty$ and $\delta_V\le B$ and pass to
subsequences as in Proposition~\ref{red:reduction}. Write
$V=\operatorname{Ind}_H^G W$ and take the projective tensor factors of
the primitive representation $W$. We use the following consequence of
Lemma~\ref{red:comparison}. If an $H$-set has a vanishing ratio of the
number of orbits to its size and its fixed fraction $F$ satisfies
\[
   1-F(g)\le (c+o(1))(1-\Re t_W(g)),\qquad c\ge1,
\]
uniformly on $H$, then $D_*\le B^c$. It is enough that the inequality
hold on average over the generators of each cyclic subgroup, or even
on average over each subgroup. We may sum over the ramification groups
and induce. In particular, $c=1$ is impossible. We absorb a uniform
additive $o(1)$ in the coefficient whenever $1-\Re t_W$ is bounded
away from zero and the other elements fix the whole set.

For a growing complex factor $U$ with minimal normal subgroup $S^t$
in its projective image, take the disjoint union of its $t$ sets of
projective points. When $t\ge2$ and $g$ preserves each simple factor,
let $x_i$ be the absolute normalized traces on the corresponding
tensor factors. The estimates of Lemma~\ref{red:classical} give
\[
   F(g)\ge t^{-1}\sum_i x_i^2-o(1)
       \ge \Big(\prod_i x_i\Big)^{2/t}-o(1)
       \ge |t_W(g)|-o(1).
\]
Moving any factor makes $|t_W(g)|=o(1)$ by the trace formula for a
tensor cycle. The projective kernel fixes all points, and off it the
absolute normalized trace on $U$ is uniformly separated from $1$.
Thus $t=1$.

For a growing Heisenberg factor take the set of all vectors of $E$.
If $P$ is the action of $g$ there and $s=\rank(P-I)$, then
\eqref{red:heistrace} gives
\begin{equation}\label{sp:trace}
    |t_U(g)|^2\in\{0,p^{-s}\},\qquad F(g)=p^{-s}.
\end{equation}
For $s=0$ nonzero trace forces the lift to commute with every $D_x$.
Every nonzero vector orbit spans $E$, so the orbit
ratio tends to zero. Thus in either construction
$F\ge |t_U|^2-o(1)$, with the same separation from $1$ off the
projective kernel. If two factors $U_1,U_2$ grow, take enough copies
of their sets to give equal sizes, then their disjoint union. It has
\[
 F\ge \tfrac12(|t_{U_1}|^2+|t_{U_2}|^2)-o(1)
      \ge |t_W|-o(1).
\]
This is again impossible. Since the number of factors is bounded,
there is a unique growing $U$. Writing $W=U\otimes T$ projectively,
we get $n=bD$ with $D=\dim U$ and $b=[G:H]\dim T$ bounded.

\subsection{Symplectic characters at bounded level}
In the complex case the restriction to the simple group lifts to an
irreducible representation of $\Sp_{2r}(q)$ for odd $q$, or of
$\SU_h(q)$, by \cite[Lemma~6.3]{red-GKKL}. An operator implementing
an automorphism is unique up to scalars by perfectness of the cover
and Schur's lemma. Only linear similitudes with bounded codimension
of a largest eigenspace need consideration. In every other case
the absolute trace ratio tends to zero by Lemma~\ref{red:classical}.
A unique largest eigenspace of dimension greater than half the
natural dimension is defined over the natural field. The form is
nonzero on it, so dividing the similitude by the corresponding
eigenvalue gives an isometry $g$ with $s=\rank(g-I)$ bounded.

Here is the small support calculation for the symplectic group. We
give the commutant argument to identify exactly the constituents that
appear for the first time at a given tensor power. It is related to
the eta correspondence of \cite[Theorem~3.3.3]{sp-Howe} and the
spaces in \cite[Lemma~II.7]{sp-MG}.

\begin{lemma}\label{sp:odd}
Let $q$ be fixed and odd, $A$ symplectic of dimension $2r$ over
$\F_q$, and $\pi$ an irreducible complex representation of $\Sp(A)$
with $\log\dim\pi=O(r)$ as $r\to\infty$. Its level $j$, the least
power of the sum of the two full Weil characters containing $\pi$,
is bounded. For fixed $j\ge1$ and $s=\rank(g-I)$ bounded,
\[
   \frac{|\tr\pi(g)|}{\dim\pi}=q^{-js/2}+O_{q,j,s}(q^{-r}).
\]
At level one the only degrees are $(q^r\pm1)/2$.
\end{lemma}
\begin{proof}
By \cite[Definition~3.2(i), Theorem~3.5]{sp-GLT2}, we have
$j\le3(k-1)$ if
$\dim\pi<q^{rk-k(k+1)/2}((q-1)/2)^k$ for a positive integer $k$.
Choose $k$ fixed and sufficiently large. We may take $r\ge\max(3,j)$.

Fix a nontrivial additive character $\psi$ of $\F_q$.
For a nondegenerate symmetric space $(B',\beta)$ of dimension $j$,
realize the Weil representation of $\Sp(A\otimes B')$ on
$\mathcal H_{B'}=\C[(B')^r]$ in a symplectic basis of $A$. With
$\beta_r$ the sum of $r$ copies of $\beta$, its Weyl operators are
\[
 (D_{x,y}f)(u)=
 \psi\big(\beta_r(u,y)+\tfrac12\beta_r(x,y)\big)f(u+x).
\]
They form an orthogonal basis of the matrix algebra. The Weil action
is linear and sends $D_v$ to $D_{gv}$ by conjugation
\cite[(1.1), Theorem~1.3.1]{sp-Hadani}. It is unitary since it
normalizes the unitary Weyl operators and has finite image.
Restricted to $\Sp(A)$ it gives a representation $\omega_{B'}$.
Orthogonal sums of coefficient spaces give tensor products, since the
implementers agree up to a character of the perfect group $\Sp(A)$.
Diagonalization and the two square classes of additive characters
\cite[Proposition~2.3.3]{sp-Howe} show that $\pi$ occurs for some $B'$.
The action $R_bf(u)=f(b^{-1}u)$ of $C=\mathrm O(B')$ implements
$1\otimes b$ and commutes with $\omega_{B'}$ by the same perfectness
argument. Counting fixed Weyl operators gives
\begin{equation}\label{sp:weyl}
  |\tr(\omega_{B'}(g)R_b)|^2=q^{\dim\ker(g\otimes b-I)} .
\end{equation}

For every maximal totally singular subspace $M$ of
$B'\oplus(-B')$, of dimension $j$, put
\[
 K_M(u,v)=\prod_{i=1}^r \mathbf{1}_{(u_i,v_i)\in M}.
\]
These matrices form a basis of $\End_{\Sp(A)}\mathcal H_{B'}$.
Indeed, in the tensor product with the conjugate representation,
the translations and modulations indexed by $M^r$ fix precisely
the line of $\mathbf{1}_{M^r}$. Modulation forces support on
$(M^\perp)^r=M^r$ and translation forces constancy there.
The line is stable under $\Sp(A)$ because $A\otimes M$ is stable,
and hence fixed by perfectness. Evaluating at tuples spanning $M$
proves independence. By \eqref{sp:weyl} the dimension of the commutant
is the number of orbits on $A^j$, namely
\[
    \sum_{i=0}^j \genfrac{[}{]}{0pt}{}{j}{i}_q q^{i(i-1)/2}.
\]
Indeed a map $\F_q^j\to A$ is determined up to isometry by its kernel
and the alternating form on the quotient, by Witt extension. Every
such form occurs since $r\ge j$. To count the $M$, split the hyperbolic
space as $X\oplus X^\vee$. For fixed $M\cap X$ of codimension $i$
in $X$, pass to its orthogonal quotient. Transverse maximal singular
spaces there are graphs of alternating matrices of size $i$. This
gives the same sum, with Gaussian binomial coefficients.

Put $R=\{u\in B':(u,0)\in M\}$. For $R=0$, $M$ is the graph of an
isometry and $K_M$ is the corresponding $R_b$. Otherwise the range of
$K_M$ is supported on $(R^\perp)^r$ and constant on cosets of $R^r$.
Splitting off a hyperbolic space $R\oplus R'$ identifies this space
of functions with
$\C\mathbf{1}_{R^r}\otimes\mathcal H_{R^\perp/R}$.
The first line is fixed by the argument just given, so all constituents
in the range have level at most $j-2\dim R$.
Consequently the image of $\C[C]$ on the part of exact level $j$
surjects onto the product of the full matrix algebras of its multiplicity
spaces. These spaces are therefore irreducible and pairwise
inequivalent as $C$-modules.

Let $\tau$ denote the character of the multiplicity space for $\pi$.
The character
\[
    |C|^{-1}\sum_{b\in C}\overline{\tau(b)}\,
                       \tr(\omega_{B'}(g)R_b)
\]
contains $\pi$ once and otherwise only lower levels. Their total
degree is $O_{q,j}(q^{r(j-1)})$, since each occurs in a lower tensor
power and the commutant dimension bounds the sum of multiplicities.
For $b=1$ the displayed summand including its prefactor has modulus
$\tau(1)q^{rj-js/2}/|C|$. For $b\ne1$, the rank of $g\otimes b-I$ on
$\ker(g-I)\otimes B'$ alone is at least $2r-s$,
so \eqref{sp:weyl} bounds the rest by $O_{q,j,s}(q^{r(j-1)})$.
Comparing with $g=1$ proves the formula. At $j=1$ the commutant
has dimension two and the even and odd functions form the two
irreducible summands.
\end{proof}

For $j\ge2$ the ratio in Lemma~\ref{sp:odd} is at most
$q^{-s}+o(1)$, already attained as a lower bound for the fixed
fraction on projective points by the main eigenspace. The estimate is
uniform by passing to subsequences of elements, using the vanishing
statement for unbounded support or nonlinear automorphisms. Thus
$c=1$ would work. Only $j=1$ survives.

\subsection{The unitary characters}\label{sp:unitary}
Write $G_0=\GU_h(q)$ for the full isometry group over $\F_{q^2}$ and
$S_0=\SU_h(q)$. Every linear similitude can be multiplied by a scalar
to obtain an isometry, by surjectivity of the norm. Take an irreducible
constituent $\chi$ of the induction to $G_0$ of our lift to $S_0$.
Then $D\le\chi(1)\le(q+1)D$, so $\log\chi(1)=O(h)$.
Use the Weil character
\[
   \tau_h(g)=(-1)^h(-q)^{\dim_{\F_{q^2}}\ker(g-I)} .
\]
The level $j$ of $\chi$ is the smallest exponent for which some
linear twist of $\chi$ occurs in $\tau_h^j$. True level omits the
twist. By \cite[Theorem~1.2]{sp-GLT},
$\chi(1)\ge q^{j(h-j)}/2$, and for $j>h/2$ it exceeds
$q^{h^2/4-2}$. Hence $j$ is bounded. By
\cite[Corollary~8.6(i)]{sp-GLT}, once $j<h/2$ the restriction is
irreducible and the lift has a unique extension of true level $j$.
Use this extension as $\chi$. An operator inducing the same
automorphism as $g\in G_0$ is a scalar times the matrix affording
$\chi(g)$.

After normalizing the main eigenvalue to $1$, for fixed $j,s$ we have
\begin{equation}\label{sp:unitratio}
  |\chi(g)|/\chi(1)=q^{-js}+O_{q,j,s}(q^{-h}).
\end{equation}
Indeed, restrict $\tau_{hj}$ along the tensor action of
$G_0\times C$, where $C=\GU_j(q)$. Since
$\tau_{hj}(g\otimes1)=\tau_h(g)^j$, for some $\alpha\in\Irr(C)$
the multiplicity character
\[
  |C|^{-1}\sum_{z\in C}\overline{\alpha(z)}\,\tau_{hj}(g\otimes z)
\]
contains $\chi$. By \cite[Theorem~1.1(iii)]{sp-GLT} it contains
$\chi$ once and otherwise only constituents of smaller true level.
The range required there is $j\le h/2$ in odd characteristic and
$j\le\sqrt{h-3/4}-1/2$ in even characteristic. Both hold eventually.
The degrees of the remaining constituents sum to $O_{q,j}(q^{(j-1)h})$.
Indeed, each is at most $q^{(j-1)h}$ and the multiplicities are bounded
in sum by $\langle\tau_h^j,\tau_h^j\rangle$. This inner product counts
orbits of $j$ vectors, determined by the linear relations and Hermitian
Gram matrix by Witt extension. The $z=1$ term has modulus
$\alpha(1)q^{j(h-s)}/|C|$. For $z\ne1$ the fixed dimension is at most
$(j-1)(h-s)+js$ by restriction to the main eigenspace tensored with the
second space and passage to the quotient. Comparison at the identity
now proves \eqref{sp:unitratio}.

The fixed fraction on projective points is at least $q^{-2s}-o(1)$.
Thus $j\ge2$ is excluded as before. For $j=1$, projection to a
character $\nu$ of the scalar center gives the character
\begin{equation}\label{sp:unitproj}
 \theta_\nu(g)=\frac1{q+1}\sum_{\lambda^{q+1}=1}
        \overline{\nu(\lambda)}\,\tau_h(\lambda g).
\end{equation}
The degrees are respectively $(q^h+q(-1)^h)/(q+1)$ for $\nu=1$
and $(q^h-(-1)^h)/(q+1)$ otherwise. All projections are nonzero,
and $\langle\tau_h,\tau_h\rangle=q+1$ by the orbits of vectors
(zero, nonzero isotropic, and one per nonzero norm).
Thus each is irreducible, and remains irreducible on $S_0$ by the
same restriction result. For automorphisms outside the linear
similitudes the absolute trace ratio is $o(1)$.

\subsection{The natural module in the Heisenberg case}

Retain the notation of Proposition~\ref{red:reduction}. Write
$m=\dim_{\F_p}E$, so $D^2=p^m$. Over $k=\overline{\F}_p$ we have
$e$ Frobenius conjugate simple modules, each with $b_1$ blocks. For
one block $B_1$ the stabilizer $H_1$ has image containing the normal
subgroup $A$ with $A/Z=S$. The derived group $A'$ acts on
$B_1=T_0\otimes k^w$ through a natural module $T_0$ of dimension $h$
(up to duality and Frobenius twist) and trivially on $k^w$. Thus
$m=e b_1 w h$. Write $f=2a$ for the unitary groups and $f=a$ otherwise.

\begin{lemma}\label{sp:mult}
We have $e b_1=f$ and $w=1$. The orthogonal case in odd
characteristic is impossible.
\end{lemma}
\begin{proof}
Let $J$ be the core of $H_1$ in $H$. Its image on $B_1$ contains
$A'$ because the index is bounded, $A'$ is perfect and its simple
central quotient has order tending to infinity. Restriction to $J$
is semisimple. In fact each simple $H$-module is spanned by the
conjugates of a simple $J$-submodule. Each simple $J$-type $Y$ in
$B_1$ restricts, via the image on the block, to copies of $T_0$ on
$A'$. In particular $h\mid\dim Y$.

The traces on $T_0$ run through $\F_{p^f}$. To see this, use three
hyperbolic pairs and put on their two singular halves the matrices
$M$ and $(M^{-1})^t$, or $M$ and $(\overline M^{-1})^t$ in the
unitary case, acting trivially on the complement. We may use every
$M\in\SL_3(\F_{p^f})$ since the embedded group is perfect. A companion
matrix of $X^3-uX^2-1$ has trace $u$ and inverse trace zero.
Duality and a field twist preserve the assertion. Consequently a
Frobenius twist by $p^i$ can fix the isomorphism type of $Y$ only if
$f\mid i$, by restricting to $A'$ and comparing the simple types.
The same argument applies on all conjugate blocks. The multiplicities
on each Frobenius orbit are equal, so $f\mid e b_1 w$.

For $g\in H$ let $s=\rank(g-I\mid E)$. Induce the projective points
of $T_0$ over $\F_{p^f}$ from $H_1$ to $H$ and denote the fixed
fraction by $F_0(g)$. Its orbit ratio tends to zero since the natural
simple group has no fixed projective point and its minimum proper
subgroup index tends to infinity. When a block moves, $s$ is at least
its dimension. Otherwise let $s_i$ be the codimension of a largest
eigenspace on the natural factor of block $i$. Triangularizing the
multiplicity matrix gives $s\ge ew\sum_i s_i$, since every diagonal
block of $g-I$ has rank at least $s_i$ and the ranks on the $e$
conjugates coincide. For $s$ bounded the main eigenvalues lie in
$\F_{p^f}$. By convexity,
\[
 F_0(g)\ge b_1^{-1}\sum_i p^{-f s_i}-o(1)
       \ge p^{-fs/(e b_1 w)}-o(1).
\]
The last bound holds uniformly, as for unbounded $s$ tending to
infinity it follows from nonnegativity, and for $s=0$ all points
are fixed. If $e b_1 w\ge2f$, \eqref{sp:trace} now gives $c=1$.
We conclude that $e b_1 w=f$.

It follows that $E\otimes k$ on $J$ consists of one Frobenius orbit
of length $f$, each type of dimension $h$ occurring once. No two of
these types can occur in $B_1$ together, since their restrictions to
$A'$ would be different twists of $T_0$, distinguished by the same
trace calculation. Hence $w=1$. In the orthogonal case $T_0$ is
self-dual. The dual of a type in $B_1$ must occur and must be the
same type, again by restriction to $A'$ and the trace calculation.
Thus the invariant alternating pairing on $E$ is nondegenerate on
that type. In odd characteristic this contradicts uniqueness up to
scalars of the invariant bilinear form on the natural orthogonal
module.
\end{proof}

In particular $D=p^{fh/2}$ gives the three Heisenberg rows of the
table. For $g\in J$ the rank $s$ is a multiple of $f$, since it is
the sum over a single Frobenius orbit. For $g\notin J$ a block moves
and $s\ge h$. In the nonunitary case the $f$ summands are pairwise
orthogonal for the alternating pairing, by the self-duality argument
in the proof. When $s=f$ each is acted on by a symplectic
transvection.

\subsection{The bounds on the field size}

We explain how the estimates of traces yield \eqref{sp:qbound}.
If $F\ge u^2-o(1)$ with $u=|t_U|$, the inequality
$1-u^2=(1+u)(1-u)$ allows $c=1+\alpha$ whenever
$u\le\alpha+o(1)$ off the projective kernel, with $\alpha<1$.
Thus the unitary cases have $c=1+1/q$, using the projective points
in the complex case and all vectors of $E$ in the Heisenberg case.
The other cases have at least the estimate $c=1+1/\sqrt q$.
For odd $p$ this suffices to obtain $c\le1+1/p$ unless $q=p$.
The issue then is rank one.

\begin{lemma}\label{sp:rankone}
Suppose $P$ on the displacement space over $\F_p$ has
$\rank(P-I)=1$. Even with an arbitrary tensor factor, the average of
$t_W$ over generators of the same cyclic group is at most $1/2$
for $p=2$ and at most $1/(p-1)$ for odd $p$.
\end{lemma}
\begin{proof}
Take a lift $S_1$ on $U$ of order dividing the order of the element,
putting the inverse phase on the other factor. A zero trace stays
zero on all generators by Galois conjugacy. Otherwise $S_1$ commutes
with each $D_x$ with $Px=x$, since a nontrivial commutation phase
would force zero trace. The displacement basis then puts $S_1$ in
the span of $D_x$ for $x\in\ker(P-I)^\perp=\F_p v$.
Take $D_v^p=1$ and $D_y$ with $D_vD_y=\zeta_p D_yD_v$, where
$\zeta_p$ is a primitive $p$th root. On the equally large
$\zeta_p^j$ eigenspaces of $D_v$, permuted cyclically by $D_y$,
the lift is scalar $b_j$. With $Py=y+dv$, $d\ne0$, the relation
$S_1D_yS_1^{-1}=c_0 D_yD_v^d$ gives
\[
 b_{j+1}/b_j=c_0\zeta_p^{dj},\qquad
 c_0^p\zeta_p^{dp(p-1)/2}=1 .
\]
Each eigenvalue of the remaining factor simply multiplies this list
by a root of unity. For $p=2$ the pair is $\alpha,\pm i\alpha$.
If one equals $1$ the other averages to zero. Otherwise each average
is at most $1/2$, since the mean of primitive roots of order $l>1$
is $\mu(l)/\varphi(l)$.

For odd $p$ the list has the form $\alpha\zeta_p^{Q(j)}$ for a
quadratic polynomial with nonzero quadratic term. If $p^2$ divides
the order of $\alpha$ all means vanish. Otherwise absorb its $p$-part
in the constant term, leaving a root of order $l$ prime to $p$.
If $Q$ now has $z$ roots, the mean is
$\mu(l)(z-1)/(\varphi(l)(p-1))$ by the Chinese remainder theorem.
Use $0\le z\le2$.
\end{proof}

For odd $q=p$ the Heisenberg rank one comparison now follows from
\[
  \frac{1-1/p}{1-1/(p-1)} =1+\frac1{p(p-2)}\le1+\frac1p.
\]
For the complex symplectic factor the same calculation applies to
the full Weil module on the displacement space $\F_p^{2r}$.
At $s=1$, projection to the required even or odd summand changes
the normalized trace by $o(1)$ uniformly on generators. Indeed the
projector uses the central $-I$ and the two full Weil traces at $g$
and $-g$, the second of modulus $1$ by \eqref{sp:weyl} since $g$
is a transvection. This holds for every generator power, with scalar
twists or the eigenvalues of the other factor included. One may
average over units modulo a common multiple of all orders, which
preserves each mean. The fixed fraction is at least $1/p-o(1)$.
This proves $c=1+1/p$ in both cases.

It remains to obtain $c=1+1/q$ for the nonunitary Heisenberg
case in characteristic two. Use all vectors. Only the rank $s=a$
needs work. For this rank $P$ acts on each of the $a$ fixed
$J$-summands of Lemma~\ref{sp:mult} by a transvection, so $P^2=1$.
Suppose a lift $S_1$ has nonzero trace. Its square is projectively a
displacement $z\in E$. Indeed any operator centralizing $E$
projectively multiplies each displacement by a character of $E$,
which is realized by some displacement by nondegeneracy, and the
remaining operator is scalar.

Write $\langle\ ,\ \rangle$ for the commutator pairing. The operator
$S_1$ commutes with $D_xD_{Px}$ since $x+Px$ is fixed, as in
Lemma~\ref{sp:rankone}. Writing $S_1D_xS_1^{-1}=c_xD_{Px}$ gives
\[
 (-1)^{\langle z,x\rangle}=c_xc_{Px}=(-1)^{\langle x,Px\rangle}.
\]
Thus $\langle z,x\rangle^2=\langle x,Px\rangle$ over $k$ as well,
since both quadratic forms have zero polar form and agree on an
$\F_2$-basis. On each summand write
$Px=x+d\langle x,v\rangle v$ with $d\ne0$.
The projection $z_i$ of $z$ there must be $\sqrt d\,v$.
In particular $z\ne0$, and $z$ determines $P$ on all summands.

For any subgroup $I\le H$ let $I_0$ be the kernel of the action on
$E$ and let $u_0$ be the size of its projective image on $U$, a
subgroup of $E$. Write $v_P$ for the average of $\Re t_W$ on the
coset indexed by $P\in I/I_0$. Then $v_P\le v_1\le1/u_0$ by
projection onto $W^{I_0}$ and the trace zero of nonidentity
displacements. Every coset of rank $a$ with $v_P>0$ supplies a
nonzero displacement $z$ in that image by squaring a lift with
nonzero trace. Distinct such cosets supply distinct $z$.
If their number is $k_0$, group them with the identity coset.
The sum of $1-F$ there is at most
\[
 k_0\le (k_0+1)(1-1/u_0)\le\sum_P(1-v_P),
\]
where the sum is over this group of cosets. On each remaining
coset either $v_P\le0$ or $s\ge2a$, which suffices. This proves the
required comparison on every subgroup.

\begin{proof}[Conclusion of the proof of Theorem~\ref{sp:families}]
Substituting the coefficients just proved in $D_*\le B^c$ gives
\eqref{sp:qbound}. The simple group $S$ is a composition factor of
a subgroup of bounded index. The core of that subgroup in $G$ has
bounded index too, so $S$, whose order tends to infinity, occurs in
the core and hence in $G$. The bounded integer $b$ may be bounded
uniformly in terms of $B$. Otherwise choose a sequence with the
least possible $b$ tending to infinity, contradicting the
subsequence construction. Separating the two parities if necessary
leaves finitely many sequences $Aq^k+C$ with $A>0$, each with a
bounded number of terms in $[X,2X]$. This proves both counts.
\end{proof}

\begin{corollary}\label{sp:smooth}
Fix $1<B<D_*$ and a finite set of primes $\Sigma$. Put
$n_\Sigma=\prod_{\ell\in\Sigma}\ell^{v_\ell(n)}$. If $\delta_1(n)\le B$,
then either
\[
 n_\Sigma\ll_{B,\Sigma}\log(2n)
 \qquad\text{or}\qquad
 n=b p^j,\quad p\in\Sigma,\quad p\le R_B,\quad b=O_B(1).
\]
In particular, on any sequence $n\to\infty$ with
$n_\Sigma/\log n\to\infty$ and
$n/p^{v_p(n)}\to\infty$ for every $p\in\Sigma$, one has
$\liminf\delta_1(n)\ge D_*$. Examples are $n=6^k$, $n=k!$ and
$n=2^k(2k+1)$. For every fixed prime $p$,
\[
            \liminf_{k\to\infty}\delta_1(p^k)\ge D_*^{p/(p+1)}.
\]
\end{corollary}
\begin{proof}
In the Heisenberg rows of Theorem~\ref{sp:families} the assertion is
immediate. In the Weil rows $n$ divides $bq(q^{2j}-1)$ for some
$j\in\{h-1,h,r\}$ as appropriate, so $j\ll_B\log(2n)$.
For any fixed $\ell\nmid q$, lifting the exponent gives
\[
 v_\ell(q^{2j}-1)\le v_\ell(j)+O_{q,\ell}(1).
\]
For odd $\ell$ use multiples of the order of $q^2$ modulo $\ell$.
For $\ell=2$ use $q^2\equiv1\bmod8$. When $\ell\mid q$ the
valuation on the left is zero. Thus $n_\Sigma\ll_{B,\Sigma}j_\Sigma
\ll_B\log(2n)$, since $q$ belongs to a finite set.
The examples follow by taking $\Sigma=\{2\}$. On $p^k$ the first
alternative fails eventually for $\Sigma=\{p\}$, so infinitely many
exceptions would imply $p\le R_B$, or $B\ge D_*^{p/(p+1)}$.
\end{proof}

\section{Primitivity at small root conductor}

We now take $D_*=8\pi e^\gamma$ and write $L=\log D_*$. In this
section we use the explicit formula under Artin holomorphy and GRH
for the constituents of the induced endomorphism representations
below, including RH for the trivial constituent.

\begin{proposition}\label{sp:low}
Fix $1<B<e^{3L/4}$. For sufficiently large dimensions and $\delta_V\le B$,
every expression $V=\operatorname{Ind}_H^G W$ with $W$ primitive
has $W$ projectively tensor indecomposable. Only the following
possibilities occur.
\begin{enumerate}
\item Its projective image contains a normal $\PSU_h(2)$ acting by
one of the Weil constituents \eqref{sp:unitproj}.
\item Its projective image contains a minimal normal elementary
abelian $2$-group $E$ acting by a Heisenberg representation.
In the unitary case $\dim W=2^h$ and $e b_1=2$, $w=1$. In the
symplectic or orthogonal case $\dim W=2^r$, $e=b_1=w=1$, and the
image on $E$ contains a normal natural $\Sp_{2r}(2)$ or
$\Omega^\pm_{2r}(2)$, respectively.
\end{enumerate}
If $B<e^{2L/3}3^{1/6}=15.14030\ldots$, in particular if $B=13.14660$,
then $H=G$, so $V$ itself is primitive and projectively tensor
indecomposable.
\end{proposition}
\begin{proof}
By \eqref{sp:qbound} only $q=2$ can occur, since $R_B<3$.
In the symplectic and orthogonal cases the block is all of
$E\otimes k$ by Lemma~\ref{sp:mult} and the natural derived group
is normal by the reduction. The identification with its natural
module descends to $\F_2$ because the linear equations for
intertwiners are defined over $\F_2$ and any nonzero solution is
invertible by absolute irreducibility.

\paragraph{Retaining the cost of the other tensor factors.}
With $W=U\otimes T$ projectively as above, let
$\Phi_0$ be the permutation representation on all vectors of $E$
or, for a complex Weil factor, on the projective points. Write
$\Phi=\operatorname{Ind}_H^G\Phi_0$, $x=\log\delta_V$ and
$y=\log\delta_\Phi$. The number field bound gives $y\ge L-o(1)$.
Let $K$ be the field fixed by $H$ in the Galois extension with group $G$.
Put $d_K=\log\rd(K)$, $b_0=[K:\Q]$, $m_T=\dim T$ and
$\Psi=\operatorname{Ind}_H^G\End T$. We claim that with
$c=0.49$ for $m_T=2$ and $c=3/8$ otherwise we have
\begin{equation}\label{sp:extra}
  \tfrac32 x-y\ \ge\ \tfrac12 d_K+
            c\big(\log\delta_\Psi-d_K\big)-o(1).
\end{equation}
Indeed, for $g\in H$ put $u=|t_U(g)|$, $v=|t_T(g)|$ and $F=t_{\Phi_0}(g)$.
We will show, after averaging over generators of each cyclic subgroup,
\begin{equation}\label{sp:point}
 (\tfrac32+o(1))(1-\Re t_W)-(1-F)\ge c(1-v^2).
\end{equation}
For $u=1$ we have $F=1$ and $\tfrac32(1-v)\ge(1-v^2)/2$.
For $u\le1/2$ the estimate with $c=3/8$ follows from
$F\ge u^2-o(1)$, $|t_W|=uv$ and
\[
 \tfrac12+u^2-\tfrac32uv-\tfrac38(1-v^2)
   =\tfrac38(v-2u)^2+\tfrac18-\tfrac12u^2\ge0 .
\]
For $u\le1/4$ we may even take $c=0.49$, since
\[
 \tfrac12+u^2-\tfrac32uv-c(1-v^2)
 \ge \tfrac12-c+\left(1-\frac9{16c}\right)u^2\ge0.
\]
These bounds allow $o(1)$ errors in $u$ away from the projective
kernel by the uniform trace gap. In the Heisenberg case $u=1/\sqrt2$
we have $F=1/2$. Write $\operatorname{Av}$ for the generator average
and $z=\operatorname{Av}v^2$. Lemma~\ref{sp:rankone} and Cauchy's
inequality give
\[
  1-\tfrac32\operatorname{Av}\Re t_W
  \ge1-\tfrac32\min(1/2,\sqrt{z/2})\ge\tfrac12(1-z),
\]
by considering the two sides of $z=1/2$.

\paragraph{The case of a two dimensional extra factor.}
It remains to treat $m_T=2$ at $u=1/2+o(1)$ and $u=2^{-3/2}$.
The first occurs at Heisenberg rank two or unitary support one,
the second at Heisenberg rank three. Use the elementary phase
calculation of Lemma~\ref{he-trace} below, which applies to any
finite order lift normalizing the displacements. In the two
Heisenberg cases $t_U$ is respectively a root of unity times
$1/2$ or $(1-i)/4$, and all generator powers are obtained by
Galois conjugation. At unitary support one, normalize the main
eigenvalue to $1$. Formula~\eqref{sp:unitproj} gives
$-1/2+O(2^{-h})$ on every generator power of this matrix, since
its fixed dimension remains $h-1$ and each other scalar multiple
has fixed dimension at most one. The implementing operator differs
by a root of unity. As before, one can average modulo a common
multiple of all orders.

Absorb the common phase in the two eigenvalues $\alpha,\beta$ of
the extra factor. Thus
\[
 z=\frac{1+\mu(l)/\varphi(l)}2,\qquad l=\operatorname{ord}(\alpha/\beta).
\]
Either $z=0$, when the product has trace zero, or $z\ge1/4$.
For $u=1/2+o(1)$ we have, up to a uniform $o(1)$,
\[
 \operatorname{Av}\Re t_W
   =\tfrac12\operatorname{Av}\Re\big((\alpha+\beta)/2\big)
   \le\tfrac12\max(1/2,z).
\]
Indeed, if either root is one the inner average equals $z$,
and otherwise each root averages to at most $1/2$. For $z\ge1/4$
the resulting defect $\tfrac34-\tfrac34\max(1/2,z)$ is at least
$(1-z)/2$. The case $z=0$ is immediate from the vanishing.

At rank three the average of each term $(1-i)\alpha/4$ or
$(1-i)\beta/4$ has modulus at most $1/4$ by Lemma~\ref{he-trace}.
For $z\ge1/2$ this gives a defect at least
$5/8-3/8=1/4$. If $1/4\le z<1/2$, then $\mu(l)<0$, so $l$ is
squarefree. In the sum
$\alpha+(-i\alpha)+\beta+(-i\beta)$ at most one term of each
pair has nonzero mean, since one order is divisible by four.
If none equals $1$, the sum of their means is at most $1$.
If one equals $1$, the other pair consists of a primitive $l$th
root and its product by $\pm i$. Their means sum to
$\mu(l)/\varphi(l)<0$. Thus $\operatorname{Av}\Re t_W\le1/8$.
The defect is at least $5/8-3/16=7/16\ge(1-z)/2$.
This completes \eqref{sp:point}.

\paragraph{Excluding the extra factor.}
Since $v^2=t_{\End T}$, we can average \eqref{sp:point} on each
ramification group over $K$ and sum. The conductor induction formula
\[
 \log\delta_{\operatorname{Ind}_H^G C}
   =d_K+\frac{\log N_{K/\Q}\mathfrak f_K(C)}{b_0\dim C}
\]
for ordinary representations $C$ of $H$, and boundedness of $x$,
give \eqref{sp:extra}. The left side there is at most
$\tfrac32\log B-L+o(1)$, strictly below $L/8$ in the limit.

Suppose $m_T\ge2$. Then $T$ is projectively irreducible by
irreducibility of $W$. The representation $\Psi$ has nonnegative
character and trivial multiplicity one by Frobenius reciprocity.
Use \eqref{eq:win-explicit} with $f(t)=(1-|t|/a_0)_+$,
$a_0=\log4$, the normalized autocorrelation of an interval.
The signature and finite terms are nonnegative. We have
\[
 \int_0^\infty\frac{1-f(t)}{2\sinh(t/2)}\,dt
 \le 1-\log\tanh(a_0/4)=1+\log3,\qquad
 P(f)=\frac{16}{a_0}(\cosh(a_0/2)-1)=\frac4{a_0},
\]
bounding the integrand on $[0,a_0]$ by $1/a_0$. Hence
\[
 \log\delta_\Psi\ge L-1-\log3-\frac4{b_0m_T^2\log4}
 >
 \begin{cases}
  0.981 & m_T=2,\\
  1.38 & m_T\ge3.
 \end{cases}
\]
In both cases $c\log\delta_\Psi>L/8$ with a fixed margin.
As $c\le1/2$, this contradicts \eqref{sp:extra}.

Finally $\log\delta_\Psi\ge d_K$. If $K\ne\Q$ then
$\rd(K)\ge\sqrt3$, by the quadratic discriminants in degree two
and Minkowski's bound $(\pi/4)(d^d/d!)^{2/d}$ in degrees $d\ge3$.
The latter increases since the successive ratios $(1+1/d)^d$ of
$d^d/d!$ increase. Thus \eqref{sp:extra} implies
$\tfrac32\log B\ge L+(\log3)/4$ on any such subsequence.
This proves the final assertion. All arguments apply to any choice
of a primitive inducing block and any complete projective tensor
factorization, so an unbounded sequence of exceptions is impossible.
\end{proof}
\section{Two applications of the explicit formula}\label{sec:win}

The natural permutation representations found above serve a second purpose.
At a given prime the traces on their inertia invariants count cycles, even
when the prime ramifies. This relates all powers of Frobenius. We apply a
test function of growing support to the permutation representation and a
fixed test function to the original character. Keeping the conductor of
the permutation representation in the resulting inequality will allow us
to bound the contribution of individual ramification groups.

\subsection{Normalization and analytic hypotheses}

For a finite image representation $U$ of $G_{\Q}$ of dimension $d$, put
\[
 x_U=\log\delta_U,\quad r_U=\tr U(c_\infty)/d,\quad
 u_U=\dim U^{G_{\Q}}/d,\quad
 a_{p,k}(U)=\tr(\operatorname{Frob}_p^k\mid U^{I_p})/d .
\]
Here $c_\infty$ is complex conjugation and we use arithmetic Frobenius.
Equivalently, $a_{p,k}$ is the mean of the normalized character over
the coset $\operatorname{Frob}_p^k I_p$ in a common finite quotient.
Write $L=\log(8\pi)+\gamma$ and $w_{p,k}=2(\log p)p^{-k/2}$. For a real,
even, continuous, compactly supported, piecewise smooth function $f$ put
\begin{align*}
 N(f)&=L f(0)+\int_0^\infty\frac{f(v)-f(0)}{2\sinh(v/2)}\,dv,\\
 R(f)&=\int_0^\infty\frac{f(v)}{2\cosh(v/2)}\,dv,
 &P(f)&=4\int_0^\infty f(v)\cosh(v/2)\,dv .
\end{align*}
For the tests used below the Fourier transform
$\mathcal Ff(z)=\int_{\R} f(v)e^{izv}\,dv$ is nonnegative on the real
axis and is $O((1+|z|)^{-2})$ on every fixed horizontal strip. The latter
follows by integration by parts on the finitely many smooth pieces.
If the completed $L$-function has only the expected poles of order $d u_U$
at $0,1$ and all its zeros lie on the critical line, then
\begin{equation}\label{eq:win-explicit}
 f(0)x_U\ \ge\ N(f)+r_U R(f)-u_U P(f)
   +\sum_{p,k\ge1} w_{p,k} f(k\log p)\Re a_{p,k}(U).
\end{equation}
In sums with index $p$ it is understood that $p$ runs through primes.

Indeed, the difference of the two sides is
$d^{-1}\sum_{\rho}\mathcal Ff((\rho-1/2)/i)$, with multiplicities.
This is the Guinand--Weil formula, for instance \cite[Lemma~5, preprint
version]{win-CF}, applied to $\mathcal Ff$ with the two archimedean shifts
$0,1$ of multiplicities $d(1\pm r_U)/2$. The logarithmic derivative of
the Euler product gives the displayed coset traces. The contributions of
the two shifts to the conductor lower bound are $N(f)+R(f)$ and
$N(f)-R(f)$ respectively, by the digamma integral as in \cite[\S3.1]{JR}.
In particular the pole term uses \emph{both} poles. The hypotheses follow
from Artin holomorphy and GRH for the nontrivial constituents, with RH
for $\zeta$ when a trivial constituent occurs. For permutation characters
it suffices to use GRH for the Dedekind zeta functions of the orbits.

Let $\widehat V$ be the sum, with equal multiplicities, of all Galois
conjugates of $V$. One can equivalently sum over the Galois group of a
cyclotomic splitting field. Its normalized trace $T(g)$ is the mean of
$\tr V(g^j)/\dim V$ over $j$ prime to the order of $g$, taken modulo that
order. Thus $T$ is real, $r_{\widehat V}=r_V$ and $x_{\widehat V}=x_V$,
the last equality following from invariance of all fixed dimensions.

\begin{lemma}\label{lem:win-twist}
Let $\chi=\chi_{-3}$ be the nontrivial character modulo $3$, extended by
zero on multiples of $3$. For irreducible $V$ of dimension $>1$, under
the preceding hypotheses for $\widehat V\otimes\chi$,
\[
 f(0)(x_V+\log 3)\ \ge\ N(f)-r_V R(f)
       +\sum_{p,k\ge1} w_{p,k} f(k\log p)\chi(p^k)a_{p,k}(\widehat V).
\]
\end{lemma}
\begin{proof}
The twist has no trivial constituent. Away from $3$ the displayed traces
are exact and the conductor exponents are unchanged. At $3$ let $v$ and
$u$ be the respective fractions of inertia invariants before and after
twisting. The character $\chi$ is tame there, so the higher ramification
groups give identical contributions, and the difference between
$x_V+\log 3$ and the twisted logarithmic root conductor equals
$(1-v+u)\log 3$. The sequence $f(k\log 3)3^{-|k|/2}$ is positive definite
on $\Z$ by the Poisson kernel and positive definiteness of $f$.
Its finite Fourier series is therefore nonnegative. Evaluating at the
arguments of the twisted Frobenius eigenvalues on the invariant subspace
bounds the extra prime sum below by $-u f(0)\log 3$. The conductor difference
covers this loss.
\end{proof}

\subsection{A bound for the difference of conductors}

Along any sequence under consideration we may pass to a subsequence
on which the bounded logarithmic root conductors, the signatures, and
each fixed local coefficient converge. A diagonal extraction suffices.
In formulas involving limits we use
\[
 x=\lim x_V,\qquad y=\lim x_\Phi,\qquad s=\tfrac32 x-y,\qquad
 z_{p,k}=\lim a_{p,k}(\widehat V),\qquad X_{p,k}=\lim a_{p,k}(\Phi)
\]
and $r=\lim r_V$, $b=\lim r_\Phi$. Here $\Phi$ is a permutation
representation with $u_\Phi\to0$. More generally, the following long
test applies whenever all the local coefficients are real and nonnegative
and $u_\Phi\to0$. Take $f(v)=(1-|v|/T)_+$, an autocorrelation, in
\eqref{eq:win-explicit}. Retain any finite collection of powers, take
the limit in the sequence with $T$ fixed, then let $T\to\infty$.
Dominated convergence gives $N(f)\to L$ and $R(f)\to\pi/2$. We get,
for every finite set of primes $\mathcal P$, by increasing the number
of powers,
\begin{equation}\label{eq:win-long}
 y\ \ge\ L+\tfrac\pi2 b+\sum_{p\in\mathcal P}\sum_{k\ge1} w_{p,k}X_{p,k}.
\end{equation}
Each inner series converges absolutely.

For $\dim V>1$ irreducible and fixed short tests $f,g$ as above
with $f(0)+g(0)=1$, apply
\eqref{eq:win-explicit} to $\widehat V$ with $f$, and
Lemma~\ref{lem:win-twist} with $g$. We allow $g=0$, in which case the
twist is unnecessary. Put
\[
 N_*=N(f+g)-g(0)\log 3,\qquad H=R(f-g),\qquad
 b_{p,k}=f(k\log p)+\chi(p^k)g(k\log p).
\]
For $t>0$ set $Z_t=1+3t/2$ and define
\begin{equation}\label{eq:win-cost}
 C_\infty=-Hr-t(\pi/2)b,\qquad
 C_p=\sum_{k\ge1}w_{p,k}(-b_{p,k}z_{p,k}-tX_{p,k}).
\end{equation}
Taking $\mathcal P$ to contain the primes meeting either support gives
\begin{equation}\label{eq:win-affine}
 Z_t x-ts=x+ty\ \ge\ N_*+tL-C_\infty-\sum_{p\in\mathcal P} C_p .
\end{equation}
The same inequality holds with a different short test representation
having limiting logarithmic root conductor $x$, using its own signature
and local traces. This observation will be used for the unitary groups.

Let $h$ be the increasing concave function on $[0,1]$ interpolating
linearly between consecutive points $(4^{-j},2^{-j})$, $j\ge0$, with
$h(0)=0$. The comparison needed below is
\begin{equation}\label{eq:win-polygon}
 |T(a)|\le h\big(\tr\Phi(a)/\dim\Phi\big)+o(1)
 \qquad\text{uniformly in }a .
\end{equation}
It gives $|r|\le h(b)$ and $|z_{p,k}|\le h(X_{p,k})$ by concavity.
The binary Heisenberg case will follow from Lemma~\ref{he-trace}, and
the unitary Weil case is verified in Section~\ref{sec:win-unitary}.

For fixed $p$ suppress its subscript and put $v_k=w_{p,k}b_{p,k}$.
The sums of basis vectors over the inertia orbits give a permutation
basis for $\Phi^{I_p}$. Thus
\begin{equation}\label{eq:win-cycles}
 X_k=\sum_{d\mid k}y_d,\qquad y_d\ge0,\qquad\sum_{d\ge1}y_d\le1 .
\end{equation}
Before taking limits $y_d$ counts the inertia orbits in cycles of
length $d$ under Frobenius, divided by $\dim\Phi$. The limits exist by
M\"obius inversion, and the last inequality follows by taking finite
partial sums. Define
\[
 M_d=\sum_{d\mid k}w_{p,k}=\frac{2\log p}{p^{d/2}-1},
 \qquad m_p=\max_{d\ge1}\frac{\sum_{d\mid k}|v_k|}{M_d},
 \qquad J_t(m)=\max_{j\in\Z_{\ge0}\cup\{\infty\}}
                   (m2^{-j}-t4^{-j}).
\]
Here the value at $\infty$ is zero. Only $d$ up to the last power
meeting the supports need be checked. We have
\begin{equation}\label{eq:win-generic}
 C_\infty\le(\pi/2)J_t(2|H|/\pi),\qquad C_p\le C_p^0=M_1J_t(m_p).
\end{equation}
Indeed, $\sum_k |v_k| X_k\le m_p\sum_k w_{p,k}X_k$ by
\eqref{eq:win-cycles}, and $\sum_k |v_k|\le m_p M_1$. Add weight at
zero to reach total mass $m_p M_1$ and use Jensen's inequality. With
$u=\sum_k w_{p,k}X_k/M_1$, this bounds $\sum_k |v_k|h(X_k)$ by
$m_p M_1 h(u)$. Maximizing $m_p h(u)-tu$ amounts to testing the
vertices. If $m_p=0$ the bound holds directly.

A useful variant charges different amounts to different powers.
For $\alpha_k\ge0$ such that $\sum_{d\mid k}|v_k|\alpha_k\le tM_d$
for every $d$, one has
\begin{equation}\label{eq:win-slopes}
 C_p\le\sum_k |v_k|\sup_{0\le u\le1}\{\min(h(u),U_k)-\alpha_k u\}
 \qquad (|z_k|\le U_k\le1).
\end{equation}
This follows by expanding the long sum using \eqref{eq:win-cycles}.
For a dyadic $U_k$ the truncation adds no new vertex. More precisely,
with $R_d=tM_d-\sum_{d\mid k}|v_k|\alpha_k$ we have the identity
\[
 C_p=\sum_k(-v_kz_k-|v_k|\alpha_kX_k)-\sum_{d\ge1}R_d y_d .
\]
It permits simultaneous use of the trace signs and of the excess
contributed by cycles of a prescribed length.

\subsection{Test functions and numerical enclosures}\label{sec:win-arb}

All short tests are specified by integer rows $d=(d_0,\ldots,d_m)$ and
a support radius $B$. On $[0,1]$ set
$D_d(u)=d_0+\sqrt 2\sum_{j=1}^m d_j\cos(2\pi ju)$ and extend by zero.
Let $S$ be the sum of the squares of all entries in the given collection
of rows. Each row contributes the positive definite function
\begin{equation}\label{eq:win-autocorr}
 \begin{aligned}
 f_d(v)&=\frac1S\int_{\R}D_d(u)D_d(u+v/B)\,du\\
  &=(1-z)\sum_{j=0}^m A_j\cos(2\pi jz)+\sum_{j=1}^m B_j\sin(2\pi jz)
 \end{aligned}
\end{equation}
for $z=|v|/B\le1$, and zero outside. Direct integration gives
\[
 A_j=d_j^2/S,\qquad
 B_j=\frac{2d_j\left(-\sqrt2 d_0+
 \sum_{1\le k\le m,\ k\ne j}2j^2d_k/(k^2-j^2)\right)-d_j^2}{2\pi j S}.
\]
A sine row, when specified, uses $d_0=0$ and sines in $D_d$. In $B_j$
replace $2j^2$ by $2jk$ and the final $-d_j^2$ by $+d_j^2$.
The sum of the values at zero is one by orthogonality.

We detail the error control used in the accompanying certificates.
All comparisons of real quantities use Arb enclosures \cite{win-Arb}.
For the ordinary tests with $B\ge9$ the coefficient norm
$\sum_j(|A_j|+|B_j|)$ of each required combination is below $100$
and the frequencies $2\pi j/B$ are below $4$. In $N$ for a normalized
test the integral beyond $B$ is exactly $\log\tanh(B/4)$.
On $[0,1]$ expand the integrands at zero, cancelling the common factor
of $v$ where necessary. On the remaining unit intervals expand at the
midpoint. Use the analytic continuation of the expression for $v\ge0$
in \eqref{eq:win-autocorr} on each interval. On the first circle of radius
$2$, $|2\sinh(v/2)|\ge 2(2-\sinh 1)>1$ by the power series and
$|2\cosh(v/2)|\ge2\cos1>1$. On the other circles of radius $1$,
$\Re v\ge1/2$ and $|\Im v|\le1$, so these denominators are bounded
below by $2\sinh(1/4)$ and $2\cos(1/2)$. There are no uncancelled
poles in the disks. Since $|1-v/B|<3$, the tests have modulus at most
$300e^8$, and the integrands have modulus below $10^7$. Every interval
lies within half the radius of its circle. Cauchy's estimate after
retaining degrees $0$ through $83$ gives a total error at most
$2B\cdot10^7/2^{84}$ per integral. This applies also to the ordinary
tests of radius $21$.

For the later integrals with squared tests, $21\le B\le40$, the
coefficient norm is below $5$ and the frequencies below $5$.
The tests $A=f+g$ and $D=f-g$ have modulus at most $15e^{10}$.
For example the combined integrand
\[
 (A^2+D^2)\,2\cosh(v/2)
 -\frac{A^2-1}{2\sinh(v/2)}-\frac{D^2}{2\cosh(v/2)}
\]
has modulus below $10^{21}$ on the same circles, using
$|\Re v|\le40.5$. Retaining degrees $0$ through $117$ gives error
at most $2B\cdot10^{21}/2^{118}$. The error bounds are added to the
ball radii. Finite prime sums use integer sieves. In computing $J_t(m)$
one may enclose $m/(2t)$ between dyadic numbers and check the adjacent
vertices by monotonicity of $mu-tu^2$ on either side of the maximum.
The continuous bound $m^2/(4t)$ also suffices for very small $m$.

\begin{proposition}\label{prop:win-base}
Let $V$ be irreducible of growing dimension. Under the analytic assumptions
of \eqref{eq:win-explicit} for $\widehat V,\Phi$, assume $u_\Phi\to0$, $\Phi$ permutation and
\eqref{eq:win-polygon}. For finite limits $x,y$ one has
\[
 y+\lambda x>(3/2+\lambda)\log(13.04516837),
 \qquad \lambda=500/3049 .
\]
In particular if $0\le s=3x/2-y$ and $e^x\le B_1$, then
\[
 0\le s<(3/2+\lambda)\log(B_1/13.04516837).
\]
The upper bound is less than $0.013$ for $B_1=13.14660$ and less
than $0.0128$ for $B_1=13.145707$.
\end{proposition}
\begin{proof}
Use $g=0$, $t=6.098$, $B=15$ and the single cosine row
\[
 (10000,-11519,5306,-176,-36,-24,-15,-14).
\]
For the $235220$ prime powers with $p^k\le e^{15}$,
\texttt{optimized.py} calls \texttt{basic} in \texttt{affine.py}
to evaluate \eqref{eq:win-generic} at $128$ bits,
checking all cycle lengths that meet the support. The resulting
enclosures give
\begin{align*}
 N(f)&>3.1563888137134931,\\
 (\pi/2)J_t(2|H|/\pi)+\sum_{p\le e^{15}} C_p^0
   &<0.2755116220586000 .
\end{align*}
Substitution in \eqref{eq:win-affine} gives
$\exp((x+ty)/Z_t)>13.04516837$. Divide by $t$ in the logarithmic
inequality and use $\lambda=1/t$.
\end{proof}
\section{Binary Heisenberg groups and inertia}\label{sec:heis}

Here $G$ is the actual finite image in the unitary group of $V$,
$n=\dim V=2^r$, and its image in the projective unitary group
contains a normal elementary abelian group $E$ of order $2^{2r}$
whose lifts act irreducibly. The commutator pairing is
$(-1)^{B(v,w)}$ with $B$ nondegenerate alternating on $E$ over
$\F_2$. Write
\[
 A_g\in\Sp(E),\quad s(g)=\rank(A_g-1),\quad
 \Phi=\C[E],\quad F(g)=2^{-s(g)},\quad t(g)=\tr(g)/n .
\]
Thus $F$ is the normalized character of $\Phi$. Write $T(g)$ for
the average of $t(g)$ under the Galois group of a cyclotomic field
containing all eigenvalues. This also averages over the generators
of $\langle g\rangle$. Consequently averaging $T$ over any subgroup
gives the same result as averaging $t$.

\subsection{Traces and the defect of a subgroup}

In coordinates $E=\F_2^r\oplus\F_2^r$, let $X_a$ translate by $a$
and let $Z_b$ multiply the basis vector $e_y$ by $(-1)^{b\cdot y}$.
Take the self-adjoint displacements
\[
 D_{(a,b)}=i^{a\cdot b}X_a Z_b,\qquad D_0=1,
\]
where the exponent is $0$ or $1$. These coordinates exist for any
symplectic basis. Lift the basis vectors to involutions, take a
common eigenvector for the second half, and apply products of the first
half to get a basis with all possible weights. Signs of the lifts may
be adjusted. Any such change of coordinates carries self-adjoint lifts to
self-adjoint lifts up to sign. The $D_v$ are orthonormal for the
normalized Hilbert--Schmidt inner product, since conjugation by the
displacements gives distinct characters on their spans. In particular
they form a basis of $\End(V)$. The Pauli group here consists of all
$\lambda D_v$ with $\lambda^4=1$.

\begin{lemma}\label{he-trace}
For a finite order unitary normalizing the projective displacements,
\[
 |t(g)|^2\in\{0,F(g)\},\qquad
 t(g)\ne0\ \Longrightarrow\ t(g)=\xi(1+i)^{-s(g)}
\]
for a root of unity $\xi$. Even after multiplication of $t(g)$ by any
root of unity, the absolute value of its Galois average is at most
$2^{-\lceil s(g)/2\rceil}$. In particular $|T(g)|\le h(F(g))$, where
$h$ is the concave polygonal interpolation through $(0,0)$ and
$(4^{-j},2^{-j})$ for $j=0,1,\ldots$.
\end{lemma}

\begin{proof}
Conjugation acts on the basis of displacements by a signed permutation.
On $\ker(A_g-1)$ the signs form a character. Summing them and dividing
by $n^2$ gives $|t(g)|^2$, proving the first claim. In particular a
nonzero trace implies commutation with every displacement in a fixed
direction. Put $L_g=\operatorname{im}(A_g-1)=\ker(A_g-1)^\perp$.
When $t(g)\ne0$ the expansion of $g$ in the displacement basis is
therefore supported on $L_g$. For $v=(A_g-1)u$,
\[
 D_u gD_u g^{-1}=\xi_u D_v,\qquad
 \xi_u^2=(-1)^{B(u,A_gu)},\qquad t(D_vg)=\xi_u^{-1}t(g).
\]
Thus $g/t(g)$ has Gaussian integer entries and its determinant has
norm $2^{ns(g)}$. Unique factorization in $\Z[i]$ and the finite order
of $\det g$ give the claim about $\xi$. For odd $s(g)$ it remains to
average $\beta(1-i)/2$ with $\beta$ any root of unity. Its odd order
factor averages independently, with modulus at most one. For the
remaining factor the average has modulus $1/2$ if its order divides
four and vanishes otherwise, by the average $\mu(d)/\varphi(d)$ of
the primitive $d$th roots. Even $s(g)$ needs only the absolute value
bound. The interpolation follows since $h$ is increasing.
\end{proof}

For $J\le G$ put $N=|J|$, $a_J(U)=1-\dim U^J/\dim U$ and
\[
 d(J)=\tfrac32 a_J(V)-a_J(\Phi),\qquad
 d(g)=\tfrac12+F(g)-\tfrac32 T(g).
\]
Then $d(J)$ is the mean of $d(g)$ over $J$. Call the identity and the
elements with $s(g)=2$, $t(g)=1/2$ good. The following lower bounds
follow from Lemma~\ref{he-trace}.
\[
\begin{array}{c|ccccc}
 &\text{good}&s=0,\ g\ne1&s=1,3&s=2,\ t\ne1/2&s\ge4\\ \hline
 d(g)&0&3/4&1/4&3/8&3/16
\end{array}
\]
Indeed, an element inducing the identity on $E$ is a scalar times
a displacement. Its signs on $E$ are realized by a displacement,
after which Schur's lemma applies. At rank two every nonzero trace
ratio is a root of unity divided by two, and a nonidentity root of
unity has Galois average at most $1/2$.

\begin{proposition}\label{he-small}
We have $d(J)\ge0$. If $d(J)<3/64$, one of the following descriptions
holds in suitable Heisenberg coordinates. Write $K_J=\ker(A|_J)$ and
$X_0=\dim\Phi^J/\dim\Phi$.
\begin{enumerate}[label=\textup{(\Roman*)}]
\item $K_J=1$ and $J$ has order $2^m$ for $0\le m\le r-1$. Its action is
\begin{equation}\label{he-normal}
 g_u e_y=(-1)^{y_1\sum_{j=1}^m u_j y_{j+1}}e_y,\qquad u\in\F_2^m.
\end{equation}
Every element is good, $a_J(V)=(1-1/N)/2$, $X_0=1/4+3/(4N)$,
and $d(J)=0$.
\item $J$ consists of $\operatorname{diag}(1,h)$ for $h$ in a Pauli
subgroup on the last $r-1$ coordinates containing $-1$. Here
$K_J=\langle z\rangle$ with $z=\operatorname{diag}(1,-1)$ and
$J/K_J$ is elementary abelian. We have $a_J(V)=1/2$,
$X_0=1/4+d(J)$ and $d(J)=3/(2N)$ or $2/N$ according as that Pauli
subgroup omits or contains $iI$. Except for $1,z$, all elements have
$T(g)=1/2$.
\end{enumerate}
\end{proposition}

\begin{proof}
The trivial subgroup is covered by (I). A nonidentity scalar in
$J$ would give $a_J(V)=1$. Otherwise $K_J$
embeds in $E$ and has fixed proportion $1/|K_J|$ on $V$, by the zero
trace of noncentral displacements. Thus $|K_J|\ge4$ gives
$d(J)\ge1/2-3/(2|K_J|)\ge1/8$.

Suppose first $K_J=\langle z\rangle$ has order two. Choose a symplectic
pair $x,y$ with $z$ lifting $x$, and put $W=\langle x,y\rangle^\perp$.
In the two eigenspaces of $z$, the lift of $y$ exchanges the spaces
and the displacements of $W$ act as $\operatorname{diag}(P_b,P_b)$.
Every $g\in J$ commutes with $z$ and has blocks $g_+,g_-$ inducing the
same symplectic action on $x^\perp/\langle x\rangle=W$.
Let $J_+$ be the kernel on the positive space. If $g\notin J_+$,
the Galois average of the trace ratio of $g_+$ is at most $1/2$,
by Lemma~\ref{he-trace} and the scalar case. The mean of $T(g),T(zg)$
is half this average. For $s(g)\le4$, $F(g)\ge1/16$ gives a mean
defect at least $3/16$ on this pair. Higher ranks have this bound
individually. Consequently $J_+\ne J$ implies $d(J)\ge3/32$.

If $J=J_+$, the negative block is $\lambda P_b$ since the symplectic
action on $W$ is trivial. Conjugating the lift of $y$ shows that the
two off-diagonal blocks are equal up to sign, so $\lambda^4=1$.
For $b\ne0$ the trace ratio is $1/2$ and the rank is two.
The defect of $z$ is $3/2$, and the two possible elements with
$b=0$, $\lambda=\pm i$ have rank one and defect $1/4$ each.
This proves all assertions of (II), including the distinction between
the trace and its Galois average.

Now take $K_J=1$. For a nonidentity good element, the plane $L_g$
is either nondegenerate or totally isotropic. In the former case the
action on it is fixed point free of order three and the complement
is fixed. Then $g$ has order three, giving the impossible fixed
dimension $2n/3$. In the latter case $(A_g-1)^2=0$, so $g^2=1$.
More than three quarters of $J$ are good. For each $b\in J$ more than
half the elements $g$ satisfy $g^2=(bg)^2=1$ and hence invert $b$.
The inverters form a coset of the centralizer, so all of $J$ inverts
$b$. Thus $J$ is elementary abelian.

For a good involution $g$, write $L_g=\langle x,y\rangle$ and
$N_g=A_g-1$. We claim that
\begin{equation}\label{he-plane}
 N_gv=B(v,x)y+B(v,y)x .
\end{equation}
Indeed $D_vD_{A_gv}$ has fixed direction and commutes with $g$.
Conjugation by $g$ reverses the factors, since the two signs cancel by
$g^2=1$. Thus $B(v,A_gv)=0$. The alternating form $B(v,N_gw)$ descends
to the unique nondegenerate alternating form on $E/L_g^\perp$, giving
\eqref{he-plane}. Distinct good involutions therefore have distinct
planes. The expansion of $g$ is supported on $L_g$. Its four common
weight spaces for commuting lifts of $L_g$ have equal dimensions and
precisely one has eigenvalue $-1$. The corresponding projection is
\[
 P_g=(1-g)/2=\tfrac14\sum_{v\in L_g}\epsilon_g(v)D_v,
 \qquad \epsilon_g(v)=\pm1,\quad \epsilon_g(0)=1.
\]
For distinct good involutions $a,b$ this gives
\begin{equation}\label{he-product}
 t(ab)=4\tr(P_aP_b)/n
 =\tfrac14\sum_{v\in L_a\cap L_b}\epsilon_a(v)\epsilon_b(v).
\end{equation}

If $L_a\cap L_b=0$, commutativity gives $N_aN_b=N_bN_a=0$, so
the planes are orthogonal and $ab$ is bad by \eqref{he-product}.
There exists $g$ with $g,ag,bg,abg$ all good, by the density just
proved. None can be $1$. Equation~\eqref{he-product} forces $L_g$
to meet each plane in a line. Write the three planes as
$\langle x,y\rangle,\langle v,w\rangle,\langle x,v\rangle$.
Their sum is totally isotropic. Thus $N_{abg}=N_a+N_b+N_g$,
which has rank four by \eqref{he-plane}. Its coordinates in this
basis are the pairings against $y+v,x,w+x,v$, respectively.
This is a contradiction.

Now $L_a=\langle x,y\rangle$ and $L_b=\langle x,v\rangle$ meet in
a line. The product satisfies
\begin{equation}\label{he-cross}
 N_{ab}u=B(u,x)(y+v)+\big(B(u,y+v)+B(y,v)B(u,x)\big)x .
\end{equation}
It has rank two. If $ab$ is bad, \eqref{he-product} forces
$\epsilon_a(x)=-\epsilon_b(x)$ and $d(ab)=3/4$. More than $N/4$
elements $g$ have $g,ag,bg$ good. Apart from $1$ each must have
$L_g$ avoiding $x$, as otherwise its sign at $x$ would have to agree
with both opposite signs. Its two intersection lines have only two
choices each, and determine $g$. This gives $N/4<5$, so $N\le16$,
contrary to $d(J)\ge3/(4N)$. Hence the good elements are closed under
multiplication. They constitute all of $J$.

Equation~\eqref{he-cross} now forces $B(y,v)=0$ by alternation, so
the sum of all the planes is totally isotropic. They have a common
line if there are at least two. Indeed, otherwise a third plane misses
the line of intersection of the first two and lies in their sum $R$
of dimension three. Every other plane also lies in $R$, by intersecting
the first two or by containing their common line and intersecting the
third. Each nonidentity element acts negatively on two of the eight
common weight spaces of $R$. Each nontrivial sign character of $J$
is negative on $N/2$ elements. Hence $N/2$ divides $2(N-1)$, so
$N\le4$. But in this case \eqref{he-cross} gives a common line.

Choose its generator $x$, or any nonzero $x$ in the single plane if
$N=2$. All signs at $x$ agree by \eqref{he-product}. Choose its lift
so all negative spaces lie in the negative half. As above the other
blocks are Pauli operators, now commuting involutions with independent
directions for any basis of $J$ since $K_J=1$. Their directions form
a totally isotropic subspace of $W$. Choose it as a space of sign
modulations in a symplectic basis. Conjugation by a translation removes
any remaining linear character. This gives \eqref{he-normal}, and
averaging the two characters proves the formulas in (I).
\end{proof}

For a finite prime write $J=J_0$ for inertia and $J_i$ for its
lower ramification groups. The local contribution to
$\tfrac32\log\delta_V-\log\delta_\Phi$ is $\mathcal D_p\log p$ with
\[
 \mathcal D_p=\sum_{i\ge0}\frac{|J_i|}{|J|}d(J_i).
\]

\begin{corollary}\label{he-inertia}
If $\mathcal D_p<3/32$, then at $p=2$ inertia is of type~I or II.
At odd $p$ it is trivial or generated by one good involution, in which
case its conductor exponent divided by $n$ is $1/4$. In type~II
each layer containing $z$ contributes at least $3/(2N)$ to
$\mathcal D_p$ and every other layer contributes zero.
\end{corollary}

\begin{proof}
The proof of Proposition~\ref{he-small} already shows that for
$d(J)<3/32$ either $K_J=1$ or $J$ has the form in (II).
In the latter case the group is a $2$-group, with cyclic subgroups
of order at most four, and the assertion about layers follows by
summing the defects of $z$ and the two possible elements over $\pm iI$.
Every subgroup containing one of these last two also contains $z$.

Suppose $K_J=1$. Each element whose square is nontrivial costs at
least $3/16$. Write $P=J_1$ and $c=[J:P]$, so $P$ is a $p$-group
and $J/P$ is cyclic of order prime to $p$. If $p=2$ and $c>1$,
at least two thirds of the elements lie outside $P$ and have
nontrivial square. For odd $p$, if $P=1$ and $N>2$, at most half
the elements square to one. If $P\ne1$ and $c$ is odd, only the
identity squares to one. If $P\ne1$ and $c$ is even, the involutions
all lie over the unique involution of the quotient. Since
$d(P)\ge(3/16)(1-1/|P|)\ge1/8$, we obtain
\[
 \mathcal D_p\ge
 \tfrac3{16}\big(1-1/c-1/(c|P|)\big)+1/(8c)\ge1/8 .
\]
The only remaining possibilities at odd primes have $N\le2$ and
all elements good. At two, a $2$-group has $J_0=J_1$ and therefore
$d(J)<3/64$, as required.
\end{proof}

\subsection{The image determined by finite inertia}

Assume throughout this subsection that $\mathcal D_p<3/32$ at every
finite prime. All conjugates of finite inertia groups generate $G$,
by Minkowski's discriminant bound applied to the fixed field of their
normal closure. Thus in any Heisenberg coordinates
\begin{equation}\label{he-gauss}
 G\subseteq\GL_n(\Q(i)),\qquad T(g)=\Re t(g).
\end{equation}
Indeed a type~I generator is a rational linear combination of
displacements by the projection formula. In type~II its expression is
$(1+z)/2+\lambda D_b(1-z)/2$ with $\lambda^4=1$. Conjugation by
normalizers preserves self-adjoint displacements up to signs.

\begin{proposition}\label{he-transfer}
In the unitary case of the binary Heisenberg reduction, for sufficiently
large $h$ there are a surjection $\sigma:G_{\Q}\to\SU_h(2)$ and a
quadratic character $\chi_D$ of fundamental discriminant $D$ such that
\[
 \delta_V=|D|^{1/4}.
\]
The joint image is $\SU_h(2)\times\{\pm1\}$. At each ramified finite
prime its inertia is generated by $(T_v,-1)$ with $T_v$ a unitary
transvection, and the kernel of this action on absolute inertia agrees
with that of $V$.
\end{proposition}

\begin{proof}
In the notation of Proposition~\ref{sp:low}, $E\otimes\overline{\F}_2$ consists
of $e$ conjugate simple modules with $b_1$ blocks apiece, each a
natural module of dimension $h$, and $eb_1=2$. A block interchange
has rank at least $h$ after subtracting the identity, whereas every
inertia element has rank at most two. Normal generation rules out
$b_1=2$. Thus there are two conjugate modules $T,T^{(2)}$. On $T$
the image normalizes and contains the full natural $\SU_h(2)$.

An inertia element acts on $T$ by a unipotent $A$ with $\rank(A-1)\le1$.
Its entrywise fourth power gives the same conjugation on $\SU_h(2)$,
hence agrees with $A$ up to scalar by absolute irreducibility.
Unipotence forces equality. Over $\F_4$ the matrix $A^*A$ commutes
with $\SU_h(2)$ and is a Hermitian scalar, hence is the identity.
Also $\det A=1$. Normal generation gives the asserted surjection.
For $A\ne1$ the image of $A-1$ is an isotropic line $\F_4v$, with
kernel $v^\perp$. In the convention linear in the first argument,
$A(u)=u+c\langle u,v\rangle v$ with $c+\bar c=0$, so $c=1$.
Rescaling $v$ does not change this map. Two distinct lines give
transvections whose product minus the identity has rank two, by
independence of the two vectors and the two functionals. Thus inertia
has image of order at most two on $T$, and hence also on $E$.
By Proposition~\ref{he-small} its order is at most four, excluding
type~II by its defect. Every nontrivial inertia group is therefore
of order two and maps injectively to a transvection.

Such inertia is central in its decomposition group, whose quotient
by inertia is cyclic. Local reciprocity for this abelian group
\cite[Theorem 9.6.11]{two-sharifi} identifies its nontrivial inertia
character with a quadratic character of $\Z_p^\times$. For $p$ odd this
is the restriction of the quadratic character for
$(-1)^{(p-1)/2}p$. At two the three possibilities are the restrictions
of the characters for $-4,8,-8$, since odd squares are precisely
$1+8\Z_2$ and these three ramified characters are distinct on units.
Multiplying the selected characters gives $\chi_D$ with precisely
the required restrictions. In a common field, on each ramification
layer the normalized codimension for $V$ is one quarter of that for
$\chi_D$. This yields the formula since $q_{\chi_D}=|D|$.
The character is nontrivial by Minkowski's bound, and the special
unitary group is perfect, giving the product assertion.
\end{proof}

\begin{proposition}\label{he-image}
Suppose $r\ge5$ and $A(G)$ contains a normal natural subgroup
$S=\Sp_{2r}(2)$ or $\Omega_{2r}^\epsilon(2)$. Then $A(G)=S$, $G$ is
perfect, and the kernel $K$ of $A$ and center $Z$ of $G$ are
\[
\begin{array}{c|cc}
 S & K & Z\\ \hline
 \Sp_{2r}(2)&\{\lambda D_v:\lambda^4=1,\ v\in E\}&\mu_4 I\\
 \Omega_{2r}^\epsilon(2)&
 \{\pm i^{Q(v)}D_v:v\in E\}&\{\pm I\}.
\end{array}
\]
Here $Q$ is the natural quadratic form of sign $\epsilon$ polarizing
to $B$. The projective image is the full preimage of $S$ in the
projective unitary normalizer of $E$. The sequence
\[
 1\longrightarrow E\longrightarrow G/Z\longrightarrow S
 \longrightarrow1
\]
does not split. Every subgroup of $G$ surjecting onto $S$ equals $G$.
\end{proposition}

\begin{proof}
The natural alternating form agrees with $B$ by absolute irreducibility.
In the orthogonal case $A(G)$ preserves $Q$, since $Q\circ h-Q$
is an $S$-invariant linear form for each $h\in A(G)$. We check
membership in the derived group of $O(Q)$, which is $\Omega(Q)$
\cite[\S2, Proposition 0]{he-griess}. In type~I, \eqref{he-plane}
and invariance of $Q$ imply $Q|_{L_g}=0$. Denote the action
in \eqref{he-plane} by $h_{x,y}$. For a totally singular plane
$\langle x,y\rangle$, extend it to a totally singular three-space
$\langle x,y,v\rangle$. By Witt's lemma an isometry fixing $x,y$
and sending $v$ to $v+y$ exists. Its commutator with $h_{x,v}$ is
$h_{x,y}$.

For type~II use the coordinates of Proposition~\ref{he-small}.
Conjugating displacements gives $A_g=u(b,c)$ where
\begin{equation}\label{he-rad}
 \begin{aligned}
 u(b,c)x&=x,& u(b,c)y&=y+b+cx,\\
 u(b,c)w&=w+B(w,b)x\quad(w\in W),& (-1)^c&=\lambda^2.
 \end{aligned}
\end{equation}
Some $b\ne0$ occurs, since otherwise $N\le4$. Applying $Q$ first
on $W$ and then to $y$ gives $Q(x)=0$ and $c=Q(b)$. The product
law is $u(b,c)u(b',c')=u(b+b',c+c'+B(b,b'))$. Thus
$b\mapsto u(b,Q(b))$ is additive. Singular vectors span $W$,
as a nonsingular vector in the complement of a hyperbolic pair
$a,a'$ is the sum of the three singular vectors $v+a+a',a,a'$,
where $v$ denotes that vector. For singular $b\ne0$ we get $h_{x,b}$.
Normal generation proves $A(G)=S$. In the symplectic case this is
immediate from the hypothesis.

The centralizer of $E$ in the projective unitary group is $E$, as in
the proof of the defect bounds. Hence $K/Z=E$ and the asserted
projective image follows. The group $G'$ maps onto $S$, and
$K_1=G'\cap K$ maps onto $E$ since $[S,E]=E$. Commutators of lifts
in $K_1$ give $-I$. By \eqref{he-gauss} all scalar multiples of $D_v$
in $G$ have scalar in $\mu_4$. In the symplectic case, if $K_1$
contained only the two real scalars, squaring a lift of $v$ in $K_1$
would give $(-1)^{q(v)}I$ for an $S$-invariant quadratic refinement $q$
of $B$. Transitivity would make $q$ constant off zero, impossible
by comparing independent orthogonal and nonorthogonal pairs.
Thus $K_1$ contains $\mu_4 I$ and equals $K$.

For the orthogonal case write $Q_0(a,b)=a\cdot b$ and
$Q=Q_0+B(t_0,\cdot)$. The antiunitary $\mathcal J$ given by $D_{t_0}$
times coordinate conjugation satisfies
\[
 \mathcal JD_v\mathcal J^{-1}=(-1)^{Q(v)}D_v,\qquad
 \mathcal J^2=(-1)^{Q_0(t_0)}I=\epsilon I ,
\]
where the sign follows by summing $(-1)^{Q(v)}$ over $E$.
For $g\in G$, $g$ and $\mathcal Jg\mathcal J^{-1}$ induce identical
conjugations of all displacements and differ by a scalar. A nonzero
real trace forces the scalar to be one. This applies to all nonidentity
inertia elements except possibly $z$ in type~II, because $c=Q(b)$
rules out the two imaginary scalar blocks. Also $z$ commutes with
$\mathcal J$ by $Q(x)=0$. Thus $G$ commutes with $\mathcal J$,
so $Z=\{\pm I\}$ and $\lambda D_v$ in $K$ satisfies
$\lambda^2=(-1)^{Q(v)}$. This gives the asserted extraspecial group
and $K_1=K$. In both cases $G'=G$.

These descriptions specify the linear image as well. In the
symplectic case take all unitary matrices in $\SL_n(\Q(i))$
projectively normalizing $E$. In the orthogonal case impose in
addition $A_g\in\Omega(Q)$ and $g\mathcal J=\mathcal Jg$.
The inclusion of $G$ follows from perfectness. Conversely the
projective image has already been determined and the scalar discrepancy
is a root of unity in $\Q(i)$, real in the orthogonal case.

Conjugation identifies $G/Z$ with the automorphisms of $K$ fixing $Z$
pointwise and acting on $K/Z$ through $S$. In fact the kernel on $K/Z$
consists of characters $E\to Z$ with values in $\{\pm I\}$, all inner
by nondegeneracy. The extension is therefore exactly that of
\cite[Theorem 1 and Corollary 2, pp.~406--407]{he-griess}, which is
nonsplit for $r\ge3$. In the symplectic case the kernel group in this
reference is the central product of the extraspecial group generated
by the $X_a,Z_b$ and the scalar group of order four. A subgroup of
$G/Z$ mapping onto $S$ intersects $E$ in an $S$-submodule, necessarily
all of $E$ by nonsplitting and irreducibility. Thus a subgroup $U$ of
$G$ mapping onto $S$ satisfies $UZ=G$ and $G=G'=U'\le U$.
\end{proof}

The matrix groups just described also exist independently of a
Galois realization. Indeed each is finite, since its projective image
is finite and its scalars have determinant one. Its displacement
kernel is read off from the definition, all the listed displacements
having determinant one. In the symplectic case $(I+iD_x)/(1+i)$
realizes the transvection in direction $x\ne0$, with determinant
$(-i)^{n/2}=1$. In the orthogonal case each totally singular plane
$\langle x,y\rangle$ gives
\[
       C_{x,y}=(I+D_x+D_y-D_xD_y)/2 .
\]
It commutes with $\mathcal J$, and acts negatively just on the
common $(-1,-1)$ weight, of dimension $n/4$, so has determinant one.
On conjugation by $D_v$ the two weight signs change by
$(-1)^{B(v,x)}$ and $(-1)^{B(v,y)}$. Comparing the four weights
shows that $C_{x,y}D_vC_{x,y}^{-1}$ is a scalar multiple of
$D_vD_y^{B(v,x)}D_x^{B(v,y)}$. This gives $h_{x,y}$, already
shown to lie in $\Omega(Q)$. In either case the indicated actions
generate a nontrivial normal subgroup of $S$ and hence all of $S$.
The argument for perfectness now applies to these groups as well.

If all finite inertia is of type~I, the extension of the $S$-field
by the field cut out by $V$ is unramified at all finite places, since
inertia intersects $K$ trivially. On every ramification layer the
normalized codimension in the regular representation of $S$ is twice
that on $V$. The root discriminant of the $S$-field is consequently
$\delta_V^2$.

\subsection{Ranks in Frobenius cosets}

For a lift $f$ of arithmetic Frobenius at the prime in question write
\[
 X_k=N^{-1}\sum_{g\in f^kJ}F(g),\qquad
 z_k=N^{-1}\sum_{g\in f^kJ}T(g).
\]
Both use the full dimension for normalization. In particular
$|z_k|\le h(X_k)$ by concavity, and $X_k\ge |z_k|^2$.
Also $F(gh)\ge F(g)F(h)$ by subadditivity of rank.

\begin{lemma}\label{he-coset}
Let $M=J/K_J$ for either type, $\Theta$ the conjugation by $f$ on
$M$ and $r_k=\rank(\Theta^k-1)$. For $g\in f^kJ$,
$s(g)\ge r_k$, with $s(g)\ge2r_k$ if $J$ is abelian. Also
\[
 |z_k|\le
 \begin{cases}
 2^{-r_k}&\text{in type I},\\
 2^{-1-r_k}&\text{in abelian type II},\\
 2^{-1-\lceil r_k/2\rceil}&\text{in nonabelian type II}.
 \end{cases}
\]
If $p=2$ and $fJ$ contains $g$ with $s(g)=8$ and an eigenvalue of
order $17$ on $E$, either $X_0\ge7/16$ or $|z_1|\le1/32$.
\end{lemma}

\begin{proof}
In type~I with $N\le2$ the rank statements are trivial. Otherwise
every normalizer fixes $x$, the common nonzero vector of the planes
in type~I or the direction of $z$ in type~II. The stabilizer of $x$
in $\Sp(E)$ consists of $u(a,d)H$ with $H\in\Sp(W)$ acting trivially
on $\langle x,y\rangle$, by removing the action on $x^\perp/\langle
x\rangle$ and imposing preservation of $B$. The elements $u(a,d)$
in \eqref{he-rad} form an elementary abelian group containing $A(J)$,
and conjugation by $A_f=u(a,d)H$ sends $u(b,c)$ to $u(Hb,c)$.
For the space $L\subset W$ of occurring $b$ this gives
\[
 r_k=\rank(H^k-1\mid L)\le\rank(H^k-1)\le s(g).
\]
Indeed the proportion of fixed elements in $M$ equals the proportion
in $L$ even when both $c$ occur over each $b$. If $J$ is abelian the
displacements on the negative space commute and $L$ is totally
isotropic. In the flag $L\subset L^\perp\subset W$ the first space and
last quotient are dual, giving the doubled rank bound. More generally
in type~II the commutator form identifies $J/Z(J)$ with the symplectic
subquotient $L/(L\cap L^\perp)$, equivariantly for $f$.

For type~I apply Lemma~\ref{he-trace} on the coset. For type~II,
$f$ centralizes $z$, and $V^J$ is the positive half of $V$. Its
restriction $C=f|_{V^J}$ acts on the displacements of $W$ by $H$.
Consequently $z_k$ is half the Galois average of the normalized trace
of $C^k$, giving the other two bounds.

Finally an eigenvalue of order $17$ occupies a full irreducible
eight-space, since $2$ has order eight modulo $17$. The remaining
space is fixed, so the eight-space is nondegenerate and survives in
$x^\perp/\langle x\rangle$ whenever $x$ is fixed. In type~II this
gives $|z_1|\le 1/32$. In type~I with $N>2$ the invariant isotropic
space $L$ meets the irreducible summand trivially, hence $H$ fixes
$L$ pointwise. Then $\Theta=1$, so the decomposition group is abelian.
Inertia is an elementary abelian quotient of $\Z_2^\times$ by local
reciprocity, whence $N\le4$. This gives $X_0\ge7/16$ also covering
$N\le2$.
\end{proof}

\begin{lemma}\label{he-eight}
Let $A$ be binary symplectic and set $F_j=2^{-\rank(A^j-1)}$.
If $\rank(A-1)=8$, then $F_k\ge c_k$ for at least one entry of
\[
\begin{array}{c|rrrrrrr}
 k&5&6&7&8&9&15&17\\ \hline
 c_k&1/16&1/16&1/4&1/4&1/4&1&1
\end{array}
\]
where the last two entries are needed only for the corresponding
eigenvalue orders. For rank at most seven the first five columns
suffice with bounds $1/8,1/4,1/2,1/4,1/2$ respectively.
For $A=A_g$, $g\in fJ$, each such bound gives $X_k\ge c_k X_0$.
\end{lemma}

\begin{proof}
The orbit of a nonidentity eigenvalue under squaring and inversion
has even size $2d$, and the order divides $2^d+1$ or $2^d-1$.
Indeed inversion either acts as the halfway shift on a squaring
orbit or interchanges two such orbits. All members occur by
symplecticity. For orders $5,7,9,15,17$ the orbit sizes are
$4,6,6,8,8$ respectively. Raising to the stated order increases the
fixed dimension by at least this size.

Otherwise all nonidentity eigenvalues have order three. Write $b$ for
the total dimension of their primary spaces. On each, a power
divisible by $3\cdot2^j$ fixes at least $\min(2^j,b/2)$ dimensions.
On the primary space at one, let $a$ denote the rank of $D=A-1$.
If $a$ is positive and even the largest Jordan block has size at
most $a$. Otherwise there is just one nontrivial block of length
$a+1$. Take $D^av\ne0$. It is orthogonal to $\ker D+\operatorname{im}D$
and also to $v$ since $D^*=A^{-1}D$ and
$B(v,D^av)=B(D^{a/2}v,D^{a/2}v)=0$. These spaces and $v$ span the
primary space, contradicting nondegeneracy. Hence for positive even
$a$ squaring drops rank by at least two there.

For initial rank eight the following simultaneous lower bounds follow
by taking powers of the blocks (a dash means no bound is needed).
\[
\begin{array}{c|ccc}
 b&F_6&F_8&F_{12}\\ \hline
 0&-&1&-\\
 2&-&1/4&1/4\\
 4&1/4&-&1\\
 6&1/4&-&1\\
 8&1/16&-&1
\end{array}
\]
For example at $b=2$ the largest unipotent block has length at most
six, with at most one of length greater than four. At rank at most
seven, $b\le2$ leaves rank at most two after the eighth power.
For $b=4,6$ the sixth power leaves rank at most two by the same block
count. Finally average $F(g^ku)\ge F(g^k)F(u)$ over $u\in J$.
\end{proof}

\subsection{Signed traces and weights}

We again assume the global inertia hypotheses of \eqref{he-gauss}.

\begin{lemma}\label{he-signs}
Let $C$ be a finite order unitary in Heisenberg coordinates over
$\Q(i)$ normalizing the projective displacements, with symplectic
action $H$. This includes the restriction to the positive half in
type~II. Put $s_j=\rank(H^j-1)$, $t_j=\tr(C^j)/2^l$ in dimension $2^l$, and $b_j=\Re t_j$. Then
\[
 b_j\in\{0,\ \pm2^{-\lceil s_j/2\rceil}\}.
\]
For an odd prime $p$, $b_{pj}=0$ if and only if $b_j=0$. Otherwise
\[
 b_{pj}/b_j=\epsilon\,2^d,\qquad 2d=s_j-s_{pj},\qquad
 \epsilon=\pm1,\qquad \epsilon\,2^d\equiv1\pmod p.
\]
If $t_1\ne0$ we have
\begin{equation}\label{he-square}
 t_2=t_1^2\sum_{v\in\operatorname{im}(H-1)}(-1)^{Q_H(v)},\qquad
 Q_H((H-1)u)=B(u,Hu).
\end{equation}
In particular $b_1b_2\ne0$ forces $s_1$ even and
$B(u,(H-1)u)=0$ on $\ker((H-1)^2)$.
If $t_1=\pm2^{-s_1/2}$ with $s_1$ even and $s_2=s_1$, then the
$t_{2^a}$ for $a\ge1$ are all equal to the same signed
$2^{-s_1/2}$.
\end{lemma}

\begin{proof}
An unnormalized trace is a Gaussian integer of norm zero or
$2^{2l-s_j}$ for dimension $2^l$. Factoring in $\Z[i]$ proves the
first assertion and shows that odd rank with nonzero trace gives
real and imaginary parts of equal absolute value. The difference
$s_j-s_{pj}$ is even since the extra eigenspaces of $H^j$ come in
inverse pairs of equal dimension. In the cyclotomic integers the
trace of $C^{pj}$ is congruent modulo $p$ to the $p$th power of the
trace of $C^j$. The congruence descends to $\Z[i]$ by integrality
after division by $p$. Taking real parts gives congruent real parts
modulo $p$, and all nonzero real parts are signed powers of two.
This proves the odd prime assertions.

The expression for $Q_H$ is unchanged on adding a fixed vector to
$u$. Expanding $C$ in displacements as in Lemma~\ref{he-trace},
the coefficient at $(H-1)u$ has square $t_1^2(-1)^{B(u,Hu)}$.
Orthogonality gives \eqref{he-square}. If $s_1$ is odd and $t_1$
nonzero then $t_1^2$ is purely imaginary. If both traces are nonzero,
$C$ and $C^2$ commute with the displacements in their respective fixed
directions. For $H^2u=u$, the product $D_u(CD_uC^{-1})$ has direction
$(H-1)u$ fixed by $H$, but conjugation by $C$ interchanges its factors.
Their commutation proves the assertion on $\ker(H-1)^2$.

When $s_2=s_1$, the primary space at one is fixed pointwise and
$M=\operatorname{im}(H-1)$ is nondegenerate. These spaces persist
for all successive squares. The polar form of $Q_H$ on $M$ is $B$,
as follows by expanding $B((H-1)u,(H-1)v)$. For every $a\ge0$ the
form $Q_{H^{2^a}}$ is $H$-invariant with this polar form. They coincide,
since their differences are invariant linear forms on $M$, hence zero.
The sum in \eqref{he-square} thus stays fixed and its square is
$|M|$ by character orthogonality and nondegeneracy. The last claim
follows by iteration.
\end{proof}

\begin{lemma}\label{he-weights}
In type~I with $N=2^m\ge4$, $V^J$ is the direct sum of weight spaces
indexed by an affine space of size $N$ and one additional fixed weight.
Each weight has dimension $n/(2N)$. Frobenius acts on the affine space
with linear part $\Theta^{-\mathsf T}$. In elementary abelian type~II,
$V^J$ has weights indexed by a single affine space of size $N/2$,
each of dimension $n/N$, with the same description of the linear part.
For each $k$, on a weight fixed by $f^k$ the real trace divided by the
weight dimension is $0$ or $\pm 2^{-\lceil h_k/2\rceil}$, where $h_k$
is the rank after subtraction of the identity on the corresponding
symplectic quotient.
\end{lemma}

\begin{proof}
In type~I the sum $R$ of the moving planes is invariant under $A_f$.
In \eqref{he-normal} it is the space of the first $m+1$ modulations.
Choose commuting lifts forming an ordinary representation of $R$.
Their weights $(b,y)\in\F_2\times J^\vee$ all have the same dimension,
as nonzero displacements have trace zero. The action of $g_u$ on such
a weight is $(-1)^{b y(u)}$. The fixed space of $J$ consists of
$H_0=\{(0,y)\}$ and $e=(1,0)$. Conjugation changes lifts by signs
forming a character, so Frobenius permutes all weights affinely.
The set $H_0$ is the unique affine hyperplane contained in
$H_0\cup\{e\}$, since any distinct one has at least $2^{m-1}$ points
outside $H_0$. Hence $e$ is fixed. On $b=1$ the weights identify with
all characters of $J$, so the action is $\Theta^{-\mathsf T}$ there,
and the linear part on $H_0$ is the same. When $N=2$ there are four
equal weights on the single moving plane. The unique negative weight
is fixed, and with it as origin the action is the dual of the action
on that plane.

In elementary abelian type~II the Pauli subgroup on the negative half
has scalar group $\{\pm I\}$. Projection to displacement directions
therefore identifies $M$ with the totally isotropic space $L$ in the
proof of Lemma~\ref{he-coset}. On the positive half take commuting
lifts of $L$ forming an ordinary representation. Its weights have
equal dimensions and Frobenius acts by the inverse transpose on the
characters followed by translation, again because the lifts acquire
signs.

In either case a symplectic complement to the isotropic space in its
perpendicular induces a full displacement basis on each weight space.
Indeed its nonidentity displacements have zero trace there by expanding
the weight projector, and counting gives the square of the weight
dimension. On a fixed weight the symplectic action is induced on
$R^\perp/R$ in type~I or $L^\perp/L$ in $W$ in type~II. The trace is a
Gaussian integer because the projector and $f^k$ are over $\Q(i)$.
The trace formula and the norm calculation of Lemma~\ref{he-signs}
give the result.
\end{proof}
\section{The two unitary cases}\label{sec:win-unitary}

\begin{proposition}\label{prop:win-unitary}
In the complex Weil case with projective socle $\PSU_n(2)$ and in the
binary Heisenberg case with natural unitary factor $\PSU_n(2)$ of the
reduction in Proposition~\ref{sp:low}, assume the analytic hypotheses of
\eqref{eq:win-explicit} for the Galois averages, the permutation
representations and the auxiliary Weil representations used below. Then
\[
             \liminf_{n\to\infty}\delta_V\ \ge\ 31369^{1/4}
                         >13.30837 .
\]
Here $n$ denotes the natural unitary dimension.
\end{proposition}

We prove the proposition in several steps. Fix a subsequence with a
finite limiting root conductor below $31369^{1/4}$. We first show that
both cases supply a common kind of quotient, with the same quadratic
character controlling all local signs.

\subsection{Inertia in the complex Weil representation}

Write $\theta$ for a Weil constituent of $\GU_n(2)$, the full isometry
group, as in Section~\ref{sp:unitary}, and put $Q=2^n$. The derived group of
the inverse image of the socle in the actual image $G$ is
$H_0=\theta(\SU_n(2))$. Indeed the two groups have the same projective
image, commutators are unaffected by scalar factors, and $\SU_n(2)$
is perfect. In particular $H_0$ is normal in $G$. Its scalar subgroup
has odd order dividing $3$. Let $\Phi$ be the action on all projective
points over $\F_4$. It has boundedly many orbits. Denote its fixed
fraction at $a$ by $F(a)$.

A linear projective action has a representative $A\in\GU_n(2)$ and
$a=\zeta\theta(A)$ for a root of unity $\zeta$. This follows from
perfectness and Schur's lemma on $\SU_n(2)$. For the central character
$\alpha$ of $\theta$ put $b_0=(-1)^n\sum_{\lambda\ne1}\alpha(\lambda)$,
where $\lambda$ ranges over $\F_4^\times$. With
$d_\lambda=\dim_{\F_4}\ker(A-\lambda)$, central projection in
\eqref{sp:unitproj} gives
\begin{equation}\label{eq:unit-traces}
 \frac{\tr\theta(A)}{\dim\theta}
  =\frac{(-1)^n\sum_{\lambda}\alpha(\lambda)(-2)^{d_\lambda}}{Q+b_0},
 \qquad F(a)=\frac{\sum_{\lambda}(4^{d_\lambda}-1)}{Q^2-1}.
\end{equation}
For bounded $l=n-\max_\lambda d_\lambda$, normalize the dominant
eigenvalue to $1$, absorbing the scalar in $\zeta$. The normalized trace
is $\zeta(-1/2)^l+o(1)$, and $F=4^{-l}+o(1)$. If $l\to\infty$ both
tend to zero. A genuinely semilinear action has normalized trace $o(1)$
by Lemma~\ref{red:classical}. This proves
\eqref{eq:win-polygon} uniformly, since coprime powers preserve the
fixed fraction and a failure of uniformity would give a subsequence
of one of the indicated types.

We need an estimate for the mean
$d(J)=\tfrac32a_J(V)-a_J(\Phi)$ over a subgroup $J$.
Call a nonidentity element exceptional if it is $-\theta(A)$ with
$\rank(A-1)=1$. Such an $A$ is either a unipotent transvection of order
$2$ or a reflection of order $3$, by the one remaining dimension of
the characteristic polynomial. Thus the exceptional elements have
orders $2$ and $6$ respectively. All other nonidentity elements will
be counted by $B(J)$ in $J$. Uniformly in $J\ne1$ we have
\begin{equation}\label{eq:unit-gap}
 d(J)\ge\frac3{16}\frac{B(J)}{|J|}-o(1),\qquad a_J(V)\ge1/5
\end{equation}
for sufficiently large $n$. In fact average $\frac12+F(a)-\frac32 T(a)$.
Nontrivial scalars have $T(a)\le1/2$. For $l=1$, coprime powers leave
the normalized dominant eigenvalue equal to $1$. The order of $A$ is
its projective order, so the order $m$ of $\zeta$ divides that of $a$.
Consequently $T(a)=-\mu(m)/(2\varphi(m))+o(1)$, at most $1/4+o(1)$
unless $\zeta=-1$. For $l=2$ we obtain
$1/2+1/16-3/8=3/16$ up to $o(1)$, and for $l\ge3$ the trace is at
most $1/8+o(1)$ in absolute value. These estimates and the semilinear
bound prove the first inequality. The second follows since at least
half the elements of $J$ are nonidentity and each has $T(a)\le1/2+o(1)$.

No product of two exceptional elements is exceptional. The product of
their normalized matrices fixes a subspace of codimension at most two,
so if projectively of support one it is already normalized. Its lift
then has positive scalar sign. Here the projective action of $\GU_n(2)$
through $\theta$ has kernel its center, since its restriction to the
simple socle is faithful projectively and the socle has trivial
centralizer in its automorphism group. Translation by one exceptional
element therefore gives $B(J)\ge |J|/2-1$.

For inertia $I$ of order $N$ let $P=I_1$. Unless $I=1$ or $I$ is
generated by a negative lift of a transvection, we claim
\[
                         B(I)+B(P)\ \ge\ N/2 .
\]
In a cyclic $I$ there is at most one exceptional involution or at most
two exceptional elements of order six. They cannot coexist since the
cube of the latter is $-1$. This proves the claim for cyclic $I$.
Otherwise $P\ne1$ since the tame quotient is cyclic. If $|P|=2$, then
$P$ is central and the quotient cyclic of odd order, which makes $I$
cyclic. For $|P|=3$ both nonidentity elements are counted, and for
$|P|\ge4$ the translation bound gives $B(P)\ge1$.

Using the first two ramification groups in \eqref{eq:unit-gap} now
gives a contribution at least $(3/32)\log p$ from each such prime,
apart from an error of total size $o(1)$. Indeed the sum of the weights
of \emph{all} nontrivial groups, including $\log p$, is at most $5x_V$.
Thus $s\ge0$, and if any such prime persists along a subsequence then
$s\ge(3/32)\log 2$. Proposition~\ref{prop:win-base} would give
\[
 e^x>13.04516837\,\exp\!\left(\frac{(3/32)\log 2}{3/2+500/3049}\right)
       >13.56469 .
\]
All nontrivial finite inertia groups are consequently generated by
negative lifts of transvections for sufficiently large $n$.

\subsection{A quotient and a common test representation}

Finite inertia groups normally generate $G$ by Minkowski's discriminant
bound. Hence $G=H_0\times\{\pm1\}$ in the complex case. Indeed $H_0$
contains each positive transvection lift, at least one prime ramifies,
and $H_0$ has no scalar of order two. Projection gives a quadratic
character $\epsilon=\chi_D$ for a signed fundamental discriminant $D$
and a surjection onto $\PSU_n(2)$. At each ramified prime the joint
inertia image is generated by $(\bar J,-1)$ for a transvection $J$.
On each nontrivial lower ramification group the codimensions of
invariants, divided by degree, are respectively
\begin{equation}\label{eq:unit-conductor}
 a_I(V)=\frac{Q+4b_0}{4(Q+b_0)},\qquad
 a_I(\Phi)=\frac{3Q^2}{8(Q^2-1)},\qquad a_I(\epsilon)=1 .
\end{equation}
These follow by substituting $d_1=n-1$ in \eqref{eq:unit-traces}.
Since $q_\epsilon=|D|$, the first two fractions multiply $\log|D|$
to give the respective logarithmic root conductors.

In the Heisenberg case first use $\Phi=\C[E]$. Its orbit ratio tends
to zero because every nonzero orbit spans the irreducible module $E$
and thus has at least $\dim_{\F_2}E$ elements. Lemma~\ref{he-trace}
and Proposition~\ref{prop:win-base} give $s<(3/32)\log 2$ by the
same numerical comparison. Since all local differences are nonnegative,
each local difference $\mathcal D_p$ before multiplication by $\log p$
is eventually below $3/32$, uniformly in $p$.
Proposition~\ref{he-transfer} supplies the same joint inertia data and
$\delta_V=|D|^{1/4}$. We now take $\Phi$ to be the unitary point
permutation representation also in this case.

In both cases we can pass to fixed $D$, since $|D|$ is bounded. The
joint image is $\PSU_n(2)\times\{\pm1\}$ by perfectness. We have
$x=\tfrac14\log|D|$ and $y=3x/2$ for the unitary point representation.
For the short test choose the following representation $U$ twisted
by $\epsilon$ in each case.
\begin{itemize}
\item If $3\mid n$, take the Weil constituent with trivial central
character, which factors through $\PSU_n(2)$.
\item If $3\nmid n$, use $\SU_n(2)=\PSU_n(2)$ and take the full Weil
representation, the sum of the three constituents.
\end{itemize}
All constituents have growing degree and none is trivial.
By \eqref{eq:unit-conductor}, applied on a common splitting field,
$\lim x_U=x$. For any element of bounded support $l$ let $A$ be its
unitary lift normalized to have dominant eigenvalue $1$. The two
limiting traces are given by
\begin{equation}\label{eq:unit-normal}
 F=4^{-l},\qquad T_U=\epsilon\,(-1/2)^l\mathbf1_{\det A=1}.
\end{equation}
Indeed, if $3\mid n$ the normalization preserves determinant one.
Otherwise the unique special unitary lift has dominant eigenvalue $1$
exactly when $\det A=1$, and the full Weil trace uses the dimension of
the $1$-eigenspace. For support tending to infinity both traces vanish.
We pass to subsequences so that supports are constant or tend to infinity,
and the finite choices stabilize for each fixed power. An element of
unbounded support may still have powers of bounded support.

\subsection{Powers of a Frobenius coset}

At an unramified prime $p$ the Frobenius element $g$ has sign
$\epsilon(g)=\chi_D(p)$. At a ramified prime take a lift $g$ and write
$\tau=(\bar J,-1)$ for the inertia generator. It commutes with $g$.
Their special unitary lifts commute as well, since a conjugate of $J$
differing from $J$ by a central scalar still has order two. Write
$F_k,T_k$ for the averages of \eqref{eq:unit-normal} over $g^k I$.
In a ramified coset the two supports differ by at most one. When bounded
the dominant eigenvalues agree, since the fixed hyperplane of $J$
meets the dominant eigenspace in codimension at most one. The normalized
determinants thus agree too. Equal supports give $T_k=0$.

Call $d$ active when its support is bounded and, at a ramified prime,
the two supports differ. In this case let $A$ be the normalized matrix
of the element of smaller support (the unique element if unramified),
and let $\sigma$ be its sign. Put $l_j=\rank(A^j-1)$ and
$q_j=\mathbf1_{(\det A)^j=1}$. Then
\begin{equation}\label{eq:unit-progression}
 T_{dj}=a\,\sigma^j(-1/2)^{l_j}q_j,\qquad F_{dj}=b'\,4^{-l_j},
 \qquad (a,b')=
 \begin{cases}
 (1,1)&p\nmid D,\\
 (3/4,5/8)&p\mid D .
 \end{cases}
\end{equation}
The sign $\sigma$ is $\chi_D(p)^d$ if unramified. Otherwise we allow
both signs, fixing one for the entire progression.

To verify the ramified case, let $v$ span $\operatorname{im}(J-1)$.
As $A$ commutes with $J$, it preserves this line. The increase in rank
from $A-1$ to $AJ-1$ implies $v\notin\operatorname{im}(A-1)$, hence
$Av=v$. Since $\operatorname{im}(A-1)=\ker(A-1)^\perp$, a vector fixed
by $A$ pairs nontrivially with $v$. Their plane is nondegenerate,
$A$ fixes it pointwise, and $J$ is a transvection there and the identity
on the orthogonal complement. The two ranks at $dj$ are therefore
$l_j,l_j+1$ with opposite signs. Taking the average proves
\eqref{eq:unit-progression}. In particular $T_k^2\le F_k$ always and
$T_k^2\le(9/10)F_k$ at ramified primes.

One further implication will be useful. If $2$ is active and $1$ is
inactive then $T_k=0$ for every odd $k$. Indeed, if an odd power also
had bounded support, B\'ezout's identity would give bounded support for
$g$ by intersecting the two dominant eigenspaces. Thus the only case
to check is ramified with $g$ of bounded support. Normalize its matrix
to $B$. On the line spanned by $v$, $B$ has eigenvalue $\eta$. Since
$J-1$ commutes with $B$ and has image in that line, it vanishes on every
other generalized eigenspace. Activity of $2$ forces $\eta^2=1$, hence
$\eta=1$. On the generalized $1$-eigenspace, $B$ and $BJ$ are unipotent
and their odd powers preserve their respective fixed dimensions.
These are equal there by inactivity of $1$. On the other summands $J$
acts trivially, and $(BJ)^k=B^kJ$ for odd $k$. This proves the assertion.

\subsection{Finite evaluation}

We give the enumeration in detail since independently choosing a sign or
a rank for every power loses the discriminant bound. Suppress $p$ in
$w_k=w_{p,k}$ and write $f_k=f(k\log p)$, where $f$ is a single test
of radius $15$. In \eqref{eq:win-cost} use $T_k,F_k$ as $z_{p,k},X_{p,k}$,
so each summand is at most
\[
                 U_k=w_k f_k^2/(4t).
\]
This follows by completing the square. Use this alone at $p>307$.
At infinity a normalized involution has determinant one. Bound
$C_\infty$ by the maximum of
$-\operatorname{sgn}(D)R(f)(-1/2)^l-t(\pi/2)4^{-l}$ for
$0\le l\le12$ and $|R(f)|2^{-13}$.

For $p\le307$ let $K=\lfloor B_p/\log p\rfloor$, where $B_p=31$ for
$p\le11$, $B_p=19$ for $11<p\le40$, and $B_p=15$ otherwise. For an
active $d$ of initial rank $l=l_1\le S$, put $m=\lfloor K/d\rfloor$.
The sum over multiples of $d$ is bounded above by
\begin{equation}\label{eq:unit-P}
 P_d=\sum_{j=1}^m w_{dj}
   \left(-a f_{dj}\sigma^j(-1/2)^{l_j}q_j-t b'4^{-l_j}\right)
   -\frac{2t b'4^{-l}\log p}{p^{dm/2}(p^{d/2}-1)} .
\end{equation}
The last term uses $l_j\le l$ beyond the short support.

Here is a finite list containing every possible rank vector with its
determinant flag. Write $u_j=2^{\nu_2(j)}$. A Jordan block of size
$e\ge2$ at eigenvalue $1$ contributes $(e-u_j)_+$ to $l_j$.
Omit $1$-blocks of size one. The remaining eigenvalues, with their
block sizes, are stable under $\xi\mapsto\xi^{-2}$ by the unitary
identity $A^{-1}=(A^{(2)})^{\mathsf t}$ in an orthonormal basis.
For eigenvalue order $r>1$ odd, let $a_0$ be the least positive integer
such that $r\mid 2^{a_0}-(-1)^{a_0}$. An orbit of blocks of size $e$
contributes
\[
 a_0\big(e-\mathbf1_{r\mid j}\min(e,u_j)\big)
\]
to $l_j$, since the roots of $X^j-1$ have multiplicity $u_j$. Its
determinant is trivial precisely if
$r\mid e(2^{a_0}-(-1)^{a_0})/3$, by multiplying the eigenvalues.
Enumerate $a_0\le S$ and all such divisors and sizes with $a_0e\le S$.
Add these vectors and the unipotent vectors with repetition up to
initial rank $S$, starting with the zero vector. Two nontrivial
determinant flags may combine to either flag, as the determinants lie
in a group of order three. A nontrivial total flag means $q_j=1$
exactly for $3\mid j$.

Take $S=12$ at $2$ and $S=10$ elsewhere. Say that $d$ passes if active
with initial rank at most $S$. Otherwise its summand is at most
$E_d=w_d|f_d|2^{-S-1}$. For each local sign or ramification state take
the maximum of the following applicable bounds, over the enumerated
vectors, allowing zero as an extra upper candidate.
\begin{enumerate}
\item If $1$ passes, use $P_1$. If it fails and $p>3$, use
$E_1+\sum_{k\ge2}U_k$.
\item At $p=2,3$ if $1$ fails and $2$ passes, use
\[
 P_2+E_1+\min\left\{\sum_{\substack{k\ge3\\k\ {\rm odd}}}U_k,\
 2^{l-S-1}\sum_{\substack{k\ge3\\k\ {\rm odd}}}
                 w_k|f_k|2^{-l_k}\right\},
\]
where $l_k$ now belongs to power $2k$, and unlisted $l_k$ may be
replaced by zero. The second bound is valid by the odd power assertion
above if $1$ is inactive. Otherwise let $r_j$ be the ranks from $d=1$
in \eqref{eq:unit-progression}. Then $r_1\ge S+1$, $r_2=l$ and
$r_{2k}=l_k$. For odd $k$ the kernels of $A^2-1$ and $A^k-1$ intersect
in $\ker(A-1)$, and their sum lies in $\ker(A^{2k}-1)$. Therefore
$r_k\ge r_1+r_{2k}-r_2$, proving the bound.
\item If $1,2$ both fail, use $E_1+E_2+\sum_{k\ge3}U_k$ at $3$.
At ramified $2$ multiply the last sum by $9/10$.
\item At unramified $2$ if both fail, test $3$ with cutoff $10$.
Add to $E_1+E_2$ either $P_3+\sum_{k\ge4,\ 3\nmid k}U_k$ if it passes,
or $w_3|f_3|2^{-11}+\sum_{k\ge4}U_k$ otherwise.
\end{enumerate}

The following are the three rows of \eqref{eq:win-autocorr}, used
separately with their indicated multipliers.
{\small
\[
\begin{array}{c@{\qquad}l}
t&d\\ \hline
3.00417&(100000,-120038,65864,-9700,-2107,-653,-556,-485)\\
3.67523&(100000,-118826,63985,-9054,-1805,-780,-490,-318)\\
2.13442&(100000,-120447,68403,-12723,-2673,-745,-516,-13)
\end{array}
\]}
With the enclosures of Section~\ref{sec:win-arb},
\texttt{unitary.py} evaluates the $235220$ prime powers and the preceding
finite maxima at $128$ bits. The sums of $U_k$ over $p>307$ are bounded
above by $0.001740546$, $0.001036623$ and $0.001659406$ respectively.
Even choosing the worst state independently at every place in the
first test gives $e^x>13.28575$ by \eqref{eq:win-affine}. Hence it
suffices to check $29029\le |D|<31369$.

For each integer of either sign in that interval keep the squarefree
$D\equiv1\bmod 4$ and the $D=4d$ with $d$ squarefree and
$d\equiv2,3\bmod4$. At $p\le307$ select the local bound by the
Kronecker symbol $(D/p)$, using the ramified bound for zero.
At infinity use the sign of $D$. If $C^+$ denotes the sum of all the
resulting upper bounds including the tail, \eqref{eq:win-affine} requires
\[
                |D|\ \ge\ \exp\bigl(4(N(f)+tL-C^+)/Z_t\bigr).
\]
Of the $1429$ signed discriminants the first row excludes $1427$, the
second excludes $+31336$, and the third excludes $+31361$. The largest
right side over the three rows exceeds $|D|$ by more than $27.71$ in
every case. This contradiction proves Proposition~\ref{prop:win-unitary}.
\section{Bounding the contribution at two}\label{sec:affine}

We first record a wider range for primitivity. Assume $\mathcal A$.
By Proposition~\ref{sp:low}, up to $15.3862$ a primitive inducing
block has no extra tensor factor. Its permutation representation
satisfies \eqref{eq:win-polygon} by Lemma~\ref{he-trace} or
\eqref{eq:unit-traces}. To pass this inequality to the induced pair,
average the normalized generator traces and fixed fractions on the
fixed cosets, inserting $(0,0)$ at moved cosets, and use concavity.
For a fixed coset the generator average is the ordinary Galois
average for the corresponding element of the stabilizer, since the
orders there divide the common order. If the inducing field differs
from $\Q$, \eqref{sp:extra} gives $s\ge(\log 3)/4$ in the limit.
Proposition~\ref{prop:win-base} would force
\[
 e^x>13.04516837\cdot3^{1/(4(3/2+500/3049))}>15.3862 .
\]
Thus for sufficiently large dimension every $V$ with
$\delta_V\le15.3862$ is itself primitive.

Suppose henceforth that the dimension tends to infinity with
$\delta_V\le B<13.14660$. Proposition~\ref{sp:low} and the unitary
exclusion in Proposition~\ref{prop:win-unitary} leave the symplectic
and orthogonal actions in characteristic two. For $\Phi=\C[E]$,
every nonzero orbit spans the irreducible module $E$, so
$u_\Phi\le |E|^{-1}+1/\dim_{\F_2} E$. Lemma~\ref{he-trace} supplies
\eqref{eq:win-polygon}. The nonnegative discrepancies $d(J)$ give
$y\le 3x/2$, and Proposition~\ref{prop:win-base} gives
\[
    0\le s=\tfrac32x-y<0.013 .
\]
Consequently $\mathcal D_p<3/32$ simultaneously at every prime
in sufficiently large dimensions, since
$\mathcal D_p\log 2\le\tfrac32\log\delta_V-\log\delta_\Phi$.
Corollary~\ref{he-inertia} and Proposition~\ref{he-image} therefore
apply. In particular $X_{3,0}\ge5/8$.

The following table uses the notation of \eqref{eq:win-affine}.
Each row gives a strict inequality $x+ty>Z_t\log c$ under the indicated
restriction on the limiting traces. The last row omits the entire
summand at $2$, so its inequality holds with $C_2$ added to the
left even without that restriction.
\begin{table}[ht]
\centering
\caption{Bounds with restricted traces at $2$}\label{tab:affine}
\begin{tabular}{lrr}
\toprule
Restriction & $t$ & $c$\\
\midrule
$|z_{2,1}|\le1/32$  & 5.87673 & 13.056725\\
$|z_{2,1}|\le1/64$  & 5.33091 & 13.072680\\
$|z_{2,1}|\le1/128$ & 5.22164 & 13.082639\\
$|z_{2,1}|\le1/256$ & 5.21375 & 13.087792\\
$z_{2,k}=0$ for all $k\ge1$ & 3.89779 & 13.1457076\\
\bottomrule
\end{tabular}
\end{table}

For these bounds use radius $15$ and $g=0$. The records of
\texttt{search15.json} give, in order, the radius, row length,
twice the exponent of the first trace bound (or $-2$ for omission),
a signature flag, a reserved zero, $t$, the integer row, and the
numerators of the slopes in \eqref{eq:win-slopes} with denominator
$10^6$. The first four records have $21$ slopes each. The verifier
\texttt{optimized.py} checks all the inequalities on these slopes.
For $U=2^{-j}$ and $3\alpha_1 U\le2$ the first supremum is
$U-\alpha_1U^2$, since the slope of $h$ immediately to the left
of $U^2$ is $2/(3U)$. Use all vertices for the other powers, and
\eqref{eq:win-generic} for all other places. This proves the table.

\subsection{A strict gain at three}

Fix the last row henceforth, with $t=3.89779$, $Z=Z_t$, and
\[
  (100000,-119298,65866,-10667,-1831,-592,-14,143)
\]
as the cosine row defining $f$. At $p=3$ set $v_j=w_{3,j}|f(j\log 3)|$,
$X_j=X_{3,j}$, $z_j=z_{3,j}$, $V_*=\sum v_j$ and
\[
 \alpha=tM_1/V_*,\quad R_d=tM_d-\alpha\sum_{d\mid j}v_j,\quad
 X=1/256,\quad Y=1/1024,\quad J=1/16-\alpha X .
\]
The routine \texttt{gain8} checks $R_d>0$ for $2\le d\le13$ and
$32/5<\alpha<32/3$. Larger $d$ have $R_d=tM_d$. Thus $J$ is the
maximum of $h(u)-\alpha u$, the generic upper bound is $V_*J$, and
the saving satisfies
\[
 G_3=V_*J-C_3\ \ge\
 \sum_{j\ge1}v_j\ell_j+\sum_{d\ge2}R_d y_d,\qquad
 \ell_j=J-|z_j|+\alpha X_j\ge0 .
\]
The following two lower bounds correspond to the presence and absence
of an element of rank eight in the first Frobenius coset.
Pass to a subsequence with that choice fixed.
\begin{equation}\label{eq:rankgain}
\begin{aligned}
 G_3 &\ge(c_k X_0-X)
 \min\big(\{v_1(\alpha-16/3)\}\cup\{R_d:1<d\mid k\}\big)
 &&\text{if present},\\
 G_3 &\ge v_1\big(1/32-\alpha(X-Y)\big)\\
 &\quad +(X-Y)\min\{v_1(\alpha-32/5),v_2(32/3-\alpha),R_2\}
 &&\text{if absent}.
\end{aligned}
\end{equation}
In the first line take a pair $(k,c_k)$ from Lemma~\ref{he-eight},
passing again to a subsequence. Subadditivity of rank under multiplication
gives $F(ab)\ge F(a)F(b)$, so averaging after taking the $k$th power
gives $X_k\ge c_k X_0$. Use the slope $16/3$ to the right of $X$
and $X_k-X_1=\sum_{1<d\mid k}y_d$. In the second line, remove the
vertex $(X,1/16)$ in the bound on the first coset. The rank seven
and nine points still lie below the new chord from $(Y,1/32)$ to
$(1/64,1/8)$, of slope $32/5$. Thus
\[
 \ell_1\ge 1/32-\alpha(X-Y)+(\alpha-32/5)(X_1-Y)_+,\quad
 \ell_2\ge(32/3-\alpha)(X-X_2)_+ .
\]
Use $y_2=X_2-X_1$ to conclude.

With $X_0\ge5/8$, the routine in \texttt{verify\_low\_spectrum.py}
gives minima exceeding $0.00046812$ and $0.01403$, respectively.
Hence the bound with
the cost at $2$ omitted improves to
$13.1457076\exp(0.00046812/Z)>C$, where $C=13.14660$.

\subsection{Returning the local cost}

Now write $z_k=z_{2,k}$, $X_k=X_{2,k}$, $f_k=|f(k\log 2)|$.
For any bounds $|z_k|\le2^{-j_k}$ with nonnegative integral $j_k$,
\begin{equation}\label{eq:loss}
\begin{aligned}
 \mathcal L&=2\log2\sum_{k=1}^{21}2^{-k/2}
            \sup_{a\in\Z,\ a\ge j_k}\{f_k2^{-a}-t4^{-a}\},\\
 e^x&>C\exp\big((ts-\mathcal L)/Z\big).
\end{aligned}
\end{equation}
Indeed, the cost $C_2$ is at most $\mathcal L$. At each power maximize
$f_k\min(h(u),2^{-j_k})-tu$ on $[0,1]$. It decreases beyond the
truncation point and is linear between consecutive vertices before
that point. A vanishing trace can be assigned zero cost. Powers beyond
$21$ have nonpositive cost. We will use the two finite checks
\begin{equation}\label{eq:sums}
  \sum_{k=1}^{21}2^{k/2}f_k<12,\qquad
  \sum_{k=1}^{21}2^{-(k\bmod 2)/2}f_k<2.754 .
\end{equation}
The strict gain at $3$ was obtained without using any of the
conductor difference $s$. This accounts for its full coefficient
in \eqref{eq:loss}.
\section{Ramification at two and discreteness}\label{sec:two}

We work in the binary Heisenberg case under the hypotheses of
\eqref{eq:loss}. Write \(B_0=13.145707\) and \(C=13.14660\).
Suppose that the dimensions tend to infinity and that \(\delta_V\le B<C\)
for a fixed \(B\). We use the two types of inertia in
Proposition~\ref{he-small}, allowing the trivial group in type~I. At every ramified
odd prime \(p\) the inertia group has order two and contributes \(p^{1/4}\).
Let \(A\) be the product of these primes. Thus
\[
                 \delta_V=A^{1/4}2^u,\qquad A\le B^4,
\]
where \(u\) is the conductor exponent at \(2\) divided by \(\dim V\).
We compute \(u\) and relate its denominator to the Frobenius traces
that occur in \eqref{eq:loss}.

\subsection{Square classes and the central involution}

Let \(L\) be a completion at \(2\) of the field cut out by \(V\), let
\(K_0\) be its maximal unramified subextension over \(\Q_2\), and put
\(J=\Gal(L/K_0)\), \(N=|J|=2^m\). We write \(F\) for a lift of arithmetic
Frobenius. The lower ramification groups satisfy \(J_0=J_1=J\).
For a quotient \(P\) of \(J\), write \(D_P\) for the exponent of the
relative discriminant over \(K_0\) of the corresponding extension,
divided by \(|P|\). All local valuations are normalized to have value
group \(\Z\). We use the different formula, compatibility of lower
numbering with subgroups and upper numbering with quotients, and the
Hasse--Arf theorem in the form of
\cite[6.5.9, 6.5.16, 9.6.6 and 9.6.10]{two-sharifi},
see also \cite[Chapters III, IV and VI]{Serre}.

\begin{lemma}\label{lem:two-kummer}
Let \(P\) be an elementary abelian quotient stable under \(F\), of
dimension \(b\) over \(\F_2\). Put \(\eta=1\) if the extension for \(P\)
contains a quadratic extension of \(K_0\) generated by a square root of
an element of odd valuation, and put \(\eta=0\) otherwise. Then
\[
 D_P=2(1-2^{-b})+\eta/2,\qquad
 |P^v|=2^\eta\quad (1<v\le2),\qquad P^v=1\quad(v>2),
\]
where the superscripts denote upper numbering. One can choose a monic
polynomial \(P_0\in\F_2[T]\), of degree \(\ell=b-\eta\) and constant
term \(1\), such that simultaneously
\begin{equation}\label{eq:two-rank}
 \rank(F^k-1\mid P)\ \ge\ \ell-h_k\ \ge\ (\ell-k)_+,\qquad
 h_k=\deg\gcd(P_0,T^k-1) \qquad(k\ge1).
\end{equation}
More precisely, as an \(\F_2[T]\)-module under Frobenius one has
\begin{equation}\label{eq:two-module}
       P\simeq\F_2[T]/(g)\oplus\F_2^\epsilon,\qquad
       0\le\epsilon\le\eta,\quad g(0)=1,
\end{equation}
with the last summand fixed pointwise. In particular \(P\) is
cyclic when \(\eta=0\).
\end{lemma}

\begin{proof}
The Kummer pairing identifies \(P^\vee\) equivariantly with a space of
square classes in \(K_0^\times\). Its unit classes form a subspace of
dimension \(\ell\). Write \(U_i=1+2^i\mathcal O_{K_0}\). Each unit class
has a representative in \(U_1\), since the multiplicative group of the
residue field has odd order. The classes from \(U_2\) give trivial or
unramified extensions, as \(\sqrt{1+4c}=2x-1\) with \(x^2-x=c\).
Total ramification therefore embeds the unit subspace in
\(U_1/U_2\) by reducing representatives, since \(U_1^2\subseteq U_2\).
This quotient is the additive residue field with Frobenius acting by
squaring. The normal basis theorem makes it cyclic over \(\F_2[T]\),
including when \([K_0:\Q_2]\) is even. Its submodule is cyclic as well,
say \(\F_2[T]/(P_0)\), with \(P_0=1\) for the zero submodule.
The kernel of \(F^k-1\) on this module has dimension \(h_k\).
Restriction and duality give \eqref{eq:two-rank}. For \eqref{eq:two-module}, embed all of \(P^\vee\) in
\(\F_2^\eta\oplus U_1/U_2\) by recording the valuation modulo two
and removing the power of \(2\) and the Teichm\"uller unit before
reducing. This is equivariant and injective by the same unramified
class argument. The dual of a cyclic
module with invertible operator is cyclic, since inversion and transposition
preserve the degree of the minimal polynomial. Dualizing the embedding
therefore expresses \(P\) as the sum of a cyclic submodule and at most
one fixed line. Discard the line if it lies in the cyclic submodule,
and otherwise the sum is direct. The polynomial \(g\) need not equal
\(P_0\).

For a nonzero unit class use \(1+2c\) with \(c\) a unit. The Eisenstein
polynomial \(T^2+2T-2c\) for \(\sqrt{1+2c}-1\) gives discriminant
exponent \(2\). An odd valuation class gives exponent \(3\) by
\(T^2-2c\). The latter classes, when present, form half of \(P^\vee\).
Averaging the exponents gives \(D_P\) by the conductor--discriminant
formula. The corresponding quadratic upper jumps are \(1\) and \(2\).
The upper groups follow by intersecting the kernels of the characters
whose jumps are smaller than \(v\).
\end{proof}

In type~I put \(P=J\). In type~II put \(P=J/\langle z\rangle\), where
\(z\) is the distinguished involution in the kernel of the symplectic
action. In the latter case set
\[
        d_z=\#\{i\ge0:z\in J_i\}
             =v_{L^{\langle z\rangle}}(\mathfrak d_{L/L^{\langle z\rangle}}).
\]
Here \(\mathfrak d\) denotes the relative discriminant ideal. The equality
follows from the different formula for the totally ramified quadratic
extension, and the discriminant in a tower gives \(D_J=D_P+d_z/N\).

Write \(\mathbf r_M\) for the regular character of \(M\) divided by its
degree, inflated to \(J\) if necessary. In type~I the normalized
character is \((1+\mathbf r_J)/2\). In type~II its Galois average is
\(1/2+\mathbf r_J-\mathbf r_P/2\), by evaluation at \(1,z\) and
all remaining elements. Extending the conductor linearly to these normalized characters gives
\begin{equation}\label{eq:two-delta}
 u=
 \begin{cases}
   D_J/2=1-1/N+\eta/4 &\text{in type I},\\
   D_J-D_P/2=1+\eta/4+(d_z-2)/N &\text{in type II}.
 \end{cases}
\end{equation}
For clarity, write \(s_V=\tfrac32\log\delta_V-\log\delta_\Phi\)
before passing to the limit \(s\). In type~II, every layer containing
\(z\) contributes at least \(3\log 2/(2N)\) to \(s_V\), since the
individual discrepancy of \(z\) is \(3/2\) and all others are
nonnegative. Hence
\begin{equation}\label{eq:two-slack}
                 s_V\ge\frac{3d_z}{2N}\log2,\qquad d_z/N<1/4
\end{equation}
eventually, since the bound on \(s\) is less than \(0.013\).

\begin{lemma}\label{lem:two-central}
In type~II with \(d_z/N<1/4\), if \(J\) is abelian then it is
elementary abelian and \(d_z=2\). If \(J\) is nonabelian, put
\(D=\sqrt{[J:Z(J)]}\). Then
\[
   d_z\ge 2+\frac{N}{4D},\qquad J_2\subseteq Z(J),\qquad
   J/Z(J)\ \text{is cyclic as an }\F_2[F]\text{-module}.
\]
\end{lemma}

\begin{proof}
If \(J\) is elementary abelian, subtract the formulas for \(D_J,D_P\)
in Lemma~\ref{lem:two-kummer}. This yields
\(d_z=2+(\eta_J-\eta)N/2\), with \(\eta_J\ge\eta\), proving the claim.

Otherwise \(z\in J_2\), since \(J_1/J_2\) is elementary abelian and
all squares lie in \(\langle z\rangle\). For \(i\ge2\) the image of
\(J_i\) in \(P\) has order at most two by upper numbering, so
\(|J_i|\le4\). The commutator induces a nondegenerate alternating form
on \(J/Z(J)\) with values in \(\langle z\rangle\). Allow \(D=1\)
in the abelian case. The inverse image \(H_0\) of a maximal totally
isotropic subspace is abelian of order \(N/D\) and contains \(z\).
The lower jump \(\tau=d_z-1\ge2\) at which \(z\) leaves the filtration
is also a jump for \(L/L^{H_0}\). Its upper number in this abelian
extension is an integer greater than one, whence
\[
       2\le 1+\frac D N\sum_{i=2}^{\tau}|H_0\cap J_i|
         \le 1+\frac{4D}{N}(d_z-2).
\]
This excludes \(D=1\) and gives the asserted lower bound.

If \(\eta=0\) then \(J_2=\langle z\rangle\). If \(\eta=1\), the upper
number of \(\tau\) in \(L/K_0\) is at most \(1+4(d_z-2)/N<2\).
Between this number and \(2\) the upper group maps isomorphically
onto a group of order two in \(P\). It is normal of order two in \(J\),
hence central. Together with \(z\) it generates \(J_2\). Finally
\(J/J_2\) is elementary abelian with no upper jump after \(1\), so it
is cyclic as a Frobenius module by Lemma~\ref{lem:two-kummer}. Its
quotient \(J/Z(J)\) is cyclic as well.
\end{proof}

\subsection{Bounding the order of inertia}

\begin{proposition}\label{prop:two-finite}
For each \(B<C\), only finitely many values of \(\delta_V\le B\) occur
in sufficiently large dimensions. In type~I with \(\delta_V\le B_0\)
one has \(m-\eta\le15\) in sufficiently large dimensions.
\end{proposition}

\begin{proof}
If \(m\) is unbounded along the sequence, pass to a subsequence on which
it tends to infinity. For each fixed \(k\), \eqref{eq:two-rank} forces
\(\rank(F^k-1\mid P)\) to tend to infinity. The coset bounds
in Lemma~\ref{he-coset} give \(z_k\to0\). Thus the entire short sum at \(2\)
vanishes in the limit, and \eqref{eq:loss} gives \(e^x\ge C\), a
contradiction. With \(N\) bounded, \eqref{eq:two-slack} also bounds \(d_z\)
in type~II. The assertion follows from \eqref{eq:two-delta} and
\(A\le B^4\). Applying the assertion at any intermediate bound
\(B<B'<C\) also proves finiteness for limits at most \(B\).

In type~I, \eqref{eq:two-rank} and the doubled rank bound of
Lemma~\ref{he-coset} give \(|z_k|\le 2^{\eta+k-m}\). Dropping the negative
quadratic terms from the loss and using \eqref{eq:sums} gives
\[
 \mathcal L/\log 2\le24\cdot2^{\eta-m},\qquad
 Z\log(C/B_0)/\log2>0.00067>24\cdot 2^{-16}.
\]
The second assertion follows from \eqref{eq:loss} by applying these
uniform bounds to any putative sequence with \(m-\eta\ge16\).
\end{proof}

\section{Exclusion of the second inertia type}\label{sec:two-exclusion}

\begin{proposition}\label{prop:two-exclusion}
Under the hypotheses of \eqref{eq:loss}, every representation of
sufficiently large dimension with \(\delta_V\le B_0\) has inertia of
type~I at \(2\).
\end{proposition}

Suppose to the contrary that we have a sequence with type~II at \(2\).
Pass to a subsequence on which \(J\) is always abelian or always
nonabelian. In the notation of Lemma~\ref{he-signs} for the restriction
of Frobenius to the positive half, \(z_k=b_k/2\), since its trace
is in \(\Q(i)\) and this half has dimension \(\dim V/2\).
We use the row of Table~\ref{tab:affine} with \(t=3.89779\)
and support radius \(15\). At \(2\) take \(w_k=2(\log 2)2^{-k/2}\)
and the signed coefficients \(v_k=w_k f(k\log2)\). Put
\[
  S=-\sum_{k=1}^{21}v_kz_k,\quad P_*=\sum_{k\ge1}w_k X_k,\quad
  Q_*=\sum_{k=1}^{21}v_k^2/w_k .
\]
The argument for \eqref{eq:loss}, keeping the actual signed terms at
\(2\), gives
\begin{equation}\label{eq:two-signed}
          Z(x-\log C)\ge \lim (t s_V+tP_*-S).
\end{equation}
Here and below the local quantities on the right are computed before
taking limits. We take subsequences as necessary, using the summability
of the \(w_k\). Since \(X_k\ge z_k^2\) by the coset trace estimate and
Cauchy--Schwarz, \(P_*\ge S^2/Q_*\).

\subsection{Abelian inertia}

Now \(J\) is elementary abelian by Lemma~\ref{lem:two-central}. Take
\(\ell=m-1-\eta\) and \(h_k\) from \eqref{eq:two-rank}, and set
\[
              j_k=1+\ell-h_k,\qquad E_k=2^{-j_k}.
\]
On the positive eigenspace of \(z\), which is \(V^J\), there are
\(N/2\) simultaneous weight spaces, each of dimension \(\dim V/N\)
by Lemma~\ref{he-weights}. Frobenius acts on their labels by an affine
permutation whose linear part is dual to its action on \(P\).
The fixed labels of \(F^k\), if any, form a translate of the kernel
of the linear part minus the identity. There are thus at most \(N E_k\),
and \(|z_k|\le E_k\). Equality forces all \(NE_k\) fixed labels to
occur, with \(F^k\) acting on their spaces by a common scalar \(+1\)
or \(-1\). Indeed the real part of each eigenvalue is in \([-1,1]\),
even before Galois averaging.

If \(|z_1|=E_1\), the square is the identity on the original fixed
spaces, whence \(z_2\ge2E_1-E_2\ge0\) since \(h_2-h_1\le1\).
If \(z_{2^a k}=-E_{2^a k}\) with \(a\ge1\), then \(z_k=0\).
On each label fixed by \(F^k\) all eigenvalues of \(F^k\) are then
primitive roots of order \(2^{a+1}\), which have Galois average zero.
As the nonzero absolute traces \(|z_k|\) are integral powers of two
by Lemma~\ref{he-signs}, we have proved
\begin{align*}
 z_1,z_2<0&\ \Longrightarrow\
                 |z_1|\le E_1/2,\quad |z_2|\le E_2/2,\\
 (z_1,z_2)\ne(0,0),\quad z_4<0
              &\ \Longrightarrow\ |z_4|\le E_4/2.
\end{align*}

Let \(L_k(b)\) denote the \(k\)-th summand of \(\mathcal L\) in
\eqref{eq:loss} with lower cutoff \(j_k+b\). The coefficients
\(v_1,v_2,v_4\) are positive. A nonnegative trace can therefore be
discarded at those indices when bounding \(S-tP_*\) from above.
Consequently
\begin{align*}
 R&=\max\{L_1(0),L_2(0),L_1(1)+L_2(1)\},\\
 R'&=\max\{R+L_4(1),L_4(0)\},\\
 S-tP_*-t s_V
   &\le R'+\sum_{\substack{1\le k\le21\\k\notin\{1,2,4\}}}
                           L_k(0)-3t(\log 2)/N .
\end{align*}
The last subtraction uses \eqref{eq:two-slack}. For \(m\ge m_0\)
the right side is at most
\((24\cdot 2^\eta-3t)(\log2)/2^{m_0}\) by \eqref{eq:sums}.
For \(1+\eta\le m<m_0\) enumerate every monic \(P_0\) of degree
\(\ell\) and constant term \(1\), including \(1\) in degree zero.
For each \(k\) compute \(h_k\) by polynomial division over \(\F_2\).
Evaluate each supremum over exponents up to \(60\), adjoining the
upper bound \(w_k |f(k\log2)|2^{-61}\) for the omitted terms.
The resulting upper bounds are as follows
(\texttt{verify\_maxima.py}).
\[
\begin{array}{c|r|r|cc}
 \eta&m_0&\# P_0&m<m_0&m\ge m_0\\ \hline
 0&15&8192&0.000101524&0.000260325\\
 1&13&1024&0.004398345&0.003072002
\end{array}
\]
Using the larger entry \(M\) in each row gives \(e^x\ge C e^{-M/Z}\)
by \eqref{eq:two-signed}. The resulting lower bounds exceed \(13.14610\)
and \(13.13815\), respectively. Thus \(\eta=1\), and
\eqref{eq:two-delta} gives \(\delta_V^4=32 A\). The only odd integer
between \(13.13815^4/32\) and \(B_0^4/32\) is \(933\). Thus \(3\) ramifies.

We detail the improvement at this prime, with the absolute coefficients
of \eqref{eq:rankgain} now denoted by \(v_{3,j}\). The first Frobenius
coset has two elements. In the absence of rank eight, the gain from
\eqref{eq:rankgain} exceeds \(0.01403\). If a rank eight element \(g\)
has an eigenvalue of order \(15\) or \(17\) in its symplectic action,
its moving space is semisimple of dimension eight by the orbit
calculation in Lemma~\ref{he-eight}. It is a sum of two
dual irreducible spaces of dimension four in the first case and
irreducible in the second. The inertia involution commutes with \(g\).
Its moving plane is stable under \(g\), so projects trivially onto
this space. The involution therefore fixes that space pointwise by
orthogonality. For \(1\le j\le13\) the two ranks in the \(j\)-th
coset are \(8,10\), giving \(|z_{3,j}|\le3/64\). For every \(j\ge1\)
the ranks are at most \(8,10\), so \(X_{3,j}\ge5/(8\cdot256)\).
Writing \(M_1=\sum_{j\ge1}w_{3,j}\) and \(U_3\) for the original upper
bound on the loss at \(3\), the improvement is at least
\[
             U_3-\frac3{64}\sum_{j=1}^{13}v_{3,j}
                    +\frac{5tM_1}{8\cdot256}>0.00967.
\]
In the remaining rank eight cases apply Lemma~\ref{he-eight}
and \eqref{eq:rankgain} with
\(X_{3,0}=5/8\) and
\((k,c_k)=(5,1/16),(6,1/16),(7,1/4),(8,1/4),(9,1/4)\),
taking the minimum of the resulting bounds. For \(k=8\) the improved
coefficient follows because the eighth power has rank at most one
in the purely unipotent case and at most two when the generalized
eigenspaces away from \(1\) have dimension two. The gain exceeds
\(0.00932\). These comparisons are implemented in
\texttt{ramified\_three}. None uses any part of \(s_V\).

Replacing the original gain at \(3\) by \(0.00932\) in the estimate
before division by \(Z\), we obtain
\[
       e^x\ge13.1457076\exp\!\left(\frac{0.00932-0.004398345}{Z}\right)
             >13.15516>B_0 .
\]
This excludes abelian inertia of type~II.

\subsection{Nonabelian inertia}

Put \(U=J/Z(J)\), \(D=2^a\), so \(\dim U=2a\). Lemma~\ref{lem:two-central}
and \eqref{eq:two-slack} give
\begin{equation}\label{eq:two-cost}
                    s_V\ge\frac{3\log2}{8D}.
\end{equation}
We shall bound \(DS\) by an absolute constant. To do so we need the
restrictions imposed by two nonzero traces at the first and second
powers of Frobenius.

Write \(H\) for the symplectic action of \(F\) on the space \(W\)
of displacement directions on the positive half, and put
\(s_k=\rank(H^k-1)\). The space \(U\) is an \(H\)-stable symplectic
subquotient of \(W\). Indeed the image of \(J\) in the directions of
the Pauli operators on the negative half is a subspace of \(W\), the
two halves have the same symplectic action, and the alternating pairing
of directions records the commutator. Dividing this subspace by its
radical thus gives \(U\).

Decompose \(W=W_1\perp W_*\) and \(U=U_1\perp U_*\) into the generalized
eigenspaces at \(1\) and the remaining primary components. These
decompositions are orthogonal since only inverse eigenvalues pair,
and pass to the indicated subquotient by polynomial projection. Write
\[
             \lambda=\dim U_1,\qquad
             \dim W_*=2a-\lambda+2e,\qquad e\ge0.
\]
If \(\lambda>0\) it is even, and \(U_1\) has a single Jordan block by
cyclicity. Put \(N_1=H-1\) on \(W_1\) and \(r_i=\rank N_1^i\).

\begin{lemma}\label{lem:two-parity}
If \(\lambda>0\) and \(z_1z_2\ne0\), then \(r_1\ge\lambda+2\) and
\(r_2\ge\lambda\).
\end{lemma}

\begin{proof}
The square trace identity of Lemma~\ref{he-signs} implies that \(s_1\)
is even and
\(\langle v,N_1 v\rangle=0\) on \(\ker N_1^2\).
Thus \(r_1\) is even, and
\(\langle v,N_1 w\rangle\) on \(\ker N_1^2\) is alternating.
Its radical is
\(\ker N_1+N_1\ker N_1^3\). Indeed
\(N_1^*=H^{-1}N_1\), so the condition on \(w\) is
\(N_1w\in\operatorname{im}N_1^2\) with \(N_1^2w=0\).
By counting Jordan blocks, the dimension modulo this radical is the
number of blocks of size two, namely \(r_1-2r_2+r_3\).
This gives even \(r_3\). Also \(r_2\) is even, being the rank of
\(\langle N_1v,N_1w\rangle\) on \(W_1\).

For \(\lambda\ge4\), the subquotient gives \(r_3\ge\lambda-3\), hence
\(r_3\ge\lambda-2>0\). Nilpotence gives \(r_2>r_3\), so \(r_2\ge\lambda\).
If \(\lambda=2\) and \(r_2=0\), then \(\langle v,N_1v\rangle=0\)
on all of \(W_1\) and therefore on \(U_1\). This contradicts the single
block of size two, where a cyclic vector and its image under \(N_1\)
form a basis and pair nontrivially. In both cases \(r_1>r_2\), and
evenness gives the claim.
\end{proof}

Set \(a_k=D|z_k|\). Cyclicity of \(U\) implies \(s_k\ge2a-k\).
By Lemma~\ref{he-signs} applied on the positive half we have
\[
 a_k\le 2^{a-1-\lceil s_k/2\rceil}\le 2^{\lfloor k/2\rfloor-1}.
\]
For any odd prime \(p\), \(z_{pk}\) vanishes exactly when \(z_k\)
vanishes. Otherwise \(z_{pk}/z_k=\pm2^{(s_k-s_{pk})/2}\) with sign
fixed by the requirement that this ratio be \(1\) modulo \(p\).

On \(W_*\) raising \(H\) to a power of two introduces no fixed
vectors. By cyclicity the kernels on \(U_*\) of \(H^2+H+1\) and
\((H^2+H+1)^2\) have dimensions at most \(2\) and \(4\).
On \(W_*\) the respective dimensions increase by at most \(2e\),
since a polynomial in \(H\) has at least the rank of its action on
the subquotient. The ranks on \(W_1\) are unchanged on passing from
\(H^k-1\) to \(H^{3k}-1\). Consequently
\[
             s_1-s_3\le 2+2e,\qquad s_2-s_6\le4+2e .
\]
For \(e=0\) the kernel on \(W_*\) for the fifth cyclotomic polynomial
has dimension zero or four, by its irreducibility over \(\F_2\) and
cyclicity. Thus, when \(e=0\),
\[
      z_3\in\{z_1,-2z_1\},\qquad z_5\in\{z_1,-4z_1\}.
\]
Since \(v_1,\ldots,v_6>0\) and \(v_1>2v_3+4v_5\), this gives
\[
  -D(v_1z_1+v_3z_3+v_5z_5)\le a_1 O,\qquad O=v_1+v_3+v_5.
\]
For \(z_1>0\) the left side is already nonpositive. For \(s_1>s_3\)
we may omit \(v_3\) from \(O\).

Suppose \(z_1\ne0\). Since the ranks of \(H-1,H^4-1\) on \(U_1\)
are at least \(\lambda-1,\lambda-4\), respectively,
\(a_1\le2^{-1-e}\) and \(a_4\le2^{1-e}\). When \(z_2\ne0\) we have
\(s_2\ge2a+2e\), by Lemma~\ref{lem:two-parity} for \(\lambda>0\)
and from \(W_*\) alone otherwise. Thus \(a_2\le2^{-1-e}\) and
\(a_6\le 2^{2+e}a_2\le2\), also valid when \(z_2=0\). For
\(\lambda>0\) and \(z_2\ne0\) the parity lemma improves \(a_1\)
to at most \(2^{-2-e}\). For \(\lambda=0\) we have \(a_4\le1/2\).
If \(s_1=s_3\), there are no eigenvalues of order three, so \(s_2=s_6\)
and \(a_6=a_2\).

Let \(T_*=\sum_{k=7}^{21}|v_k|2^{\lfloor k/2\rfloor-1}<0.041056\).
These estimates give the following exhaustive bounds on \(DS\).
After the first row take \(z_1\ne0\), after the second take \(e=0\),
and after the third take \(z_2\ne0\).
\[
\begin{array}{l|l|c}
 \text{Condition}&\text{Upper bound}&\text{Rounded up}\\\hline
 z_1=0 & \sum_{2\mid k,\ 1\le k\le21}|v_k|2^{k/2-1}&0.972812\\
 e\ge1 &(v_1+v_2)/4+v_3+v_4+2v_5+2v_6+T_*&1.052602\\
 z_2=0 &O/2+2v_4+T_*&1.001003\\
 \lambda>0 &O/4+v_2/2+2v_4+2v_6+T_*&1.001222\\
 \lambda=0,\ s_1>s_3 &(v_1+v_2+v_4+v_5)/2+2v_6+T_*&0.943983\\
 \lambda=0,\ s_1=s_3 &\frac12\sum_{k=1}^6v_k+T_*&1.068440
\end{array}
\]
The first row uses the vanishing of all odd powers when \(z_1=0\).
The signs, the coefficient comparisons, these six bounds and
\(Q_*<1.64555\) are checked by \texttt{verify\_last\_jump.py}.

With \(K_*=1.069\) we now have \(DS\le K_*\). By \eqref{eq:two-cost},
\(t s_V\ge (3t\log2/(8K_*))S\), also for negative \(S\).
Completing the square yields
\[
 t s_V+tP_*-S
 \ \ge\ \frac{tS^2}{Q_*}-\left(1-\frac{3t\log2}{8K_*}\right)S
 \ \ge\ -\frac{Q_*}{4t}\left(1-\frac{3t\log2}{8K_*}\right)^2
 \ > -0.000288053 .
\]
It follows from \eqref{eq:two-signed} that \(e^x>13.14604>B_0\).
This proves Proposition~\ref{prop:two-exclusion}.

We are left with the exact formula
\begin{equation}\label{eq:two-first}
        \delta_V^4=A\,2^{4+\eta-4/2^m},\qquad
        0\le m-\eta\le15,\qquad \eta\in\{0,1\}.
\end{equation}
In particular the parameters can be fixed on a subsequence, and the
root conductor is then constant. Every further necessary condition
proved for such subsequences applies to each term of sufficiently
large dimension, since otherwise one could extract a violating
subsequence with fixed parameters.
\section{Power traces and the lower endpoint}\label{fi:section}

We now work with a sequence in the remaining case with
$\delta_V\le B_0=13.145707$. Thus the auxiliary
permutation representation is $\Phi=\C[E]$, all inertia groups are of
type I, and $x_\Phi=3x_V/2$ holds exactly. Passing to a subsequence we
may fix $m,\eta,A$ and hence the root conductor $\delta=\exp x$, where
\begin{equation}\label{fi:shape}
 \delta^4=A\,2^{4+\eta-4/2^m},\qquad
 0\le m-\eta\le15,\quad \eta\in\{0,1\}.
\end{equation}
Here $A$ is the product of the ramified odd primes and $2^m$ is the
order of inertia at $2$. Local estimates below hold in each finite
dimension. We apply the explicit formula to subsequential limits, as
in \eqref{eq:win-affine}. In particular, any split into finitely many
cases can be made before taking limits.

\subsection{The information in a Frobenius coset}

Fix $p$, let $I$ be inertia, $N=|I|$, and choose a Frobenius lift $g$
minimizing $s(g)=\rank(A_g-1)$ in $gI$, where $A_g$ acts on $E$.
Write $r=s(g)$ locally. Put $F(u)=2^{-s(u)}$ and let $T(u)$ be the
Galois average of $\tr(u\mid V)/\dim V$. By the displacement model,
in coordinates adapted to any symplectic basis the matrices of $V$
are defined over $\Q(i)$, so $T$ is the real part of the normalized
trace. We use
\[
 x_j=\frac1N\sum_{u\in I}F(g^ju),\qquad
 z_j=\frac1N\sum_{u\in I}T(g^ju),\qquad
 X(N)=\frac{1+3/N}{4},\quad Z(N)=\frac{1+1/N}{2}.
\]
In particular $x_0=X(N)$ and $z_0=Z(N)$. Let $h$ be the concave
polygon through $(0,0)$ and $(4^{-a},2^{-a})$ for integers $a\ge0$.
Recall that $|T(u)|\le 2^{-\lceil s(u)/2\rceil}$,
$|z_j|\le h(x_j)$, and $x_j=\sum_{d\mid j}y_d$ with $y_d\ge0$
from cycles on the inertia orbits. Write
\[
 w_j=2\log p\,p^{-j/2},\quad M_d=\sum_{d\mid j}w_j
       =\frac{2\log p}{p^{d/2}-1},\qquad
 C_p=-\sum_{j\ge1} v_jz_j-t\sum_{j\ge1}w_jx_j .
\]
The signed weights are $v_j=w_j f(j\log p)$ for a single test
function. We also use a twisted pair below. With $Z_t=1+3t/2$, a
decrease of $D$ in an upper bound on $C_p$ increases the lower bound
on $x$ by $D/Z_t$. The usual bound is
\begin{equation}\label{fi:default}
 C_p^0=M_1 J_t\left(\max_{d\ge1}M_d^{-1}\sum_{d\mid j}|v_j|\right),
 \qquad J_t(u)=\sup_{a\in\Z_{\ge0}}(u2^{-a}-t4^{-a}).
\end{equation}
The supremum includes the limiting value zero.

\paragraph{The ranks of powers.}
All $A_{g^ju}$ for $u\in I$ have the characteristic polynomial of
$A_g^j$. Indeed, successively taking inertia invariants on the
quotients gives a $g$-stable filtration of $E$ on whose graded pieces
$I$ acts trivially. Each nonzero quotient has a nonzero fixed vector
by orbit counting for a $2$-group.
Group the eigenvalues different from $1$ under squaring and inversion.
Record their orders in a multiset $\mathcal D$, counting each joint
orbit with its algebraic multiplicity. For the orbit of a primitive
$d$th root, the size is $D(d)=2\min\{a\ge1:2^a\equiv\pm1\bmod d\}$.
Indeed, inversion either swaps two Frobenius orbits or acts halfway
round a single orbit. Thus for $r\le10$ the full list is
\[
\begin{array}{c|rrrrrrrrr}
d&3&5&7&9&11&15&17&31&33\\\hline
D(d)&2&4&6&6&10&8&8&10&10 .
\end{array}
\]
Denote the multiplicities by $n_d$ and put $b=\sum_d n_dD(d)$.
Every element of the first and second cosets has rank at least $b$.
If $r\le R$ and $a=2^{v_2(j)}$, then
\begin{equation}\label{fi:power}
 s(g^j)\le U_j=(R-b+1-a)_+
       +\sum_d D(d)(n_d-a\mathbf1_{d\mid j})_+,\qquad
 x_j\ge X(N)2^{-U_j}.
\end{equation}
Here and below $u_+=\max(u,0)$. A Jordan block of length $l$ at a root
killed by the power contributes rank $(l-a)_+$. Merging blocks of the
same order only increases the bound. On the primary space for $1$,
sum the contributions using $\sum(l-1)\le R-b$. The last inequality
follows by averaging $F(g^ju)\ge F(g^j)F(u)$. For even $j$ one may
round $U_j$ down to an even integer. In fact for $D=A_g^{j/2}-1$,
$D^2$ has the rank of $D^*D=A_g^{-j/2}D^2$, which represents an
alternating form. We will also use that on the primary space for
$1$, positive even rank drops by at least two on squaring. A drop of
one would contradict this parity, and a nontrivial unipotent block
always gives a drop.

Let $\Theta$ act on $I$ by conjugation by $g$, let
$P_j(T)=1+\cdots+T^{j-1}$, and put $q_j=|\ker P_j(\Theta)|$.
Then
\begin{equation}\label{fi:ratio}
 x_j\ \ge\ X(q_j)\,\frac1N\sum_{u\in I} F((gu)^j).
\end{equation}
Indeed, the powers are uniform on $g^j P_j(\Theta)I$ in additive
notation for $I$. Translation to any other coset of this image
loses at most a factor of four in $F$. If $q_j=1$ the powers are
uniform on the entire coset, also for averaging $T$.

We spell out the ratios $x_j\ge L_j x_1$ that we use for $r\le10$.
For $N\ge4$, write $R_I$ for the sum of the movement planes of
nonidentity inertia elements. Recall that $R_I$ is totally isotropic
and $I\simeq R_I/\ell$ equivariantly for a common fixed line $\ell$.
For $N\le2$ we have $\Theta=1$. A single irreducible nondegenerate
primary summand has zero intersection with $R_I$, and the projection
of $R_I$ to it is zero, since the projection is a polynomial in $A_g$.
Raising to the $j$th power gains at least $D(j)$ fixed dimensions
when $j\in\mathcal D$.
\begin{itemize}
\item A single occurrence of $5$ gives $L_5=16$. For $b\le8$,
an occurrence of $9$ gives $L_9=64$. In the latter case an
additional order $3$ summand, if present, is also irreducible
and nondegenerate. Thus $q_j=1$ in both cases. Likewise $17$ gives
$L_{17}=256$.
\item For $7$ with $b\le8$, the two dual irreducibles of dimension
three can contribute at most three dimensions to $R_I$. Thus
$q_7\le8$ and $L_7=22$ suffices, or $64$ if $N<8$.
\item When $\mathcal D=\{15\}$ the two dual irreducibles have
dimension four. The same argument gives $q_{15}=1$ or $16$, hence
$L_{15}=256$ or $76$, respectively. For $N<16$ only the first
case occurs.
\end{itemize}

\subsection{A block with cyclic action}\label{fi:cyclic}
Suppose that a nondegenerate summand $Q$ has dimension $2d$, and the
action on it has order $h_0=q\pm1$, $q=2^d$, with all eigenvalues
primitive of that order. We use $(q,h_0)=(16,15),(16,17),(32,31)$
or $(32,33)$. The orthogonal decomposition gives $g=S\otimes H$,
since $g$ preserves each full matrix algebra generated by the
corresponding displacements. We may take $S^{h_0}=1$. Indeed, this
power is scalar times a displacement whose direction is fixed and
hence zero, and we may adjust the scalar. For $h_0\nmid j$, only the
identity displacement contributes to the trace of conjugation by
$S^j$, so $|\tr S^j|^2=1$. The multiplicities $n_i$ of the $h_0$th
roots satisfy
\[
 \sum n_i=q,\qquad \sum n_i^2=(q^2+h_0-1)/h_0.
\]
Thus in the two cases $h_0=q+1,q-1$, respectively, one root is
missing or one is repeated twice, and the others occur once.
Normalize the exceptional root to $1$. The ordinary trace of $S^j$
for $h_0\nmid j$ is then $-1$ or $+1$, respectively. Partial trace
over the first factor shows that $H$ is defined over $\Q(i)$. Both
factors have finite order. When the action on $Q^\perp$ is trivial,
$H=\zeta D_v$ with $\zeta^4=1$ and $D_v$ a self-adjoint displacement.

Call the action \emph{pure of order $h_0$} if it has this block and
is trivial on its complement. For $h_0=q+1$ the block is irreducible
and $R_I\subset Q^\perp$. Thus inertia acts only on the second
factor. In fact its elements fix all directions of $Q$, and a
negative sign on any corresponding displacement would force trace
zero. In the pure case $\Theta=1$ by faithfulness on inertia, and
\begin{equation}\label{fi:pure}
 \begin{aligned}
 x_j&=X(N)\big(q^{-2}+(1-q^{-2})\mathbf1_{h_0\mid j}\big),\\
 z_j&=Z(N)\,\beta_j\,\tr(S^j)/q ,
 \end{aligned}
\end{equation}
where $\beta_j$ are cosine moments of the Galois averaged spectral
probability measure of $H$ on the inertia invariants. For
$a_j=v_j\tr(S^j)/q$, put $P=-a_1-\sum_{j\ge2}j^2(a_j)_+$. Since
$1-\cos(j\theta)\le j^2(1-\cos\theta)$, we have
\begin{equation}\label{fi:phase}
 C_p\le -\frac{tX(N)}{q^2}\big[M_1+(q^2-1)M_{h_0}\big]
      -Z(N)\left[\sum_j a_j+P(1-\beta_1)\right].
\end{equation}
When $P>0$ the final correction inside the brackets may be omitted.

For the pure block of order $31$ at $2$, the short sums will have
$j<31$. Since $\Theta^{31}=1$, for such $j$ the summand
$(\Theta^j-1)I$ complements $I^\Theta$ and can be removed from the
coset average by conjugation. An element of $I^\Theta$ acts trivially
on $Q$ since a nonzero movement there would have dimension at least
five. Thus \eqref{fi:pure} applies for these $j$ with $N'=|I^\Theta|$
in place of $N$ and the positive trace sign. Use $x_j\ge x_1$ for
the long sum. A Galois orbit of roots of unity other than $\{-1\}$
has first moment at least $-1/2$. Hence, when $v_1>0$,
\begin{equation}\label{fi:split}
 C_2\le -tM_1 X(N')/1024-\frac{Z(N')}{32}
 \min\left\{\sum_j(-1)^j v_j,\ -v_1/2-\sum_{j\ge2}|v_j|\right\}.
\end{equation}
It suffices to test the two endpoints $0,1$ for $1/N'$.

For a coset with $15\in\mathcal D$, either $z_1=0$ or
$z_2\ge-1/32$. Otherwise some $u\in g^2I$ has $T(u)<-1/32$,
so its rank is at most eight and its action is pure of order $15$.
In the above tensor decomposition the residual operator must be
$-1$, by its real trace. Hence $u^{15}=-1$ on $V$, so $g^{30}=-1$
on $V^I$. All eigenvalues there have order divisible by four, giving
$z_1=0$ by Galois averaging.

\subsection{The estimates at 2, 3 and 5}\label{fi:local}
Use the autocorrelation \eqref{eq:win-autocorr} with radius $16$,
$t=5.30645$, and the single row
\[
 \begin{gathered}
 (1000000,-1194496,648769,-94671,-19619,-8828,\\
 \hfill -5160,-3409,-2494,-1847,-1435).
 \end{gathered}
\]
The following are upper bounds for $C_p$, rounded up. At $3$ and
$5$ the last column excludes the pure action of order $17$.
At $2$ it assumes $N=1$ and excludes both the pure action of order
$33$ and the \emph{mixed case} defined by $\mathcal D=\{17\}$,
$r=9$ or $10$, and $T(g^2)<-1/32$.
\begin{equation}\label{fi:costtable}
\begin{array}{c|rrr}
p&\text{all cases}& N>1 &\text{with exclusions}\\\hline
2&0.049690328046&0.046210786&0.046319\\
3&0.049459709110&0.044999457175&0.040883148782\\
5&0.034099731058&0.032324625931&0.030666497007
\end{array}
\end{equation}
We give the details of the finite verification, both to justify the
precision and to record the stronger dependence on $m$ needed later.

\paragraph{Checking coefficient rows.}
Set $n=\max(12,\lfloor 16/\log p\rfloor)$ and pad $v_j$ with zeros.
Write
\[
 S_l(u,b)=\sup_{a\in\Z,\ a\ge l}(u2^{-a}-b4^{-a}).
\]
For nonnegative vectors $b_j,c_j$ use either lower bounds $x_j\ge u_j$
or a ratio $x_k\ge L_kx_1$ with $c_j=0$ for $j\ne k$. Test
\begin{equation}\label{fi:dual}
 \sum_{\substack{j\le n\\ d\mid j}}(b_j+c_j)
 -\mathbf1_{d=1}L_k c_k\le tM_d \qquad(1\le d\le n).
\end{equation}
Omit the subtracted term for lower bounds. Then
\[
 C_p\le\sum_{j=1}^n S_{l_j}(|v_j|,b_j)-\sum_{j=1}^n c_j u_j,
\]
where the final sum is omitted for a ratio. Indeed, multiply
\eqref{fi:dual} by $y_d$, sum and apply the corresponding bound on
$x_j$. The remaining maximization uses $|z_j|\le h(x_j)$.
Normally $l_j=0$. If $|z_j|\le2^{-l_j}$, truncating the polygon at
that height suffices. For $v_j>0$ even $z_j\ge-2^{-l_j}$ suffices.
Here $v_1,v_2>0$ are checked. The entries in
\texttt{powers.json} have denominator $10^{11}$, the first vector is
dense starting at $1$, the second sparse. Increasing a ratio from $L$
to $L'$ permits increasing $b_1$ by $(L'-L)c_k$. For all these bounds
the program tests $a\le24$ and uses $u2^{-25}$ for the tail.

\paragraph{Case divisions for the rows.}
The following rules give the computation in \texttt{powers.py}
and its refinements in \texttt{finish.py} and \texttt{local\_two.py}.
\begin{enumerate}
\item At $3,5$, if $r\ge9$ or $z_1=0$, use $l_1=5$ and $c=0$.
Otherwise $b\le r\le8$. For order $15$ use $l_2=5$ and $c=0$,
for $17$ use \eqref{fi:phase} with $P>0$. Enumerate the remaining
multisets of mass $b\le8$ by \eqref{fi:power} with $R=8$ and
$X(N)\ge5/8$.
\item At $2$, if $r\ge11$ or $z_1=0$, use $l_1=6$ and $c=0$.
In particular this applies for $m\ge8$, since $r\ge2(m-1-\eta)$.
Otherwise $r\le10$. For $b=10$ use \eqref{fi:split} for $31$,
\eqref{fi:phase} for $33$, and the ratio $L_{17}$ with $l_2=5$
for $\{3,17\}$. The latter two cases require $\Theta=1$ by the
irreducible summand argument. For $N>1$ use $L_5$ if $5$ occurs
exactly once. For the remaining $b=10$ cases use \eqref{fi:power}
with $R=10$, $l_1=l_2=5$.
\item At $2$ for $b\le8$, use the ratios for a single $5$, or for
$7,9$ when present. For $N=1$ the weaker $L_7=16$ suffices.
For $15$ use $L_{15}=256$ and $l_2=5$ if $q_{15}=1$, increasing
the supplied ratio from $70$. The case $q_{15}=16$ is treated below.
For $17$ use the estimates below. The remaining multisets are empty,
contain only $3$'s, or are $\{5,5\}$. Use \eqref{fi:power} with
$R=8$ for $r\le8$ and $R=10$, $l_1=5$ for $9\le r\le10$.
\end{enumerate}
At $2$ the rank rows for $N=1$ may use the weaker $X(N)\ge1/4$.
For $N>1$ use the actual $X(N)$, round down the even power ranks as
above, and apply the refinement for five occurrences of $3$ below.
If $m>1+\eta$, rows requiring $\Theta=1$ are omitted by the bound
$\dim\ker(\Theta-1)\le1+\eta$.

\paragraph{Order $17$ at $2$.}
For $r=8$ use \eqref{fi:phase} with $P>0$ when $N>1$.
For $N=1$ it is enough to replace the bracket by $-\sum |a_j|$.
Suppose next that $r=9,10$. For $N=1$, if $z_2\ge-1/32$ use
$L_{17}=256$, $l_2=5$. Otherwise, and also for general $N$, the
action on the complement of the order $17$ block is unipotent
of rank at most two, so its square is trivial by the parity
observation following \eqref{fi:power}. Thus $\Theta^2=1$ and
the odd powers are uniform on their cosets. Inertia acts on the
second factor alone. The residual factors of all $gu$, $u\in I$,
have order a power of two, since their symplectic actions are
unipotent and the kernel consists of fourth roots times displacements.
Odd powers preserve their real traces by Galois conjugation, as well
as their symplectic ranks. Consequently for odd $j$
\[
 x_j=(1+255\mathbf1_{17\mid j})x_1,\qquad
 z_j=(1-17\mathbf1_{17\mid j})z_1.
\]
For $2k$ the values of $x_{2k},z_{2k}$ are given by
\eqref{fi:pure} with the lift $g^2$ and exponent $k$. In particular
for any short sum ending before $j=34$, put
\[
 A_o=t\big[M_1-M_2+255(M_{17}-M_{34})\big],\qquad
 D_o=\sum_{j\ {\rm odd}} v_j(1-17\mathbf1_{17\mid j}).
\]
For $N=1$ the bound used, also at radius $21$, is
\begin{equation}\label{fi:mixed}
 S_5\left(\sum_{j\ {\rm odd}}|v_j|(1+15\mathbf1_{17\mid j}),A_o\right)
 +\frac1{16}\sum_{j\ {\rm even}}|v_j|
 -\frac{t}{256}(M_2+255M_{34}).
\end{equation}
For $N>1$ at radius $16$ use the sharper expression
\[
 S_5(D_o,A_o)+\frac{Z(N)}{16}\sum_{j\ {\rm even}} v_j
               -\frac{tX(N)}{256}(M_2+255M_{34}).
\]
Indeed $D_o>0$ and $v_2>\sum_{k=2}^{11}k^2(-v_{2k})_+$ are
verified, so the latter sum follows by the cosine argument. For the
odd sum take $a=\lceil s(gu)/2\rceil$ elementwise, using
$F(gu)\ge4^{-a}$. If $m>1+\eta$ replace $S_5$ by $(S_5+S_6)/2$.
In that case $\Theta\ne1$, so at least half the squares $(gu)^2$
act on the complement by a nonidentity inertia action of rank two.
The corresponding rank before squaring is at least three there.

\paragraph{Order $15$ acting on inertia.}
For $q_{15}=16$ write $I=I_{15}\oplus I_0$ according to the
order $15$ and unipotent parts of $\Theta$. Here $N_0=|I_0|=N/16$.
Put $X_0=X(N_0)$, $Z_0=Z(N_0)$. The movement planes for $I_0$
lie in the complement of the order $15$ block, by $I\simeq R_I/\ell$.
For $15\nmid j$ the action of $\Theta^j-1$ on $I_{15}$ is invertible,
so conjugation removes this part from the coset average.
Writing $g=S\otimes H$ as above we have $H^2=\zeta D_v$ with
$\zeta^4=1$. Thus $x_2=X_0/256$ and all even $x_j$ are at least
this large. For $2k\le22$, $z_{2k}$ is $1/16$ times the real trace
of $(\zeta D_v)^k$ on the $I_0$-invariants in the second factor,
divided by the full dimension of that factor. If $\zeta$ is imaginary,
$z_2=0$ and $z_4=-Z_0/16$. Otherwise $z_4=Z_0/16$ and
$z_2\ge-(1-1/N_0)/32$. Indeed a nontrivial displacement has zero
trace, and its product with nonidentity inertia has absolute
normalized trace at most $1/2$. For $v=0$, $\zeta=-1$ would imply
$z_1=0$, already treated. Since $v_2,v_4>0$, the even contribution
to $C_2$ is at most
\[
 \max\left\{\frac{v_2(1-1/N_0)}{32}-\frac{v_4 Z_0}{16},
                    \frac{v_4Z_0}{16}\right\}
 +\frac{Z_0}{16}\sum_{k=3}^{11}|v_{2k}|-\frac{tM_2 X_0}{256}.
\]
For $j$ odd with $15\nmid j$, the power map is uniform and preserves
the ranks of all $gu$. The odd multiples of $15$ have $x_j\ge x_{15}
\ge76x_1$. The odd contribution is therefore bounded by
\[
 S_4\left(\sum_{\substack{j\ {\rm odd}\\j\ne15}}|v_j|,
        t\big[M_1-M_2+75(M_{15}-M_{30})\big]\right)+|v_{15}|.
\]

\paragraph{Five occurrences of $3$.}
Suppose $b=10$, $\mathcal D=\{3,3,3,3,3\}$ and $m\ge5$.
The intersection of $R_I$ with the ten dimensional primary summand
$Q$ has even dimension at most five, hence at most four. The rest
of $I$ is fixed by $\Theta$, so $m\le5+\eta$, and $R_I\cap Q\ne0$.
In this case
\begin{equation}\label{fi:twelve}
 x_{12}\ge X(N)/4+9/(16N).
\end{equation}
To see this let $D=A_g^3-1$, so $D^5=0$. If $D^4=0$ then
$x_{12}=X(N)$. Otherwise each of the two conjugate primitive
cube roots has a single Jordan block of length five. The plane
$P=\operatorname{im}D^4$ is the unique simple submodule in $Q$,
so $P\subset R_I$. Each of its three nonzero vectors $y$ gives an
inertia element $u$ with movement plane $\ell+\F_2 y$. Since
$\ker D^4=P^\perp$, we have
$A_g^{12}A_u-1=D^4+(A_u-1)$. Its image lies in $P+\ell$, and both
summands represent alternating forms, the first because
$(D^*)^2D^2=A_g^{-6}D^4=D^4$, the second by the type I description.
Its rank is thus at most two. In the average giving $X(N)/4$ the
three terms improve from $1/16$ to at least $1/4$, proving
\eqref{fi:twelve}.

\paragraph{Numerical consequences.}
The largest certified upper bounds at $2$ for $m=1$, for
$(m,\eta)=(2,1)$, and for all other $m\ge1$ are respectively less
than $0.046210786$, $0.045453400$ and $0.04176909$.
These computations give \eqref{fi:costtable}. With the original
costs \eqref{fi:default}, the radius $16$ lower bound is
$13.03919069555\ldots$. Replacing the three costs by their
computed bounds before rounding gives
\begin{equation}\label{fi:base}
 \delta>13.0636387534873588.
\end{equation}
The upper bound used here at $2$ lies between $0.04969032804528$
and $0.04969032804529$. The corresponding improvements in the
numerator if $3$ or $5$ ramifies are greater than
$0.00446025193488$ and $0.00177510512771$, respectively.
Thus if $\delta^4\le29167$, both $2$ and $3$ are unramified,
and the exclusions column forces the pure or mixed case at $2$
and the pure action of order $17$ at $3,5$. Indeed the total
available improvement is less than
\[
 Z_t\log(29167^{1/4}/13.06363875)<0.003276.
\]
If $5$ ramifies, we also have $\delta>13.06622719$.

\subsection{A quadratic twist and the rank at seven}

To finish the lower bound we use the analytic hypotheses for
$\widehat V\otimes\chi_{-3}$ as well. We assume
$\delta^4\le29167$ throughout this subsection. The ramification
information just obtained gives $\delta^4=A$. Trial division in
\eqref{fi:base}, imposing squarefreeness, $(A,6)=1$, and
$A>29147$ if $5\mid A$, leaves
\[
 29129,\ 29131,\ 29137,\ 29141,\ 29143,\ 29147,\ 29149,\ 29153,\
 29159,\ 29165,\ 29167.
\]
In particular $5$ is unramified except for $29165$.

Use radius $21$. For each test in \texttt{longer.py} define the short
functions of Lemma~\ref{lem:win-twist} by summing the first two
autocorrelations for $f$ and using the last for $g$, with all three
normalized together. Here $g$ denotes the test function.
At $3$ the twist has no inertia invariants, and the logarithmic
conductor term for the twist is $x+\log3$. Thus in \eqref{eq:win-affine}
we use
\[
 N_*=N(f+g)-g(0)\log3,\quad H=R(f-g),\quad
 v_j=w_j\big[f(j\log p)+\chi_{-3}(p^j)g(j\log p)\big].
\]
The computations use \eqref{fi:phase} with $P>0$ for the specified
pure blocks and \eqref{fi:mixed} for the alternative at $2$.
Other primes use \eqref{fi:default} except where indicated.

Here are two ways of refining \eqref{fi:default}. Put $V_j=|v_j|$,
$V_*=\sum V_j$, $\alpha=tM_1/V_*$ and
$R_d=tM_d-\alpha\sum_{d\mid j}V_j$. When $R_d\ge0$ for $d\ge2$,
put $J=J_\alpha(1)$. Then $C_p^0=V_*J$ and
\begin{equation}\label{fi:rankcost}
\begin{aligned}
 C_p^0-C_p
 &\ge \sum_j V_j\big(J-|z_j|+\alpha x_j\big)
                  +\sum_{d\ge2}R_d y_d\\
 &\ge \frac{V_1}{N}\sum_{u\in gI}
 \big(J-2^{-\lceil s(u)/2\rceil}+\alpha 2^{-s(u)}\big)
                  +\sum_{d\ge2}R_d y_d .
\end{aligned}
\end{equation}
Here $gI$ means the first Frobenius coset. This follows by expanding
the cycle sums and using the trace bound. All terms on the right are
nonnegative. Alternatively, if $x_1=d_0^2$ with $d_0=2^{-a}$ for
an integer $a\ge1$, the supporting line of $h$ of slope $1/(3d_0)$
at $d_0^2$ gives
\begin{equation}\label{fi:fixed}
 C_p\le d_0 V_* -t M_1 d_0^2
 \quad\text{if}\quad
 \frac1{3d_0}\sum_{k\mid j}V_j\le t M_k\quad(k\ge2),
\end{equation}
because the additional terms in $x_j-x_1$ come from cycles of
length at least two.

For unramified $5$ the following strict lower bounds for $\delta$
result. The last two rows use \eqref{fi:fixed} with the indicated
rank at unramified $7$.
\begin{equation}\label{fi:long}
\begin{array}{c|c|c|c|c}
 \text{rows in \texttt{longer.py}}&t&\text{at }2&\text{rank at }7&
 \text{lower bound}\\\hline
 \texttt{ROWS}&5.3055728&\text{pure}&\text{any}&13.06443843\\
 \texttt{ROWS}&5.3055728&\text{mixed}&\text{any}&13.06709719\\
 \texttt{EXTRA[8]}&6.9100359&\text{pure}&8&13.06762560\\
 \texttt{EXTRA[10]}&4.4259695&\text{pure}&10&13.06707458
\end{array}
\end{equation}
All sign and supporting line tests are redone for each row.
For clarity, the sum through $\lfloor e^{21}\rfloor=1318815734$ is
bounded as follows. Below $2^{16}$ use every prime and power in the
support. Above it only first powers enter the short sums. Sieve odd
integers by the primes below $2^{16}$, starting at the square of the
sieving prime or the first odd multiple in the segment, whichever is
larger. In $[2^e,2^{e+1})$ use bins of length $2^{e-12}$, truncating
at the upper limit, and count primes in each nonzero residue class
modulo $3$. There are $66124777$ primes altogether, including $6542$
in the prefix, and $57387$ nonempty bins in the remainder. For a bin
with odd endpoints $l,h'$ let $z$ and $\rho$ be the midpoint and
half length of $[\log l,\log h']$. For $U=f\pm g$ use
\[
 |U(\log p)|\le |U(z)|+\rho|U'(z)|+\rho^2\|U''\|_\infty/2.
\]
For the expansion in \eqref{eq:win-autocorr}, with $B=21$ and
$\omega_j=2\pi j/B$, one can bound the final norm on $[0,B]$ by
$\sum_j(|A_j|(2\omega_j/B+\omega_j^2)+|B_j|\omega_j^2)$, using the
coefficients of $U$. Apply this bound on $|U|$ as the argument of
$J_{t/(1-1/\sqrt{h'})}$ and multiply by $2\log(h')/\sqrt l$.
This bounds \eqref{fi:default} for each prime of that class.
The error bounds for the integrals are those of
Section~\ref{sec:win-arb}.

\paragraph{Ramification detected by powers.}
At a ramified odd prime write $I=\{1,u\}$. Let $G$ and $U$ be the
actions of a Frobenius lift and of $u$ on $E$. They commute.
Suppose $G$ has rank $2a$ in the sense that $\rank(G-1)=2a$,
and put $X=2^{-2a}$. Split into the primary space for $1$ and its
orthogonal complement. If $G$ is nontrivial on the former, its
positive even rank there drops by at least two on squaring, and
$x_2\ge (5/8)4X$ by subadditivity of rank. Otherwise, if $U$ acts
nontrivially on the complement, its whole movement plane must lie
there since that summand has no $G$-stable line. On this plane $G$
has order three and $U$ acts trivially, giving $x_3\ge4X$.
The remaining possibility is that $U$ acts only on the primary
space for $1$ where $G$ is trivial. Then the ranks for $G^j$ and
$G^jU$ differ by two for every $j$.
In particular, if both first ranks are $10$, the last possibility
is excluded, $x_1=1/1024$, and \eqref{fi:rankcost} gives at least
\begin{equation}\label{fi:ramgain}
 \min\{3R_2/2048,\ 3R_3/1024\}
\end{equation}
from cycles alone, since $y_j=x_j-x_1$ for $j=2,3$.

\begin{proposition}\label{fi:floor}
In the remaining case $\delta^4\ge29167$. If equality holds, $2,3,5$
are unramified. The actions at $3,5$ are pure of order $17$, and the
action at $2$ is pure of order $33$ or in the mixed case specified
above \eqref{fi:costtable}.
\end{proposition}

\begin{proof}
For a lower bound $b_0$ and target $A$ let
$\varepsilon=Z_t\log(A^{1/4}/b_0)$ be the maximum available decrease
in the cost. In using \eqref{fi:rankcost} we test the first summand
for each rank $s<24$ and for $s\ge24$ use
$V_1(J-1/4096)/N$. The computations in \texttt{longer.py} and
\texttt{finish.py} check $R_d>0$ for $d\ge2$ at every use and
compare each excluded rank against the unrounded $\varepsilon$.

For $A\le29153$ the mixed case is excluded by \eqref{fi:long}
since $A^{1/4}<13.067$, and the pure case forces $A>29131$.
For unramified $7$ the first test, even with target $13.067$,
allows only ranks $8,10$ at $7$. Both corresponding rows of
\eqref{fi:long} exceed this target. The only remaining multiple of
$7$ is $29141=7\cdot23\cdot181$.

For $29159=13\cdot2243$ in the pure case, the first test again
allows only ranks $8,10$ at $7$. Rank eight is excluded since
$13.06762560^4>29159$. In the mixed case we can use the second
row directly. Finally $29165=5\cdot19\cdot307$ requires the
ramified version of \eqref{fi:phase} at $5$. For the first test
the extra decrease there, compared with $N=1$, is
\[
 -\tfrac14\sum_j a_j-\frac{3t}{2048}(M_1+255M_{17})>0.00156 .
\]
Use the weaker of the two bounds for $2$ in this case.
In each row below, \eqref{fi:rankcost} forces both first ranks at
the indicated ramified prime to be $10$. The final column is a
lower bound on \eqref{fi:ramgain}, which exceeds the available
amount in every row.
\[
\begin{array}{rcrrr}
 A&p& b_0 &\varepsilon\ \text{remaining, at most}&
       \text{cycle gain at least}\\\hline
 29141&23&13.06443843&0.000730&0.000881\\
 29159&13&13.06709719&0.000290&0.001725\\
 29159&13&13.06707458&0.000261&0.001448\\
 29165&19&13.06443843&0.001014&0.001098
\end{array}
\]
Only $29167$ remains. Its primality follows by trial division
through $170$, so $5$ too is unramified.
\end{proof}

\section{The finite list of root conductors}\label{fi:catalogue}

The interval left by Proposition~\ref{fi:floor} and the cutoff
$B_0=13.145707$ contains $801$ triples $(m,\eta,A)$ from
\eqref{fi:shape}. We give two further tests, one using the action
on weights at $2$ and the other using the ramification specified by
$A$. They use only the radii $15,16$. The resulting list records
necessary conditions on an actual representation in sufficiently
large dimension.

\subsection{Signed traces on the weights at two}

Suppose $m\ge2$ and $N=2^m$. By Lemma~\ref{he-weights}, the
invariants $V^I$ are the sum of the weight spaces indexed by an
affine space $\mathcal H$ with $N$ points and an additional fixed
weight $e$. Each space has dimension $\dim V/(2N)$. The action
$\theta$ on $\mathcal H$ is affine with linear part contragredient
to $\Theta$. Put
\[
 Q_j=2^{\min(m,j+\eta)},\qquad a_j=Q_j/(2N),\qquad U_j=(Q_j+1)/(2N).
\]
Equation~\eqref{eq:two-rank} bounds the number of fixed weights in
$\mathcal H$ by $Q_j$. We have either $|z_j|\le a_j$ or $|z_j|=U_j$.
Indeed, if the action on $R_I^\perp/R_I$ has positive movement rank,
each fixed space contributes at most $1/(4N)$ in absolute real trace.
Otherwise the contributions are $0,\pm1/(2N)$. At the endpoint
$U_j$ in absolute value, all $Q_j+1$ weights are fixed and the
operator is a common scalar $1$ or $-1$ there. In particular
\begin{equation}\label{fi:signs}
 \begin{aligned}
 |z_1|=U_1&\ \Longrightarrow\
 z_2\ge(2Q_1+1-Q_2)/(2N)>0,\\
 z_{2^b j}=-U_{2^b j},\ b\ge1&\ \Longrightarrow\ z_j=0 .
 \end{aligned}
\end{equation}
In the second implication every eigenvalue on a weight fixed by the
$j$th power, for the action of that power, is a primitive
$2^{b+1}$st root, giving zero Galois average.

We enumerate the cycle counts of $\theta$ up to length
$n=\lfloor B/\log 2\rfloor\le23$. The square class argument in
Lemma~\ref{lem:two-kummer} embeds $I^\vee$ in a copy of the
additive residue field plus at most $\eta$ fixed lines. Record the
valuation modulo two and reduce the unit part modulo $U_2$ after
removing its Teichm\"uller representative. The kernel on the square
classes in question is trivial by total ramification. Dualizing,
$I$ is generated by a cyclic module and at most one fixed vector.
The vector either already lies in the module or gives a direct
summand. Consequently for some $0\le\epsilon\le\eta$ and monic
$P\in\F_2[T]$ of degree $m-\epsilon$ with $P(0)=1$,
\begin{equation}\label{fi:affinecycles}
 \#\operatorname{Fix}_{\mathcal H}(\theta^j)
   =\mathbf1_{2^b\mid j}\,2^{\epsilon+\deg\gcd(P,T^j-1)}.
\end{equation}
Indeed, a nonempty fixed set is a translate of the kernel for the
linear part. If $\theta^{2^a d}$ fixes a point for odd $d$, the sum
of its first $d$ iterates under $\theta^{2^a}$ is fixed by
$\theta^{2^a}$, since affine maps respect sums of odd length.
This proves the indicator formula by taking $2^b$ minimal.
Enumerate all such polynomials and $2^b=1,2,4,8,16,32$, the last
standing for absence of fixed points up to $n$. By divisor inversion
recover the numbers of points in cycles of each length $d\le n$.
Discard negative counts, counts not divisible by $d$, and totals
greater than $N$. Add one fixed point for $e$, writing $P_d$ for
the resulting counts.

Choose real $\beta_j$ and nonnegative $\nu_j$ satisfying
$\beta_1,\beta_2,\beta_4\ge0$ and $\sum_{d\mid j}\nu_j\le tM_d$
for every $1\le d\le n$, summing over $j\le n$. Put $c_j=v_j-\beta_j$.
The cycle inequalities give
\[
 C_2\le \sum_{j\le n}(-\beta_jz_j-\nu_jx_j)-\sum_{j\le n}c_j z_j.
\]
For the first sum take
\[
 T_j=S_{-\log_2 a_j}(|\beta_j|,\nu_j),\qquad
 W_j=\max\{T_j,\ |\beta_j| U_j-\nu_j(a_j^2+3a_j(U_j-a_j))\}.
\]
These are the polygon bounds up to $a_j$ and up to $U_j$ respectively,
since $h^{-1}$ has slope $3a_j$ on $[a_j,2a_j]$. Use
\eqref{fi:signs} to bound the first sum by
\begin{equation}\label{fi:weightsum}
 \max\{W_4,\ T_4+\max(W_1,W_2,T_1+T_2)\}
       +\sum_{j\notin\{1,2,4\}}W_j.
\end{equation}
In fact a nonnegative trace at $1,2,4$ costs at most zero.
If both $z_1,z_2$ are negative neither can be at the negative
endpoint, and a negative endpoint at $4$ forces both to vanish.

For the second sum, place the eigenvalues of the $d$th power on a
single weight of a $d$-cycle. Its restrictions to the other weights
are conjugate. A primitive $b$th root contributes at the $di$th
power its Galois average $\mu(b')/\varphi(b')$ with
$b'=b/\gcd(b,i)$, by M\"obius inversion. Thus the second sum,
including its minus sign, is at most
\begin{equation}\label{fi:cycleshift}
 \max_{(P_d)}\frac1{2N}\sum_{d\le n}P_d
   \sup_{b\ge1}\left(-\sum_{i\le n/d}c_{di}
                 \frac{\mu(b/\gcd(b,i))}{\varphi(b/\gcd(b,i))}\right).
\end{equation}
Test $b<512$ and bound the tail by $\sum_i i|c_{di}|/16$.
Indeed $\varphi(b)^2\ge b/2$ by multiplication over prime powers,
and $\varphi(b)/\varphi(b')\le b/b'\le i$.
The file \texttt{duals.json} gives $(\beta,\nu)$ with denominator
$10^{11}$ for each $(B,m,\eta)$. The program \texttt{orbit.py}
verifies the constraints and adds \eqref{fi:weightsum} and
\eqref{fi:cycleshift}. It uses the vertices through exponent $60$
and bounds the tail by $|\beta_j|2^{-61}$. Across the $26$ rows it
tests $3641$ distinct count vectors, counting separately for each row.

\subsection{Contributions of the odd primes}

We specify a saving $\Delta_{B,p}$ for each odd prime $p\le127$.
For $B=16$, $p=3,5$ use the respective ramification savings following
\eqref{fi:base}, or zero if unramified. At every other pair the
starting cost is \eqref{fi:default}. Use the notation of
\eqref{fi:rankcost}. The checks give $R_d>0$ for $d\ge2$ and
$1/(3q)<\alpha<2/(3q)$ for $q=2^{-a}$ with $a$ a positive integer.
Put $X=q^2$, so $J=q-\alpha X$, and write
\[
 s_j=V_j(\alpha-1/(3q)),\qquad
 D=\min\{q/2-3\alpha X/4,\ 3\alpha X-q\}.
\]
The $j$th term in the first sum in \eqref{fi:rankcost} is at least
$s_j(x_j-X)_+$. Also every element of the $j$th coset whose rank
differs from $2a$ contributes at least $V_jD/N$ to this term.
For even ranks compare the two adjacent vertices. Odd rank $2l-1$
has the same trace bound as $2l$ but twice its permutation trace,
and if $l=a$ the extra difference $\alpha X$ is at least $D$.

For a ramified prime take
\begin{equation}\label{fi:odd}
 \Delta_{B,p}=\min\left\{V_1D,\ \frac{3X}{2}
 (s_2+\min(s_1,R_2)),\ 3X\min(s_1,R_3),\ V_*D/2\right\}.
\end{equation}
The first entry applies if no first rank is $2a$. Otherwise use such
a lift in the argument preceding \eqref{fi:ramgain}. In the square
case $x_2\ge5X/2$, and we retain
$s_1(x_1-X)_++s_2(x_2-X)_++R_2(x_2-x_1)$. In the cube case
$x_3\ge4X$ and we retain $s_1(x_1-X)_++R_3(x_3-x_1)$.
In the final case at least one rank in each coset differs from
$2a$. These give the last three entries.

For unramified primes take zero except at $B=15$ and $p=3,5,7,11$.
Here $q=1/16$, $v_1,v_2>0$, and the last short index is less than
$15$. Take the least of the following savings.
\begin{itemize}
\item For rank different from $8$ take $V_1D$.
\item For rank $8$ with order $15$ in the spectrum, the pure
block formula for the split case gives $z_1=0$ or $z_2=1/16$,
because the residual factor is a fourth root times a displacement.
Since $x_1=x_2=X$, retaining the signs gives at least
$\min(v_1,v_2)/16$.
\item For order $17$ at rank $8$ take
$(V_*-\sum v_j)/16+t(1-X)M_{17}$ by \eqref{fi:phase}, checking
$P>0$.
\item In the remaining cases Lemma~\ref{he-eight} gives
$x_k\ge c_k$ for at least one of
\[
 (k,c_k)=(5,1/16),(6,1/16),(7,1/4),(8,1/4),(9,1/4).
\]
For each take $(c_k-X)\min(\{s_1\}\cup\{R_d:d\mid k,\ d>1\})$
using $x_k-x_1=\sum_{d\mid k,d>1}y_d$.
\end{itemize}

\subsection{Enumeration and the quantifier on dimension}

For each available radius the final necessary inequality is
\begin{equation}\label{fi:filter}
 \delta>c_B\exp\left(\frac{D_B-C_2^{\rm up}
                   +\sum_{3\le p\le127}\Delta_{B,p}}{Z_t}\right),
 \qquad\text{the sum over primes},
\end{equation}
with the following rational constants.
\[
\begin{array}{c|r|r|r}
 B&t&c_B&D_B\\\hline
 15&3.89779&13.1457076&0\\
 16&5.30645&13.0636387534873588&0.04969032804527
\end{array}
\]
The first row starts from the window in Table~\ref{tab:affine}
with the cost at $2$ omitted, before the additional improvement at
$3$. The second starts from \eqref{fi:base} and restores a downward
rounding of the cost already deducted at $2$. Use the following
upper bounds $C_2^{\rm up}$.
\begin{itemize}
\item For $B=15$ use the weight calculation if $5\le m\le13$,
and the loss in \eqref{eq:loss} with $j_k=(m-\eta-k)_+$ for
$m\ge14$. Omit this radius for $m<5$.
\item For $B=16$ use $0.049690328046$ if $m=0$ and otherwise
the bound of Section~\ref{fi:local} as computed for $(m,\eta)$,
before rounding. For $5\le m\le8$ take the minimum with the
weight calculation.
\end{itemize}

\begin{proposition}\label{fi:list}
For all sufficiently large dimensions in the range $\delta_V\le B_0$,
the value $\delta_V$ is one of the $539$ numbers in
\texttt{candidates.json}. In particular $m\le10$. The only triples
$(m,\eta,A)$ with $m\ge9$ are
\[
 (9,0,1873),\qquad (9,1,937),\qquad (10,0,1871).
\]
The numbers at most $13.07$ have fourth powers
$29167,29171,29173,29176,29177,29179$.
\end{proposition}
\begin{proof}
For $0\le m\le16$ and $\eta=0,1$ with $0\le m-\eta\le15$,
enumerate odd squarefree $A\le\lfloor B_0^4\rfloor$ subject to
$29167\le A2^{4+\eta-4/2^m}\le B_0^4$. The script
\texttt{verify.py} tests \eqref{fi:filter} for each of the
$801$ triples and retains $568$. With $v=4+\eta-4/2^m$, the key
$(A,v)$ is exact, as one sees by raising to a common denominator
and comparing the
$2$-adic valuations. There are $29$ repeated keys, each arising from
$(m,\eta)=(1,1),(2,0)$. The counts after merging are
\[
\begin{array}{c|rrrrrr}
 \text{cutoff}&13.07&13.08&13.1&13.11738&13.13&13.145707\\\hline
 \text{values}&6&59&193&316&414&539 .
\end{array}
\]
The two entries of \texttt{v} in the file are its reduced numerator
and denominator, and \texttt{m\_eta} lists all surviving parameter
pairs. All comparisons of unequal algebraic values and all decisions
in \eqref{fi:filter} use disjoint enclosures. If exceptions existed
in unbounded dimensions, we could extract a sequence with the same
triple throughout, hence a constant root conductor. Its limiting
inequalities would force that very triple to survive. This proves
the assertion for individual representations, without an effective
dimension threshold or a claim of global realizability.
\end{proof}
\subsection{A further test when the dyadic inertia is small}\label{sec:one}

The first list treats $2,3,5$ separately. The signed calculation at
$2$ also works with the longer functions in \eqref{fi:long}. At $3$
the twisting character can give a further saving precisely when
ramification occurs there.

\begin{proposition}\label{prop:one}
The list in Proposition~\ref{fi:list} can be shortened by removing
the eight fourth powers
\[
 29176,\quad29193,\quad29199,\quad29211,\quad29217,\quad
 29235,\quad29244,\quad29256.
\]
In particular the only remaining candidates at most $13.07$ are
fourth roots of odd integers.
\end{proposition}

\begin{proof}
The file \texttt{one.py} checks the following argument. We need
$m=0$ or $1$ for the eight entries. First apply \eqref{fi:filter}
at radius $16$ to force the required cases, retaining all the
odd prime corrections in that test.

For $m=0$, the last column of \eqref{fi:costtable} bounds the cost
outside the pure action of order $33$ and the mixed case.
For $m=1$, removing the row for $\mathcal D=\{17\}$, $r=9,10$
from the calculation in \texttt{local\_two.py} gives a maximum
less than $0.04478577258$. Thus this row is required at $m=1$.
In these tests at $3,5$, to rule out the absence of a pure block
of order $17$, replace that prime's entire correction by $0.00857656$
or $0.00343323$, respectively. These numbers are lower bounds on
the difference between the first and last costs in
\eqref{fi:costtable} before rounding. Use the full dyadic cost for
each of these separate tests. This forces a pure block at $3$, and
at $5$ whenever $5$ is unramified, for every entry in the proposition.

Now start afresh from the first row of \eqref{fi:long}. The normalization
is $t=5.3055728$, $b_0=13.06443843$. Write $G_p$ for a guaranteed
decrease in its cost at $p$. We use the following four comparisons.
\begin{enumerate}
\item At $2$ use the signed order $17$ calculation of
Section~\ref{fi:local} for ranks $9,10$, now with $j\le30$.
Again $D_o>0$ and $v_2>\sum_{k=2}^{15}k^2(-v_{2k})_+$.
For $m=0$ this costs less than the original pure block so we may
take $G_2=0$ for both cases. For $m=1$, putting $X=5/8,Z=3/4$
gives cost below $0.045741399628$, compared with a pure block cost
above $0.04921209719$.
\item If $3\mid A$, inertia is generated by a good involution.
The character $\chi_{-3}$ restricts to its nontrivial character,
since tame inertia has a unique quotient of order two. Thus the
twist has invariant fraction $1/4$, while the original fraction
is $3/4$. Its logarithmic root conductor is exactly $x+\tfrac12\log3$.
In the tensor description \eqref{fi:pure}, the twist selects the
negative eigenspace of inertia in the residual factor. Its $j$th
normalized trace is therefore at most
$(1+15\mathbf1_{17\mid j})/64$ in absolute value. With $a_j$ as in
\eqref{fi:phase}, the saving from the original representation and
$\Phi$ is
\[
 -\tfrac14\sum_j a_j-\frac{3t}{2048}(M_1+255M_{17})>0.00428577246.
\]
The extra saving from the twist, using $g$ for its test function, is
at least
\[
 \frac{g(0)}2\log3-
   \frac1{64}\sum_{j=1}^{19}w_j|g(j\log3)|
                       (1+15\mathbf1_{17\mid j})>0.00219545 .
\]
Together the unrounded bounds give $G_3>0.00648122290$.
\item At ramified $5$ replace the original pure block cost by
the generic cost \eqref{fi:default} less the saving in
\eqref{fi:odd}, with the new weights. The conditions on $\alpha$
and $R_d$ hold and this gives $G_5>0.001396993$. Use zero at
unramified $3$ or $5$.
\item All eight entries are unramified at $11$. The maximum in
\eqref{fi:rankcost} for the trace bound occurs at rank $10$,
and the first term for every other rank exceeds $0.000109$.
For rank $10$, $z_1\ne-1/32$ saves at least $v_1/32$ since
$v_1>0$. A rank drop on cubing saves at least $3R_3/1024$ from
cycles. Otherwise, if $z_1=-1/32$, Lemma~\ref{he-signs} gives
$z_3=z_1$. Since $v_3<0$, keeping its sign in the first inequality
of \eqref{fi:rankcost} saves $-v_3/16$. Each of these three
savings exceeds $G_{11}=0.000109$.
\end{enumerate}
Substitution in $b_0\exp(\sum G_p/Z_t)$ gives these lower bounds.
\[
\begin{array}{crl}
m&\text{fourth powers tested}&\text{lower bound for }\delta\\\hline
 1&29176&13.0696599\\
 0&29193,\ 29199,\ 29211,\ 29217&13.0740528\\
 0&29235&13.0760917\\
 1&29244,\ 29256&13.0791190
\end{array}
\]
In every row the fourth power of this lower bound exceeds the
largest entry tested.
\end{proof}
\subsection{Tracking the inertia involution at odd primes}

Two more exclusions come from keeping track of which of four weights
is negated by a tame inertia generator. We continue to use the signed
coefficients $v_j$ and the notation $V_j=|v_j|$, $V_*=\sum V_j$,
$\alpha,R_j,q,X,J,D,s_j$ from \eqref{fi:odd}. The saving in this
subsection is relative to $V_*J$ unless otherwise indicated.

\begin{lemma}\label{lem:odd-extra}
Let $p$ be ramified and odd, $I=\{1,u\}$. Suppose $v_1>0$,
$R_j\ge0$ for $j\ge2$ and $1/(3q)<\alpha<2/(3q)$ with $q=2^{-a}$.
The saving is at least
\[
 \min\big\{v_1D/2,\ v_1J,\ 3X(s_2+R_2)/2\big\}.
\]
If one first rank is $2a$ and the primary space at $1$ of this
lift is not fixed pointwise, the saving is at least
$3X\min(s_1,R_2)/2$ irrespective of the other first rank.
\end{lemma}
\begin{proof}
A wrong first rank costs at least $v_1D/2$. Let $g$ be a lift of
rank $2a$. If it acts nontrivially on the primary space at $1$,
then $x_2\ge5X/2$ by the argument for \eqref{fi:ramgain}.
Use $s_1(x_1-X)_++R_2(x_2-x_1)$ for the second assertion.
When both first ranks are $2a$ we have $x_1=X$ and may use
$s_2(x_2-X)+R_2(x_2-x_1)$.

Otherwise the primary space is fixed pointwise. If the moving plane
of $u$ lies in that space, the two ranks differ by two.
In the remaining case $A_g$ acts on the moving plane with order three,
as in the proof of \eqref{fi:ramgain}. The four weights of this plane
are permuted by $g$ fixing the unique negative weight of $u$.
With this weight as origin the action is the contragredient action on
the plane. It cycles the three other weights, which together form
$V^I$. Thus $z_1=0$ and the saving is at least $v_1 J$.
\end{proof}

\begin{proposition}\label{prop:odd}
The triples $(4,0,2173)$ and $(0,0,29185)$ are impossible in
sufficiently large dimensions.
\end{proposition}
\begin{proof}
All the following comparisons are checked in \texttt{odd.py}.
For $2173=41\cdot53$ use the radius $16$ test. At $41,53$ the
lemma saves more than $0.00028257,0.00027720$, respectively.
At the unramified primes $11,13$ the maximizing rank is ten and
$v_1>0>v_3$. The argument at $11$ in Proposition~\ref{prop:one}
saves at least
\[
 \min\{v_1D,v_1q,-2v_3q,3XR_3\}
\]
at each, giving more than $0.00009364,0.00004084$, respectively.
Use just these four savings for the odd primes in \eqref{fi:filter}.
The resulting lower bound on $\delta^4$ exceeds $29236.60$, whereas
$2173\cdot2^{15/4}<29236.287$.

For $29185=5\cdot13\cdot449$, the preliminary radius $16$ tests of
Proposition~\ref{prop:one} again force the pure or mixed case at $2$
and the pure case at $3$. Use the first radius $21$ test. The mixed
case costs no more than the pure one at $2$, and the saving at $11$
is again $0.000109$.

At $5$ we claim a saving of $0.00156$ relative to the \emph{unramified
pure} cost $C_5^{\rm pure}$ used in this test. Here $q=1/16$.
It suffices to save $V_*J-C_5^{\rm pure}+0.00156<0.001781$
relative to the generic cost. If neither first rank is eight, save
$v_1D$. For a lift of rank eight, the nontrivial primary action at
$1$ gives $x_2\ge5X/2$. An eigenvalue of order $3$ or $5$ gives
$x_k\ge(5/8)2^{b_k}X$ with $(k,b_k)=(3,2)$ or $(5,4)$ by averaging
the fixed fraction of the power against inertia. In each of these
three cases use $(x_k-X)\min(s_1,R_k)$, with $k=2,3,5$ respectively.
All these savings exceed $0.001781$. The remaining moving space of
dimension eight is semisimple of order $15$ or $17$ by the orbit
sizes in Lemma~\ref{he-eight}. In the split case of order $15$ the
inertia plane lies in the fixed complement. If $z_1\ne0$ one lift
has nonzero real part of its trace, so its residual factor is $\pm I$.
Squaring gives $z_2=3/64$ and saves at least $3v_2/64$ since $v_2>0$.
For $z_1=0$ use $v_1J$. In the order $17$ case the ramified
calculation at $5$ in Proposition~\ref{fi:floor} proves the claim.

At $13$ we claim a saving of $0.00244669$. Here $q=1/32$.
Each of $v_1D,v_1J,3X\min(s_1,R_2)/2$ exceeds this number.
By the lemma's proof we need only consider a lift $g$ of rank ten
with the inertia plane inside its fixed primary space. The two ranks
are $10,12$ and differ by two at every power, so \eqref{fi:rankcost}
saves at least $V_*D/2>0.00243129$. This estimate uses only the
rank bounds on the absolute traces. We can save a further $0.00001540$
as follows. If either real first trace differs from its negative
extremum, gain at least $v_1/128$ by the Gaussian integer trace
calculation. If cubing lowers either rank, it lowers both by at least
two, since the only difference is the involution on the fixed
complement. This gives $R_3 y_3\ge3XR_3/2$. Otherwise both first
traces are negative extrema and are unchanged on cubing by
Lemma~\ref{he-signs}. With $v_3<0$ this saves $-3v_3/64$.
All three additional savings exceed $0.00001540$.
Finally,
\[
  \left(13.06443843\exp\frac{0.00156+0.00244669+0.000109}
                                {1+3\cdot5.3055728/2}\right)^4
       >29185.09 ,
\]
as required.
\end{proof}

\begin{corollary}\label{cor:final-list}
The bound $B_0$ leaves $529$ possible values from $558$ triples.
The same structural conclusions hold up to $B_+=13.14604$, with
just two more possible fourth powers, $29864$ and $29865$.
\end{corollary}
\begin{proof}
The ten exclusions in Propositions~\ref{prop:one} and \ref{prop:odd}
each remove one value with a unique triple. The first five remaining
fourth powers are $29167,29171,29173,29177,29179$.

For the enlarged interval the argument of Section~\ref{sec:two}
still gives $m-\eta\le15$ in type~I, since
$Z\log(C/B_+)/\log2>0.00042>24/2^{16}$.
The exclusions in Section~\ref{sec:two-exclusion} still apply
because the lower bounds for the excluded branches exceed $B_+$ and
$B_+^4<935\cdot32$ in the test for abelian inertia.
The added interval in \eqref{fi:shape} contains precisely
\[
 (m,\eta,A)=(0,0,29865),\ (1,1,3733),\ (2,0,3733),\ (11,0,1869).
\]
For the last of these, \eqref{fi:filter} at radius $15$ forces
$\delta^4>30066$, whereas its actual fourth power is less than
$29864$. The two middle triples give the same fourth power.
These comparisons and the mergers are checked in \texttt{refine.py}.
\end{proof}
\section{Local restrictions at the smallest candidate}\label{sec:edge}

Put $P_0=29167$ and $X=\tfrac14\log P_0$.
At an unramified prime $p$ let $u_p$ be a Frobenius element in the
image $G$, and take $u_\infty$ to be complex conjugation.
Write
\[
 s_p=\rank(A_{u_p}-1\mid E),\qquad
 h_p=\operatorname{ord}(A_{u_p}),\qquad
 \tau(u)=\tr(u\mid V)/\dim V .
\]
In particular $h_p$ measures the order on the binary symplectic space.

\begin{theorem}\label{thm:edge}
Under the analytic hypotheses of the lower bound, including RH for
$\zeta$ and GRH for $L(s,\chi_{-3})$, let $\dim V\to\infty$ and
$\delta_V\to P_0^{1/4}$. All the following assertions hold eventually.
The only ramified finite prime is $P_0$, with tame inertia of order two.
At every place in the table $\tau(u_p)=-2^{-s_p/2}$.
\[
\begin{array}{ccl}
\toprule
p & s_p & h_p\\
\midrule
\infty&8&2\\
2&10&33\\
3,5,7&8&17\\
11,13,17,19&10&11\text{ or }33\\
23&10&11,31\text{ or }33\\
29\le p\le 53&12&\\
59,61,67&12\text{ or }14&\\
71,73,79&14&\\
\bottomrule
\end{array}
\]
For finite $p\le23$ the order of $u_p$ is $h_p$ except when $h_p=31$,
in which case $u_p^{31}=-I$ and its order is $62$.
At $2,3,5,7$ the action on $E$ is one irreducible block and the identity.

More precisely, write $\mathcal S=(s_{53},s_{59},s_{61},s_{67})$,
$\mathcal H=(h_{11},h_{13},h_{17},h_{19},h_{23})$ and $D_0=\{11,33\}$.
The pair $(\mathcal S,\mathcal H)$ belongs to the following list of
$26$ possibilities.
\[
\begin{array}{ccc}
\toprule
\mathcal S & \text{set of possible }\mathcal H & \text{size}\\
\midrule
(12,12,12,14)&D_0^4\times\{31\}&16\\
(12,12,12,14)&\{33\}^2\times D_0^3&8\\
(12,12,14,12)&\{(33,33,33,33,31)\}&1\\
(12,14,12,12)&\{(33,33,33,33,31)\}&1\\
\bottomrule
\end{array}
\]
\end{theorem}

We prove the theorem in several steps. By finiteness of the list of
root conductors, $\delta_V=P_0^{1/4}$ eventually. Trial division by primes
up to $170$ verifies that $P_0$ is prime. The ramification claim follows
from the conductor formula. We may thus work with unramified
Frobenius elements at every prime below $P_0$. All strict exclusions
below apply to subsequences. Indeed, if an excluded event occurs
infinitely often, pass to that subsequence and take limits of all local
coefficients. The local inequalities hold before taking limits, with
uniform geometric tails at each fixed prime. In particular, a uniform
loss exceeding the available margin gives a contradiction even if the
ranks on that subsequence are unbounded.

\subsection{Ranks and signs at the first primes}

Use \eqref{eq:win-cost} with tests $f,g$ for $\widehat V$ and
its twist by $\chi=\chi_{-3}$, with $f(0)+g(0)=1$. Set $A=f+g$,
$D=f-g$, $H=R(D)$ and suppress $p$ in local expressions. Thus
$v_j=w_j b_j$, with $b_j=f(j\log p)+\chi(p^j)g(j\log p)$.
Recall the cost and the coefficient left at cycle length $k$ when
we use slope $a$ at every power,
\[
 C_p=-\sum_j v_jz_j-t\sum_j w_jX_j,\qquad
 R_k(a)=tM_k-a\sum_{k\mid j}|v_j|.
\]
If a test gives the lower bound $b$ for $\delta_V$, the available
decrease in its total cost is at most
\[
 \varepsilon(t,b)=(1+3t/2)(X-\log b).
\]
All comparisons use this expression before rounding.
By the proof of Proposition~\ref{fi:floor}, at $3,5$ we have
the pure block of order $17$, and at $2$ either the pure block of
order $33$ or the mixed case of order $17$ on the nonunipotent part.

Start with the test $t=5.3055728$ of \texttt{longer.py}.
Both alternatives at $2$ give $b=13.06443843$, hence
$\varepsilon(t,b)<0.002727$. At an unramified prime for which
$\alpha=tM_1/\sum_j|v_j|$ gives $R_k(\alpha)\ge0$ for $k\ge2$,
the first term of the loss from the cycle bound is at least
\begin{equation}\label{ed-rank}
 |v_1|\big(J_\alpha(1)-d_s+\alpha 2^{-s}\big),
 \qquad d_s=2^{-\lceil s/2\rceil},\quad s=s_p .
\end{equation}
This follows by retaining the term at $j=1$ in \eqref{fi:rankcost}.
If $v_1>0$, $s$ is even and $\tau(u_p)\ne-d_s$, we can
replace $d_s$ by $d_s/2$ by Lemma~\ref{he-signs}.
The first term forces $s_7\in\{8,10\}$ and
$s_{11}=s_{13}=s_{17}=10$. At infinity the corresponding loss is at least
\[
 \frac{\pi}{2}J_t(2|H|/\pi)-H d_s+t\pi\,2^{-s-1},
\]
where $H>0$. Only $s=8$ survives and $H/32>\varepsilon(t,b)$,
so $\tau(u_\infty)=-1/16$. For these comparisons the program checks
$s<24$ individually and uses $d_s\le1/4096$ thereafter.

For each pure block at $(p,q)=(2,32),(3,16),(5,16)$ the residual
operator on the complementary factor must equal the identity.
In fact its normalized real trace is at most $1/2$ otherwise, since
it is a scalar of finite order in $\Q(i)$ times a displacement.
For $a_j=v_j$ if $q+1\mid j$ and $a_j=-v_j/q$ otherwise, the loss is
at least
\[
 \tfrac12\Big(-a_1-\sum_{j\ge2}j^2\max(a_j,0)\Big)>\varepsilon(t,b)
\]
by \eqref{fi:phase}. The routine \texttt{proof\_inputs} in
\texttt{edge.py} checks all these comparisons.

For later use suppose $7\le p\le23$, $s=s_p\in\{8,10\}$,
$d=2^{-s/2}$ and $a=1/(3d)$. In the tests of radius $21$ below
$v_1>0$, $v_j=0$ for $j>10$ and $R_k(a)>0$ for $k\ge2$.
The supporting line at $(d^2,d)$ in \eqref{fi:fixed} gives
\begin{equation}\label{ed-abs}
 C_p\le C^{\rm abs}-\sum_{k\ge2}R_k(a)y_k,\qquad
 C^{\rm abs}=d\sum_j|v_j|-tM_1d^2 .
\end{equation}
The following four events individually decrease $C^{\rm abs}$ by
at least the indicated amounts.
\[
\begin{array}{c|cccc}
 &\tau(u_p)\ne-d & s(u_p^2)<s & s(u_p^3)<s & s(u_p^5)<s\\
\hline
\text{decrease}&v_1d/2 & R_2(a)d^2 &3R_3(a)d^2 &15R_5(a)d^2
\end{array}
\]
Here $s(u)=\rank(A_u-1)$. For prime $k$, $y_k=X_k-X_1$.
A drop at $k=3$ or $5$ introduces the full orbit of a primitive
$k$th root into the fixed space and hence has size at least $2$ or $4$.

If none of these events occurs, the generalized $1$-eigenspace has
trivial action and no eigenvalue has order $3$ or $5$. The remaining
orbits under squaring and inversion have sizes $6$ (orders $7,9$),
$8$ (orders $15,17$), or $10$ (orders $11,31,33$) up to total size
$10$. Thus there is one orbit of multiplicity one, with order $h$
equal to $15,17$ in rank $8$ or $11,31,33$ in rank $10$.
On the Heisenberg factor of dimension $1/d$, normalize the lift $S$
to have $S^h=1$ and
\[
 \tr S^j=\epsilon_h\quad(h\nmid j),\qquad
 \epsilon_{15}=\epsilon_{31}=1,\qquad
 \epsilon_{11}=\epsilon_{17}=\epsilon_{33}=-1 .
\]
For $h=1/d\pm1$ this follows from the multiplicity calculation for
a cyclic block. In the case $h=11$ all nonidentity powers again
fix only the zero vector on the block, so $|\tr S^j|=1$ there.
The multiplicities $n_i$ satisfy
$\sum n_i=32$, $\sum n_i^2=(32^2+10)/11=94$, and
$\sum(n_i-3)^2=1$. Move the unique root of multiplicity two to $1$
by rescaling $S$.

Since $\tau(u_p)=-d$, the complementary factor is the scalar
$-\epsilon_h$. This proves the asserted orders in $G$ for these blocks
and gives, for every positive $j$,
\begin{equation}\label{ed-exact}
 \begin{aligned}
 X_j&=d^2+(1-d^2)\mathbf 1_{h\mid j},\\
 z_j&=(-\epsilon_h)^j
       \big(\mathbf 1_{h\mid j}+\epsilon_h d\,\mathbf 1_{h\nmid j}\big).
 \end{aligned}
\end{equation}
The same formula holds at the pure blocks already determined at
$2,3,5$. In particular one may use
$C^{\rm sgn}=d\sum_jv_j-tM_1d^2$ whenever the four decreases
above each exceed $\Delta=C^{\rm abs}-C^{\rm sgn}$
and $\sum_{j\ {\rm even}}v_j\ge0$. Indeed, in the absence of the
four events the alternating signs for $h=15,31$ decrease the signed
bound by at least $2d\sum_{j\ {\rm even}}v_j$, since the active
powers are all below $h$.

\subsection{From blocks to a finite list of profiles}

Suppose first that $s_7=8$. Use the rank $8$ test of
\texttt{longer.py} with $t=6.9100359$. The pure case at $2$
gives $b=13.06762560$, leaving less than $0.000688$.
The mixed case decreases its cost by more than $0.0092327$,
so it is excluded. Each of the four decreases at $7$ exceeds the
margin, as does $2dv_2$, a lower bound for the decrease from
$C^{\rm abs}$ for $h=15$. Thus $h_7=17$ and \eqref{ed-exact}
holds there. By \eqref{ed-rank}, $s_{19}=10$ and
$s_{23}\in\{10,12\}$.

For $s_7=10$ we still need the mixed case at $2$. Write
$u_2=S\otimes U$ with $S^{17}=1$ and $\tr S^j=-1$ if $17\nmid j$.
The square has rank $8$ and $z_2<-1/32$ at this prime. Thus $U^2$
is a scalar times a displacement. The partial trace over the first
factor is $-U$, so $U$ is defined over $\Q(i)$ in adapted coordinates.
The inequality on $z_2$ forces $U^2=1$, since its normalized real
trace exceeds $1/2$. The normalized trace of $U$ is at most $1/2$
because its symplectic rank is $1$ or $2$ and $U$ is an involution.
Define $a_j$ as above with $q=16$. For the mixed test below,
$\sum_{j\ {\rm odd}}a_j<0$. On odd powers the complementary rank
is at most $2$ and on even powers it vanishes. Hence
\[
\begin{aligned}
 C_2\le{}&
 -\tfrac12\sum_{j\ {\rm odd}}a_j-\sum_{j\ {\rm even}}a_j\\
 &-\frac{t}{1024}\big(M_1-M_2+255(M_{17}-M_{34})\big)
  -\frac{t}{256}(M_2+255M_{34}).
\end{aligned}
\]

With the signature fixed, \eqref{eq:win-affine} becomes
\begin{equation}\label{ed-window}
 (1+3t/2)X\ge N(A)-g(0)\log3-H/16
                  +t(L+\pi/512)-\sum_{p\le e^B} C_p ,
\end{equation}
where $B$ denotes the common support radius and we used the permutation
trace $1/256$ at infinity. Use the four entries of \texttt{EXTRA} in
\texttt{edge.py}, all with $B=21$.
\[
\begin{array}{crcccr}
\toprule
\text{entry}&t&\text{case at }2&s_7&s_{23}&
       \text{lower bound for }e^X\\
\midrule
0&3.3412304&\text{pure}&10& * &13.06993934\\
1&5.9960949&\text{mixed}&10& * &13.06842784\\
2&6.2980746&\text{pure}&8&12&13.06883644\\
3&8.2732577&\text{pure}&8&10&13.0681978\\
\bottomrule
\end{array}
\]
Here $*$ leaves the rank unrestricted. At $7,11,13,17$ use
$C^{\rm abs}$ in entry $0$ and $C^{\rm sgn}$ otherwise.
At $19,23$ use $C^{\rm abs}$ in entries $2,3$.
Use the specified pure or mixed bounds at $2,3,5$ and the cycle
bound elsewhere. Only entry $3$ remains possible.

The margin $\varepsilon(8.2732577,13.0681978)$ is below $0.000224$.
For $p=11,13,17$ the four decreases from $C^{\rm abs}$ each exceed
the margin plus $\Delta$, and for $19,23$ each exceeds the margin.
Formula \eqref{ed-exact} therefore applies. At $11,13,17$ the loss
for $h=31$, including the term $t(1-d^2)M_{31}$, exceeds the margin.
For primes $29$ through $79$, \eqref{ed-rank} forces the claimed
negative traces and ranks, with $s_{53}=14$ still allowed at this
stage. These checks are in \texttt{implications}.

Keep the functions from entry $3$. For $p\le23$ use
\eqref{ed-exact}. In particular, the long sum is
$d^2M_1+(1-d^2)M_h$. Use $C^{\rm abs}$ at the primes from $29$
through $79$. Starting with
$\mathcal H\in D_0^3\times\{11,31,33\}^2$ and
$\mathcal S\in\{12,14\}^4$, the successive tests with
$t=7.17,8.2732577,9.70$ in \texttt{possible\_profiles}
reduce $1152$ pairs to $285,140,125$, respectively.
The remaining rank vectors and counts are
\[
\begin{array}{cr@{\qquad}cr}
\toprule
\mathcal S&\text{count}&\mathcal S&\text{count}\\
\midrule
(12,12,12,14)&50&(12,14,12,12)&15\\
(12,12,14,12)&15&(12,14,12,14)&22\\
(12,12,14,14)&23&&\\
\bottomrule
\end{array}
\]

\subsection{A bound for the remaining primes by squaring the tests}

To extend the support to $B=39$ we bound the contribution from large
primes by two scalar explicit formulas. Put
\[
 Q=\sum_{p,j}w_{p,j}b_{p,j}^2,\qquad F=f^2+g^2,\quad U=2fg.
\]
Both $F$ and $U$ are positive definite by the product theorem for
positive definite functions. Apply \eqref{eq:win-explicit} to $\zeta$
with $F$ and to $L(s,\chi)$ with $U$. Since $\chi$ is odd,
$F+U=A^2$ and $F-U=D^2$, addition gives
\begin{equation}\label{ed-squares}
 \begin{aligned}
 Q\le{}&P(F)-N(A^2)-R(D^2)+2f(0)g(0)\log3\\
       &-\sum_{j\ge1}w_{3,j}g(j\log3)^2 .
 \end{aligned}
\end{equation}
Here $P(F)$ denotes the pole term in \eqref{eq:win-explicit}.
The subtraction at $3$ corrects for $\chi(3^j)=0$.
The bound $|z_j|\le\sqrt{X_j}$ gives a cost of at most
$w_jb_j^2/(4t)$ per power. Subtract the sum defining $Q$ for
$p<2^{16}$ from the right side of \eqref{ed-squares} and divide
by $4t$. The result bounds the entire remaining cost.

There is a further saving for $2^{16}\le p\le\lfloor e^{21}\rfloor$.
For the first power the polygon bound saves at least $w_1D_t(b_1)$,
where
\[
 D_t(u)=\frac{u^2}{4t}-J_t(|u|)
       =\frac{\operatorname{dist}(|u|,\{0,2t,t,t/2,\ldots\})^2}{4t}.
\]
For $|u|\le2t$ the distance is at most $|u|/3$ by comparing adjacent
points of this set. The triangle inequality thus gives
$D_t(u')\ge\max(0,D_t(u)-|u|\eta/(6t))$ when $|u'-u|\le\eta$.
Use the same segmented sieve as in \texttt{longer.py}, now with
$2^{10}$ subintervals per dyadic interval. If $l,h$ are the odd
endpoints of a segment, take $z=(\log l+\log h)/2$ and
$\rho=(\log h-\log l)/2$. For $W=A$ or $D$ according to $p\bmod 3$,
use $u=W(z)$,
$\eta=\rho|W'(z)|+\rho^2\sup|W''|/2$ on the segment
and $w_1\ge2\log l/\sqrt h$. The bound for the second derivative is
obtained by summing the absolute bounds for its individual harmonics.
All higher powers and all primes beyond the sieve remain covered by
\eqref{ed-squares}.

At $p<2^{16}$ we use three rules.
\begin{enumerate}
\item For $p\le23$ use \eqref{ed-exact} for all powers, including
$h=31$ in the long sum when the order in $G$ is $62$.

\item For $29\le p\le79$, take $d=2^{-s_p/2}$, $a=1/(3d)$.
Here $v_1>0$ and $R_k(a)>0$ for $k\ge2$. Deduct from $C^{\rm abs}$
the quantity
\begin{equation}\label{ed-even}
 \min\left\{d^2R_2(a),\
 d\left(\sum_{j\in S}|v_j|-\left|\sum_{j\in S}v_j\right|\right)\right\},
 \qquad S=\{2,4,8\}.
\end{equation}
Indeed, if squaring lowers the rank use the $y_2$ term in
\eqref{ed-abs}. Otherwise the three normalized traces agree and
equal $\pm d$ by Lemma~\ref{he-signs}. For each $k=3,5,7$ with
$v_k<0$ also deduct
\begin{equation}\label{ed-odd}
 \min\{2d|v_k|,\,3d^2R_k(a)\}.
\end{equation}
For an odd prime $k$ an unchanged rank preserves the negative trace at
$u_p^k$ by that lemma, while a rank drop is at least two.
These deductions use disjoint short terms or distinct $y_k$.

\item For $83\le p<2^{16}$ use the smaller of
$\sum_jw_jJ_t(|b_j|)$ and the cycle bound $C_p^0$ of
\eqref{eq:win-generic}. Strengthen the latter whenever
$p\ne29167$, $v_1v_3<0$, and $k=1$ gives the strict maximum in
$m_p$. In that case take $\alpha=tM_1/\sum|v_j|$ and deduct the
minimum over all $s\ge0$ of \eqref{ed-rank} augmented for even $s$ by
\[
 \min\big\{|v_1|d_s/2,\ 2|v_3|d_s,\ 3d_s^2R_3(\alpha)\big\}.
\]
The three alternatives are a nonextremal first trace, the same
extremal trace at the cube, or a rank drop at the cube. For $s>16$
the program uses the lower bound
$\max\{0,|v_1|(J_\alpha(1)-1/512)\}$.
\end{enumerate}

The records of \texttt{windows.json} give $B,t$ and four integer rows
each. The first two cosine rows and the last sine row contribute to
$f$, the third cosine row to $g$, with common normalization by the
total sum of squares. The integral estimates are those of
Section~\ref{sec:win-arb}. The program \texttt{certificate.py}
starts afresh with the five rank vectors above and all $72$ order
vectors for each. This superset contains all $125$ survivors of the
first calculation. For each pair, subtract the left side of
\eqref{ed-window} from the certified lower bound for its right side,
excluding a pair only for a strictly positive difference.
\[
\begin{array}{crrr}
\toprule
\text{record}&B&t&\text{pairs remaining}\\
\midrule
12121214&39&8.7504233&139\\
12121412&39&8.6952995&136\\
12121414&39&6.8008231&35\\
12141212&39&8.3766734&33\\
12141214&31&6.7302248&33\\
\text{split}&39&8.3933576&26\\
\bottomrule
\end{array}
\]
The final pairs, listed in \texttt{profiles.json}, are exactly the four
rows of Theorem~\ref{thm:edge}. This proves the theorem.

\subsection{Unramified extensions forced by equality}

\begin{corollary}\label{cor:edge-class}
For each sufficiently late term of the sequence of
Theorem~\ref{thm:edge}, let $L_V$ be the field cut out by $V$.
Put $K=\ker(G\to H)$, with $H$ the natural simple quotient, and
$Z=Z(G)$. Write $F_0=L_V^K$ and $M=L_V^Z$.
The field $F_0$ is totally imaginary, $\rd(F_0)=\sqrt{29167}$,
and $L_V/F_0$ is everywhere unramified.
Every prime of $F_0$ above a rational prime $p\le97$ splits completely
in $M/F_0$. In particular there is an $H$-equivariant surjection
\[
 \operatorname{Cl}(F_0)\Big/
 \big\langle 2\operatorname{Cl}(F_0),\
 [\mathfrak p]\ \text{for }\mathfrak p\mid p,\ p\le97\big\rangle
 \ \twoheadrightarrow\ E.
\]
\end{corollary}

\begin{proof}
Complex conjugation acts nontrivially on $E$, and the only nontrivial
finite inertia has order two and maps injectively to $H$. This gives
the first three claims. By Proposition~\ref{he-image},
$\Gal(M/F_0)=K/Z\simeq E$.

Here are the further numerical comparisons for the splitting assertion.
For the three surviving rank vectors in the order
$(12,12,12,14),(12,12,14,12),(12,14,12,12)$ use the records named by
their concatenated entries. The respective upper bounds for the
available decreases in total cost are
\[
 0.000134,\qquad 0.00000430,\qquad 0.00000452 .
\]
These bounds are checked over all $72$ order vectors per rank vector.
Write $\varepsilon$ for the relevant bound. When $s$ is even, any
drop in rank on squaring has size at least two. Indeed, the nonidentity
primary summands contribute even rank. A single nontrivial Jordan
block at $1$ would therefore have odd size $2l+1$. For
$N=A_u-1$ on this primary space, take $v$ with $N^{2l}v\ne0$.
Then $N^{2l}v$ is perpendicular to both $\ker N$ and $\operatorname{im}N$,
and to $v$ since
$\langle v,N^{2l}v\rangle=\langle N^lv,N^lv\rangle=0$
by $N^*=A_u^{-1}N$ in characteristic two. This contradicts
nondegeneracy since these spaces and $v$ span the primary space.
Each nontrivial block lowers the rank by one on squaring.

For $29\le p\le79$ the program checks that $3d^2R_2(a)$ minus
\eqref{ed-even} exceeds $\varepsilon$, ruling out such a drop.
At $p=83,89,97$ write $C^{\rm used}$ for the upper bound used in
the third rule above. Here $v_1>0$ and $m_p$ is attained at $1$.
The allowed ranks are $14$ at $83$ and $14$ at $89,97$, allowing
also $16$ at the last two primes for the first rank vector.
Expression \eqref{ed-rank}, using $d_s/2$ in place of $d_s$ at
allowed ranks, exceeds $\varepsilon+C_p^0-C^{\rm used}$
for every $s$. As before, use $s<24$ and a common tail bound.
Thus the trace must be $-d_s$ at an allowed rank. At each such rank,
$R_k(a)>0$ for $k\ge2$ and
$C^{\rm used}-C^{\rm abs}+3d_s^2R_2(a)>\varepsilon$
with $a=1/(3d_s)$. These comparisons in the routine
\texttt{stability} show that squaring preserves the rank through $97$.

For $p\le23$ we already have $u_p^{h_p}\in Z$. For the other primes
just considered the fixed space $W$ of $A_{u_p}$ is nondegenerate,
since the generalized $1$-eigenspace equals $W$.
The operator $u_p^{h_p}$ is a scalar times a displacement $D_v$.
It commutes with $u_p$, whence $v\in W$. For $w\in W$ the sign of
$D_w$ under conjugation by $u_p$ must be positive, since otherwise
$\tr u_p=0$. Thus $D_v$ commutes with these displacements and
$v\in W^\perp$, proving $v=0$. This proves triviality of the
relative Frobenius in $K/Z$ at all the indicated primes.
Unramified Artin reciprocity \cite[Theorem~24.19]{ed-Sutherland}
gives the asserted surjection, equivariantly by conjugation of
Frobenius elements.
\end{proof}

\begin{corollary}\label{cor:edge-tower}
Under the sequence hypothesis of Theorem~\ref{thm:edge},
$k=\Q(\sqrt{-29167})$ has an infinite everywhere unramified
Galois extension with group $\prod_i G_i$, where the $G_i$ are
the actual images along a subsequence. Every prime of $k$ over
$2,3,5,7$ has residue degree $33,17,17,17$, respectively,
in this extension. We may fix one profile along the subsequence,
in which case the residue degree over every $p\le23$ is $h_p$.
\end{corollary}
\begin{proof}
Each $G_i$ is perfect, so $L_{V_i}$ is disjoint from $k$ over $\Q$.
At $29167$ the inertia of $L_{V_i}k/\Q$ embeds into a product of
two groups of order two and surjects onto each. It is tame and
cyclic, hence diagonal. The extension $L_{V_i}k/k$ is unramified
there and at all other places. The Frobenius orders at the four
specified primes are odd, so remain unchanged after base change.
The same holds at $11,13,17,19$, and at $23$ unless $h_{23}=31$.
In that case $23$ is inert in $k$, since $-29167$ is a nonsquare
modulo $23$, and squaring the Frobenius reduces its order from
$62$ to $31$.

Choose the subsequence so that the profile is constant and the orders
of the simple quotients increase strictly. As the kernels are $2$-groups and the $G_i$
are perfect, each $G_i$ has just its specified nonabelian simple
quotient up to isomorphism. A nontrivial intersection of a new
extension with the compositum of its predecessors would give a
common simple quotient. A simple quotient of a finite direct product
is a quotient of one factor, since the images of the factors are
normal. Induction and passage to the inverse limit prove the group
assertion. The component orders of Frobenius are constant at each
of the indicated primes, giving the stated residue degrees.
\end{proof}

\subsection{What the local list realizes}

Each of the $26$ pairs in Theorem~\ref{thm:edge} can be realized by
individual local homomorphisms into a common finite group for every
$r\ge14$. We give the construction to specify the scope of the
necessary conditions. Use the plus form $Q_0(a,b)=a\cdot b$.
Take the orthogonal group of matrices for this form constructed
after Proposition~\ref{he-image}. In particular it contains the
good involution $C_{x,y}$ for every totally singular plane
$\langle x,y\rangle$.
At $P_0$ map a ramified quadratic quotient
onto a good involution. At infinity take the negative of a product of
four good involutions, each changing sign on one joint weight space
for a different disjoint pair of binary coordinates. Their ranks
add and their normalized traces multiply before the sign change.

At each indicated unramified prime we may specify any element as
Frobenius. For $s=2m$ take the block $\F_{q^2}$, $q=2^m$, with
quadratic form $x\mapsto\operatorname{Tr}_{\F_q/\F_2}(x^{q+1})$
and multiplication by a generator of the norm one group.
This gives orders $17,33,65,129$ for $m=4,5,6,7$, respectively.
One may use an element of order $11$ when $q=32$.
For order $31$ take multiplication by a primitive element of
$\F_{32}$ and its contragredient on a hyperbolic space.
Each block embeds in the ambient plus space, since its orthogonal
sum with a second copy is split and $2m\le r$.
Extend by the identity. These odd order isometries belong to
$\Omega^+_{2r}(2)$.

For a lift to $G$, cancel its conjugation signs on complementary
displacements by multiplying by a lift of a displacement on the
complement. This is possible by nondegeneracy of the pairing there.
The resulting lift acts on the block factor alone. Its $h$th power
is scalar, since any displacement direction there would be fixed by
the block. As $Z=\{\pm I\}$ and $h$ is odd, adjust the sign to make
this power $I$. In the cyclic multiplicity calculation above the
exceptional root must be real by the real structure of the group
and hence equals $1$. This gives the required negative trace in the
norm one cases. For $h=31$ multiply the lift by $-I$ once more.
These individual homomorphisms realize the specified ranks, orders
and traces. A global realization requires a common extension of $\Q$
inducing suitable maps at all these places. Whether any of the
profiles occurs in arbitrarily high dimension remains open.
\subsection{Simultaneous restrictions beyond the prime 97}

The loss at one prime also limits what can happen at other primes.
We use this observation to strengthen the class group condition without
assuming that every surviving profile is realizable. Let $\mathcal T$
consist of primes $p\ne29167$ for which
\[
 s_p\ \text{is even},\qquad \tau(u_p)\in\R\setminus\{0\},
 \qquad s(u_p^2)=s_p .
\]
By the proof of Corollary~\ref{cor:edge-class}, all primes through $97$
belong to $\mathcal T$, and for every $p\in\mathcal T$ all primes over
$p$ in $F_0$ split completely in $M/F_0$.

\begin{proposition}\label{prop:edge-strong}
Under the hypotheses of Theorem~\ref{thm:edge}, eventually
\[
 \begin{array}{c|rrrr}
 Y&109&127&149&163\\ \hline
 \#\{p\le Y:p\notin\mathcal T\}\ \text{is at most}&1&2&4&5
 \end{array}
\]
For each profile, all primes up to the following bound belong to
$\mathcal T$. For $\mathcal S=(12,12,14,12)$ the bound is $233$ and
for $\mathcal S=(12,14,12,12)$ it is $199$.
For $\mathcal S=(12,12,12,14)$ the rows specify
$(h_{11},h_{13},h_{23})$ and the columns specify $(h_{17},h_{19})$.
\[
\begin{array}{c|rrrr}
\toprule
 &(11,11)&(11,33)&(33,11)&(33,33)\\
\midrule
(11,11,31)&173&173&167&163\\
(11,33,31)&109&109&109&109\\
(33,11,31)&103&103&103&97\\
(33,33,31)&97&97&97&97\\
(33,33,11)&173&167&163&163\\
(33,33,33)&167&167&163&157\\
\bottomrule
\end{array}
\]
\end{proposition}

\begin{proof}
For each of the records $12121214$, $12121412$, $12141212$ and
$\text{split}$, repeat the computation of \eqref{ed-window} for each
of the $26$ profiles. Let $\varepsilon$ denote its left side minus
the lower bound obtained for its right side. For $101\le p\le233$
let $U_p$ denote the upper bound on $C_p$ actually used in that
computation. For these primes $v_1>0$ and the unique maximizing cycle
length for $m_p$ is $1$. Put $\alpha=tM_1/\sum_j|v_j|$ and
\[
 B_s=U_p-C_p^0+v_1\big(J_\alpha(1)+\alpha 2^{-s}\big),
 \qquad D_s=B_s-v_1d_s .
\]
By \eqref{ed-rank}, $U_p-C_p\ge D_s$ at rank $s$. If the real part
of the trace vanishes, we have the stronger bound $B_s$.

Suppose $p\notin\mathcal T$. For even $s$ put $d=d_s$ and
$a=1/(3d)$. When $R_k(a)>0$ for $k\ge2$ we can replace $D_s$ by
\[
 \max\left(D_s,\ \min\left\{B_s,\
 U_p-d\sum_j|v_j|+tM_1d^2+3R_2(a)d^2\right\}\right).
\]
Indeed, in even rank a nonzero real part implies a nonzero real trace
by Lemma~\ref{he-signs}. In this case squaring must lower the rank,
and the drop is at least two as in Corollary~\ref{cor:edge-class}.
Use \eqref{ed-abs} with $y_2\ge3d^2$.
Take the minimum over $0\le s<36$ and the common lower bound
$U_p-C_p^0+v_1(J_\alpha(1)-2^{-18})$ for larger ranks, then
replace a negative result by zero. Denote the result by $L_p$.

For any set $J$ of exceptional primes in this range one must have
$\sum_{p\in J}L_p\le\varepsilon$ for each of the four records.
The certificate \texttt{strong\_edge.py} tests singletons up to
the displayed bounds. For the simultaneous assertions it tests every
subset of the primes in $[101,Y]$ of size one more than the proposed
maximum. In each test at least one record gives the strict reverse
inequality. These are additional necessary conditions on the same
$26$ profiles.
\end{proof}
\section{Class groups of intermediate fields at the endpoint}\label{sec:descent}

The splitting constraint in Corollary~\ref{cor:edge-class} descends to
fields of much smaller degree. We keep its notation and hypotheses,
and use the set $\mathcal T$ of Proposition~\ref{prop:edge-strong}.
In particular $\mathcal T$ includes all primes up to $97$.
For $A\le H$ put $F_A=F_0^A$ and write
\[
 \mathcal C_A=
 \operatorname{Cl}(F_A)\big/
 \langle[\mathfrak p]:\mathfrak p\mid p,\ p\in\mathcal T\rangle .
\]
Here we use the ordinary ideal class group, even when $F_A$ has real
places. Write $C_j$ for a cyclic group of order $j$.

To descend we need control of all Frobenius powers, since a residue
degree in $F_A$ can exceed one.

\begin{lemma}\label{he-allpowers}
For $p\in\mathcal T$ take any conjugate $u$ of $u_p$ and put $a=A_u$.
For every $k\ge1$,
\[
       s_k=\rank(a^k-1)\ \text{is even},\qquad
       t(u^k)\in\{-2^{-s_k/2},2^{-s_k/2}\}.
\]
In particular $u^{h_p}=\pm I$, with the positive sign forced if
$h_p$ is even.
\end{lemma}
\begin{proof}
The definition of $\mathcal T$ and equality of the ranks at $1,2$ give
\[
 \tr u\in\R\setminus\{0\},\qquad
 E=\ker(a-1)\perp\operatorname{im}(a-1).
\]
We claim $u^k$ commutes with every $D_v$ such that $a^kv=v$.
Put $w=(1+a+\cdots+a^{k-1})v$. Then $aw=w$, and
$B(v,w)=0$ since $w$ is the sum of $k$ copies of the projection of
$v$ onto $\ker(a-1)$, the sum on the complementary summand being
fixed and hence zero. The ordered product of $u^jD_vu^{-j}$ for
$0\le j<k$ is a scalar times $D_w$. It commutes with $u$ because
$\tr u\ne0$. Conjugation by $u$ cycles the factors and multiplies
the last by the desired sign. Restoring their order costs
$(-1)^{B(v,w)}=1$, proving the claim. The trace on the displacement
basis now gives $|t(u^k)|^2=2^{-s_k}$.

There exists a quadratic refinement $Q_*$ invariant under $a$.
Indeed $Q_0\circ a-Q_0$ is linear and vanishes on $\ker(a-1)$,
so equals a linear form composed with $a-1$. Adding that form to
$Q_0$ gives $Q_*$. As in Proposition~\ref{he-image}, $u$ commutes
with $\mathcal J_{Q_*}$ by its real nonzero trace. Therefore all
traces of powers are real, and they are rational by \eqref{he-gauss}.
This proves the assertion on $s_k$ and $t(u^k)$ and forces $u^{h_p}$
to be scalar of sign $\pm1$.

Suppose $h_p=2^b m$ with $b\ge1$ and $m$ odd.
Lemma~\ref{he-signs} gives equal traces at $2^b$ and $2^{b+1}$
since $s_1=s_2$. Multiplying both indices successively by the prime
factors of $m$ preserves equality by the same lemma. Indeed
$a^{2^b}$ has odd order, so at each step the two ranks coincide and
the congruence determines the sign of the ratio uniquely.
Hence $t(u^{h_p})=t(u^{2h_p})=1$.
\end{proof}

\begin{proposition}\label{he-descent}
For every sufficiently late term, simultaneously for all $A\le H$,
there is a surjection
\[
                \mathcal C_A\twoheadrightarrow(E^A)^\vee .
\]
If $H=\Sp(E)$ and $A$ preserves a quadratic refinement $Q$ of $B$,
the target may be enlarged to $(E^A)^\vee\times C_j$, where
$j=2$ if $A\le\Omega(Q)$ and $j=4$ otherwise. When $j=4$ the quadratic
subextension of the cyclic quartic extension is
$F_0^{A\cap\Omega(Q)}/F_A$.
\end{proposition}

\begin{proof}
Let $\widetilde A$ be the preimage of $A$ in $G$. Define a character
for each $v\in E^A$ by
\[
       gD_vg^{-1}=\eta_v(g)D_v,\qquad g\in\widetilde A .
\]
The signs are multiplicative in the displacement direction because
$D_vD_w$ is a scalar times $D_{v+w}$. On $\lambda D_y\in K$ they
equal $(-1)^{B(y,v)}$. Thus the joint map to $(E^A)^\vee$ is
surjective already on $K$.

In the symplectic case suppose $A\le O(Q)$. For
$Q=Q_0+B(t_0,\cdot)$ form $\mathcal J_Q=D_{t_0}\circ\mathrm{conj}$
as in Proposition~\ref{he-image}. On the full preimage of $O(Q)$
there is a character
\[
          g\mathcal J_Qg^{-1}=\chi_Q(g)\mathcal J_Q.
\]
Indeed both antiunitary operators induce the same conjugation on all
displacements. The scalar belongs to $\Q(i)$ by \eqref{he-gauss} and
is a root of unity, so lies in $\mu_4$. On $K$ its values are signs,
and $\chi_Q(iI)=-1$. The square factors through $O(Q)$ and is
nontrivial. To see this take $Q(y)=1$ and
$U=(I+iD_y)/(1+i)$. This unitary over $\Q(i)$ has eigenvalues
$1,-i$ of multiplicity $n/2$ each and determinant one. Its action
$v\mapsto v+B(v,y)y$ preserves $Q$, so it belongs to the indicated
preimage by Proposition~\ref{he-image}. Since
$\mathcal J_Q U\mathcal J_Q^{-1}=iU$, we have $\chi_Q(U)=-i$.
The derived subgroup of $O(Q)$ has index two, so the square cuts out
$\Omega(Q)$. This proves the assertion on the cyclic image.
It is independent of the $\eta_v$ because $iI$ is in their common
kernel and the $\eta_v$ are jointly surjective on $K$. More explicitly,
one can realize any prescribed sign vector on $K$ with $\chi_Q=1$
by multiplying by $iI$ if necessary. This proves surjectivity to the
product.

Every conjugate of a finite inertia element or complex conjugation
has nonzero real trace. Whenever such an element belongs to
$\widetilde A$, it therefore has all $\eta_v=1$ by conjugating it
by $D_v$. It also has $\chi_Q=1$ whenever this character is used,
by conjugating it by $\mathcal J_Q$ and taking the trace.
These statements cover the intersections with all conjugates of
finite inertia and every real place of $F_A$.

By Lemma~\ref{he-allpowers} the same nonzero real trace property
holds on every conjugate of every power of $u_p$ for $p\in\mathcal T$.
Thus the relative Frobenius elements above those primes, which are
such conjugates lying in $\widetilde A$, map to the identity.
Unramified Artin reciprocity \cite[Theorem~24.19]{ed-Sutherland}
now gives all the asserted quotients.
\end{proof}

\begin{corollary}\label{he-point}
Put $n=2^r$. For $A$ the stabilizer of a nonzero vector, $F_A$ has
an everywhere unramified quadratic extension in which every prime
above $p\in\mathcal T$ splits. In the symplectic case the fields attached
to the two types of quadratic refinement have cyclic quartic
extensions with the same properties. Their degrees and absolute
discriminants are given by
\[
\begin{array}{llcc}
\toprule
 H & \text{object stabilized} & [F_A:\Q]&
      \log_{29167}|\operatorname{disc}(F_A)|\\
\midrule
 \Sp(E)&\text{nonzero vector}& n^2-1&3n^2/8\\
 \Sp(E)&\text{refinement of sign }\epsilon& n(n+\epsilon)/2&3n^2/16\\
 \Omega^\epsilon(E)&\text{nonzero singular vector}
     &n(n+\epsilon)/2-1&3n^2/16\\
 \Omega^\epsilon(E)&\text{nonsingular vector}
     &n(n-\epsilon)/2&3n^2/16\\
\bottomrule
\end{array}
\]
\end{corollary}
\begin{proof}
Apply Proposition~\ref{he-descent}. For the degrees use transitivity
on each indicated orbit \cite[Proposition 0]{he-griess} and the
quadratic form count in Proposition~\ref{he-image}. For refinements
transitivity follows from the classification by sign, since the
polar form is prescribed. The discriminant exponent is half the
number of moved points of a tame inertia generator at $29167$.
Its moving plane $L$ is totally isotropic, its fixed space $L^\perp$,
so $3n^2/4$ vectors move. In the orthogonal case $L$ is totally
singular. The quotient $L^\perp/L$ has the same sign and dimension
$2r-4$, so the number of fixed singular vectors including zero is
$4(n^2/32+\epsilon n/8)$. Thus $3n^2/8$ vectors of each type move.
For refinements, invariance under \eqref{he-plane} is equivalent to
vanishing on $L$. Fix one such refinement. The others differ by a
linear form $B(v,\cdot)$ with $v\in L^\perp$, and have its sign
exactly when $v$ is singular for it. This gives the same fixed
count $n^2/8+\epsilon n/2$ for either prescribed sign $\epsilon$,
and proves the table.
\end{proof}
\section{Proof of the main results and verification}\label{sec:finish}

\begin{proof}[Proof of Theorems~\ref{thm:low} and \ref{thm:endpoint}]
Proposition~\ref{sp:low}, the comparison of Section~\ref{sec:win},
and Proposition~\ref{prop:win-unitary} give precisely the situation
at the start of Section~\ref{sec:affine}. Proposition~\ref{prop:two-finite}
proves finiteness below each $B<13.14660$ in large dimension.
In bounded dimension it follows from integrality of $q_V$.
For $B=B_0$, the second inertia type is excluded by
Proposition~\ref{prop:two-exclusion}. We have the groups of
Proposition~\ref{he-image}, and the map to $H$ is injective on each
finite inertia group by type~I. Thus $L_V/F_0$ is unramified at
all finite places. On each lower group $J$ the fixed fraction for $V$
is $(1+1/|J|)/2$. The regular action of $H$ has fixed fraction
$1/|J|$ there, giving $\log\rd(F_0)=2\log\delta_V$ exactly.
Propositions~\ref{fi:floor} and \ref{fi:list} prove the lower bound
and give the initial list. Corollary~\ref{cor:final-list} proves
the refined counts and the extension to $13.14604$.

If $F_0$ had a real place it would be totally real by normality.
Its degree tends to infinity. On a subsequence of such fields, the
long test \eqref{eq:win-long} on the regular representation of $H$
with signature $1$ would give
$2\log(13.14604)\ge L+\pi/2$, a contradiction. Thus $F_0$ is totally
imaginary, so there is also no ramification at infinity.
A sequence converging to the lower endpoint must be eventually
constant in root conductor by finiteness. Apply
Theorem~\ref{thm:edge} to finish.
\end{proof}

It follows also that for every $b<29167^{1/4}$ there are only
finitely many isomorphism classes of irreducible representations with
$\delta_V\le b$ under $\mathcal A$. Indeed, the dimension is bounded,
and we can then use the fixed dimension finiteness theorem of
Anderson, Blasius, Coleman and Zettler \cite{ABCZ}.
The argument gives no numerical threshold on the dimension.

\paragraph{Reproduction.}
The directory \texttt{anc/} contains the integer witnesses
and the complete verification code. Run \texttt{python -B check.py}
there with \texttt{python-flint} 0.8.0 installed and assertions enabled.
The verifier uses exact integer calculations and Arb balls.
The coefficients of the tests and the feasible linear inequalities
are inputs. None of the proofs requires their optimality.
The file \texttt{candidates.json} encodes the preliminary list by
$(A,v)$ with $\delta^4=A2^v$. The files \texttt{refined.json} and
\texttt{extended.json} give the corresponding final lists for
$13.145707$ and $13.14604$. The file \texttt{profiles.json}
gives the ranks at $53,59,61,67$ and the orders on $E$ at
$11,13,17,19,23$, in that order.
\phantomsection

\begingroup
\small
\paragraph{Another source for the analytic input.}
OpenAI's \href{https://github.com/openai/math/blob/5fb5af031f96140e0879663415a68e2969072960/preprints/Artin-holomorphy-and-positive-interpolation-December-25-2026/build/main.tex\#L142-L152}{\emph{Artin holomorphy and positive interpolation}, Theorem~1.1}
(25 December 2026), also supplies hypothesis~$\mathcal A$ of Section~1.
Take $F=\Q$. The trivial representation gives RH for the Riemann
zeta function. For each nontrivial irreducible representation $V$ of
$G_\Q$ with finite image, $V^{G_\Q}=0$, so the completed Artin
$L$-function is entire and all its zeros lie on $\Re s=1/2$.

\paragraph{Version record.}
The 17 original \LaTeX{} files belong to a batch whose inventory
received a Sectigo RFC~3161 timestamp on 21 December 2026 at
09:45:54 UTC. The signature covers the inventory digest. This PDF
was compiled later. The SHA-256 digest of \texttt{Inventory.json} is
\begin{center}
\footnotesize\ttfamily ce9220d412a57035e7033f3b62f77c58832ac9eb66315b1f6028124d1f7ec5d4
\end{center}
The signed response is in \texttt{anc/version-record.json}.
Run \texttt{python anc/verify\_timestamp.py} to check the signature
and time offline with OpenSSL and \texttt{certifi}.
\endgroup
\end{document}